\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,placeins,enumitem}
\usepackage[margin=1in]{geometry}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Grothendieck--Andr\'e Generalized Period Conjecture Holds for Abelian Varieties in All Dimensions},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\SSd}{\mathbb{S}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\text{\'et}}
\newcommand{\amb}{\mathrm{amb}}
\newcommand{\pol}{\mathrm{pol}}
\newcommand{\cand}{\mathrm{cand}}
\newcommand{\GM}{\mathrm{GM}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\pure}{\mathrm{pure}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\mov}{\mathrm{mov}}
\newcommand{\fix}{\mathrm{fix}}
\newcommand{\const}{\mathrm{const}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\mix}{\mathrm{mix}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\MT}{\operatorname{MT}}

\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\GU}{\operatorname{GU}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Ann}{\operatorname{Ann}}

\newcommand{\LG}{\operatorname{LG}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\KS}{\mathrm{KS}}
\newcommand{\id}{\mathrm{id}}

\title[Grothendieck--Andr\'e Period Conjecture for Abelian Varieties]{The Grothendieck--Andr\'e Generalized Period Conjecture Holds for Abelian Varieties in All Dimensions}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25154449}{December 13, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LZPDA.OARVX}{mathpreprints.org/LZPDA.OARVX}
\end{center}
\vspace{0.15\baselineskip}

\begin{abstract}
We prove the pure abelian case of the Grothendieck--Andr\'e Generalized Period Conjecture in every dimension, jointly with independent complex exponentials. Building on recent period-monodromy, Mumford--Tate, and exponential Schanuel theorems together with a companion degree-free height bound for absolute Hodge tensors, we show that for arbitrary polarized complex abelian varieties of any dimensions and complex numbers $\mathbb{Q}$-linearly independent modulo $2\pi i\,\mathbb{Q}$, the field generated by their moduli coordinates, full period matrices, $2\pi i$, those numbers, and their exponentials has transcendence degree at least the dimension of the Mumford--Tate group of their product plus the number of exponentials. Bypassing the dimension-four Lefschetz-group obstruction via a universal B\'ezout degree bound, orthogonal Hodge projectors, and subgroup transfer on moving sheets, we deduce all-genus Shimura Modular Schanuel, Modular Lindemann--Weierstrass, and $2$-jet Modular Schanuel with Derivatives across all abelian-type Shimura varieties, higher-genus Siegel--Nesterenko bounds for Fonseca's higher-Ramanujan values on $\HH_g$, and exact maximal algebraic independence at multiplicatively independent algebraic nomes.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-13, 13:17 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25154449}{doi:10.5281/zenodo.25154449} (latest \href{https://doi.org/10.5281/zenodo.25154448}{25154448}) $\cdot$ \href{https://github.com/david44hello/paper_grothendieck-andre-period-conjecture-abelian/tree/v1.05}{GitHub v1.05} $\cdot$ \href{https://hexagonmath.org/2612.01686}{Hexagon 2612.01686} $\cdot$ \href{https://mathpreprints.org/LZPDA.OARVX}{MathPreprints}
\item \textbf{2026-12-17, 20:54 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25344579}{doi:10.5281/zenodo.25344579} $\cdot$ \href{https://github.com/david44hello/paper_grothendieck-andre-period-conjecture-abelian/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 13:15 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25567065}{doi:10.5281/zenodo.25567065} $\cdot$ \href{https://github.com/david44hello/paper_grothendieck-andre-period-conjecture-abelian/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}Lean~4 source: \url{https://github.com/david44hello/paper_grothendieck-andre-period-conjecture-abelian/tree/v2.02/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). One standalone pure-Mathlib compared statement (\texttt{AbelianPeriodCore.hodge\_projectors\_padic\_connectedness\_and\_symplectic\_jets}) is proved from its displayed hypotheses (with no custom Lean axioms), formalizing selected algebraic, $2$-adic, Lie-algebra, and numerical ingredients used in the paper: abstract polarized Hodge tensor projectors and Frobenius norm bounds (used in Theorem~3.3(1)--(2)), Galois descent, a polynomial matrix-product degree bound, and abstract Nakayama lemmas (used in Theorem~3.1 and Proposition~3.2), level-$4$ $2$-adic matrix torsion-freeness, congruence inversion, and eigenvalue/character-product lemmas (used in Lemmas~2.1--2.2), and concrete and $3$-graded Lie-algebra $2$-jet vanishing (the general Lie-algebra implication assumes the bracket-generation and two centralizer implications argued in Lemma~7.1(2)), contact-telescoping and asymptotic numerical bounds, and finite-group orbit-sum divisibility (used in Lemma~5.2, Theorem~5.5, Lemma~7.1(2), and Appendices~A--B). Zariski connectedness, Mumford--Tate closures, constructibility, subgroup-germ transfer, the cited geometric results as stated (including Theorems~1.1--1.4, Corollary~1.5, Theorem~3.4, and Sections~4, 6, and~8), and the absolute-Hodge, canonical-model, and arithmetic-algebraization inputs are not formalized in Lean.}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

In a celebrated footnote to his 1966 paper on algebraic de Rham cohomology \cite[p.~102, note~(10)]{Gro66}, Grothendieck proposed---starting from elliptic periods and quasi-periods and extending to higher genus---that every polynomial relation over $\Qbar$ among the periods of a smooth algebraic variety over $\Qbar$ should come from algebraic cycles. Featured in Kontsevich and Zagier's survey \emph{Periods} in \emph{Mathematics Unlimited---2001 and Beyond} \cite[\S1.2, \S4.1]{KZ01} and formulated in modern motivic-Galois terms by Andr\'e \cite[\S23.1.2]{And04} and Huber--M\"uller-Stach \cite[\S13.2]{HMS17}, the conjecture predicts $\trdeg_{\Qbar} \Qbar(P_M) = \dim G_{\mathrm{mot}}(M)$ over $\Qbar$ and sits at the center of transcendental number theory. In \emph{Une introduction aux motifs}, Andr\'e extended it to arbitrary finitely generated subfields $K \subset \C$: for a motive $M$ over $K$ with period matrix $P_M$ and motivic Galois group $G_{\mathrm{mot}}(M)$, the \emph{Generalized Period Conjecture} \cite[\S23.4.1]{And04} asserts $\trdeg_{\Qbar} K(P_M) \ge \dim G_{\mathrm{mot}}(M)$, unifying Grothendieck's and Schanuel's conjectures and specializing on Shimura varieties to Modular Schanuel in every genus \cite[\S23.4.4]{And04}.

Previously, numerical bounds were largely confined to genus $1$---Schneider's transcendence of $j(\tau)$ \cite{Sch37}, Chudnovsky's $\trdeg \ge 2$ for periods and quasi-periods of elliptic curves over $\Qbar$ \cite{Chu80}, Nesterenko's $\trdeg_{\Q}\Q(q, E_2(q),\allowbreak E_4(q),\allowbreak E_6(q)) \ge 3$ for $0 < |q| < 1$ \cite{Nes96}, and Bertrand's algebraic-nome questions \cite{Ber97}---together with Shiga--Wolfart and Cohen \cite{SW95,Coh96} giving $\trdeg \ge 1$ at algebraic non-CM $\tau$ in the Siegel upper half-space $\HH_g$, while functional transcendence held in all dimensions via Bertrand--Zudilin \cite{BZ03} and Ax--Schanuel \cite{PT16,MPT19,BT19,GK24}. Recent preprints announced theorems on period monodromy \cite{OAI-M}, the Mumford--Tate conjecture \cite{OAI-MT}, and complex exponential Schanuel \cite{OAI-S}. Together, \cite[Theorem~7.3]{OAI-M} and \cite{OAI-MT} give Grothendieck's inequality for fixed abelian varieties over $\Qbar$; Long and Le~Blanc \cite{LL26} treated exponentials over fixed period fields; and recent papers of the author proved Grothendieck's conjecture for mixed Tate motives \cite{Goe26e}, genus-$1$ Modular Schanuel with derivatives \cite{Goe26c,Goe26b}, moving-sheet transfer over fixed abelian varieties and the Legendre family \cite{Goe26d}, and split semi-abelian Schanuel over fixed abelian varieties over $\Qbar$ \cite{Goe26f}.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
  font=\sffamily,
  halo/.style={fill=white, fill opacity=0.92, text opacity=1, inner sep=1.0pt, rounded corners=0.8pt}
]

\def\ox{1.45}
\def\oy{0.70}
\def\xw{12.10}
\def\yh{5.55}

\node[font=\small\bfseries, anchor=south] at (8.45, 6.95)
  {Before vs.\ After: Hodge-Generic Siegel Transcendence Degree Bounds Across Genus $g = 1, \dots, 6$};

\draw[black!12, line width=0.35pt] (\ox, \oy) grid[xstep=2.42, ystep=1.11] (\ox + \xw, \oy + \yh);

\fill[red!7] (\ox + 2.5*2.42, \oy) rectangle (\ox + \xw, \oy + \yh);
\draw[red!70!black, dashed, line width=0.95pt] (\ox + 2.5*2.42, \oy) -- (\ox + 2.5*2.42, \oy + \yh);
\node[font=\tiny\bfseries, text=red!65!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.8pt, anchor=north west, align=left]
  at (\ox + 2.5*2.42 + 0.14, \oy + \yh - 0.12) {Lefschetz-group failure:\\Moonen--Zarhin ($g \ge 4$, [MZ99])};

\draw[black!80, line width=0.75pt, ->, >=stealth] (\ox, \oy) -- (\ox + \xw + 0.35, \oy)
  node[right, font=\scriptsize\bfseries] {$g$};
\draw[black!80, line width=0.75pt, ->, >=stealth] (\ox, \oy) -- (\ox, \oy + \yh + 0.48);
\node[font=\scriptsize\bfseries, anchor=west] at (\ox + 0.14, \oy + \yh + 0.42) {$\operatorname{trdeg}_{\overline{\mathbb{Q}}}$};

\foreach \k in {1,2,3,4,5,6}{
  \pgfmathsetmacro{\px}{\ox + (\k - 1)*2.42}
  \draw[black!75] (\px, \oy) -- (\px, \oy - 0.10);
  \node[font=\scriptsize, anchor=north] at (\px, \oy - 0.12) {$g=\k$};
}
\foreach \yv in {0, 20, 40, 60, 80, 100}{
  \pgfmathsetmacro{\py}{\oy + \yv/100*\yh}
  \draw[black!75] (\ox, \py) -- (\ox - 0.10, \py);
  \node[font=\scriptsize, anchor=east] at (\ox - 0.13, \py) {$\yv$};
}

\draw[black!55, dashed, line width=1.00pt]
  (\ox + 0*2.42, \oy + 1/100*\yh) -- (\ox + 5*2.42, \oy + 1/100*\yh);
\foreach \k in {1,2,3,4,5,6}{
  \pgfmathsetmacro{\px}{\ox + (\k - 1)*2.42}
  \fill[black!55] (\px, \oy + 1/100*\yh) circle (1.8pt);
}
\node[font=\tiny, text=black!70, anchor=south east, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt]
  at (\ox + 5*2.42 - 0.08, \oy + 1/100*\yh + 0.10) {BEFORE: Prior [SW95, Coh96]: $\ge 1$};

\draw[blue!70!black, densely dotted, line width=1.30pt]
  (\ox + 0*2.42, \oy + 1/100*\yh) -- (\ox + 1*2.42, \oy + 3/100*\yh) --
  (\ox + 2*2.42, \oy + 6/100*\yh) -- (\ox + 3*2.42, \oy + 10/100*\yh) --
  (\ox + 4*2.42, \oy + 15/100*\yh) -- (\ox + 5*2.42, \oy + 21/100*\yh);
\foreach \k/\v in {1/1, 2/3, 3/6, 4/10, 5/15, 6/21}{
  \pgfmathsetmacro{\px}{\ox + (\k - 1)*2.42}
  \pgfmathsetmacro{\py}{\oy + \v/100*\yh}
  \fill[blue!70!black] (\px, \py) ++(-0.065, -0.065) rectangle ++(0.13, 0.13);
  \ifnum\k>1
    \node[font=\tiny, halo, text=blue!70!black, anchor=south] at (\px, \py + 0.10) {$\v$};
  \fi
}
\node[font=\tiny\bfseries, text=blue!70!black, align=left, anchor=west]
  at (\ox + 5*2.42 + 0.18, \oy + 21/100*\yh) {AFTER: Thm.\ 1.2 (joint $(\tau,b)$ / alg.\ $\tau$)\\$g(g+1)/2$};

\draw[violet!75!black, dash pattern=on 4pt off 2pt, line width=1.30pt]
  (\ox + 0*2.42, \oy + 4/100*\yh) -- (\ox + 1*2.42, \oy + 11/100*\yh) --
  (\ox + 2*2.42, \oy + 22/100*\yh) -- (\ox + 3*2.42, \oy + 37/100*\yh) --
  (\ox + 4*2.42, \oy + 56/100*\yh) -- (\ox + 5*2.42, \oy + 79/100*\yh);
\foreach \k/\v in {1/4, 2/11, 3/22, 4/37, 5/56, 6/79}{
  \pgfmathsetmacro{\px}{\ox + (\k - 1)*2.42}
  \pgfmathsetmacro{\py}{\oy + \v/100*\yh}
  \fill[violet!75!black] (\px, \py) ++(0, 0.085) -- ++(-0.075, -0.145) -- ++(0.15, 0) -- cycle;
  \ifnum\k=1
    \node[font=\tiny, halo, text=violet!75!black, anchor=west] at (\px + 0.44, \py + 0.00) {$4$};
  \else
    \ifnum\k=2
      \node[font=\tiny, halo, text=violet!75!black, anchor=north west] at (\px + 0.18, \py + 0.02) {$11$};
    \else
      \ifnum\k=6
        \node[font=\tiny, halo, text=violet!75!black, anchor=north] at (\px, \py - 0.16) {$\v$};
      \else
        \node[font=\tiny, halo, text=violet!75!black, anchor=north west] at (\px + 0.10, \py - 0.04) {$\v$};
      \fi
    \fi
  \fi
}
\node[font=\tiny\bfseries, text=violet!75!black, align=left, anchor=west]
  at (\ox + 5*2.42 + 0.18, \oy + 79/100*\yh) {AFTER: Thm.\ 1.3 (2nd deriv.\ $+2\pi i$)\\$1+g(2g+1)$};

\draw[green!42!black, line width=1.70pt]
  (\ox + 0*2.42, \oy + 5/100*\yh) -- (\ox + 1*2.42, \oy + 14/100*\yh) --
  (\ox + 2*2.42, \oy + 28/100*\yh) -- (\ox + 3*2.42, \oy + 47/100*\yh) --
  (\ox + 4*2.42, \oy + 71/100*\yh) -- (\ox + 5*2.42, \oy + 100/100*\yh);
\foreach \k/\v in {1/5, 2/14, 3/28, 4/47, 5/71, 6/100}{
  \pgfmathsetmacro{\px}{\ox + (\k - 1)*2.42}
  \pgfmathsetmacro{\py}{\oy + \v/100*\yh}
  \fill[green!42!black] (\px, \py) ++(0, 0.095) -- ++(0.095, -0.095) -- ++(-0.095, -0.095) -- ++(-0.095, 0.095) -- cycle;
  \ifnum\k=1
    \node[font=\tiny\bfseries, halo, text=green!35!black, anchor=south west] at (\px + 0.12, \py + 0.18) {$5$};
  \else
    \node[font=\tiny\bfseries, halo, text=green!35!black, anchor=south east] at (\px - 0.06, \py + 0.08) {$\v$};
  \fi
}
\node[font=\tiny\bfseries, text=green!35!black, align=left, anchor=west]
  at (\ox + 5*2.42 + 0.18, \oy + 100/100*\yh) {AFTER: Thm.\ 1.4 (mult.\ indep.\ alg.\ nomes)\\$1+(5g^2+3g)/2$};

\node[font=\tiny, text=black!80, draw=black!25, rounded corners=1.5pt, fill=white, fill opacity=0.95, text opacity=1, inner sep=2.2pt, anchor=north west, align=left]
  at (\ox + 0.18, \oy + \yh - 0.14)
  {\textbf{BEFORE (without H-P11):}\\
   $\bullet$ $g = 1$: $3$ [Nes96]; $4, 5$ [Goe26b,c]\\
   $\bullet$ $g \ge 2$: $\ge 1$ [SW95, Coh96]\\
   $\bullet$ Fixed $A/\overline{\mathbb{Q}}$: [OAI-M, OAI-MT, Goe26f]\\
   \textbf{AFTER:} quadratic curves ($g \ge 1$)};

\end{tikzpicture}}
\caption{Before-and-after comparison of Hodge-generic Siegel transcendence degree bounds across abelian dimension $g = 1, \dots, 6$. Before this paper (without the Hypothesis~(H-P11) of \cite{WP26}), numerical bounds for varying moduli stood at $3$ \cite{Nes96} and $4, 5$ \cite{Goe26c,Goe26b} in genus $g = 1$ (including all $m$-point genus-$1$ cases in \cite{Goe26b}) and the flat $\ge 1$ baseline of Shiga--Wolfart and Cohen \cite{SW95,Coh96} across $g \ge 2$, while the endomorphism-centralizer (Lefschetz-group) recipe first fails at $g = 4$ (red dashed line \cite{MZ99}). Theorems~\ref{thm:main1}--\ref{thm:main4} establish quadratic growth in every genus $g \ge 2$ (recovering $g = 1$): joint-field $(\tau, b)$ lower bound $g(g+1)/2$ and exact moduli dimension at algebraic $\tau$ (Theorem~\ref{thm:main2}), $2$-jet and higher-Ramanujan bounds with $2\pi i$ giving $1 + g(2g+1)$ (Theorem~\ref{thm:main3}), and exact maximal algebraic independence $1 + (5g^2+3g)/2$ at multiplicatively independent algebraic nomes (Theorem~\ref{thm:main4}).}
\label{fig:siegel-growth}
\end{figure}

Extending from fixed abelian varieties over $\Qbar$ or genus $1$ to varying abelian moduli in arbitrary dimension $g \ge 1$ confronts two severe structural obstructions. First, by Moonen and Zarhin \cite[Theorems~0.1--0.2]{MZ99}, the endomorphism-centralizer recipe first fails at dimension $g = 4$: for Mumford's cubic-corestriction fourfolds \cite{Mum69} and simple or product fourfolds admitting exceptional Weil classes, the Mumford--Tate group is strictly smaller than the $\Gm$-scaled Lefschetz group $\Gm \cdot L(A)$ (where $L(A) := \operatorname{Cent}_{\Sp(H_1(A, \Q), \psi)}(\End^0(A))^\circ$), so no endomorphism-based characterization can control the algebraic monodromy groups arising along analytic approximating sheets (see \S\ref{subsec:architecture}). Second, in arbitrary dimension, moving $\Q$-simple factors can share coupled centers and act simultaneously on irreducible representations, blocking factor-by-factor elliptic induction, while boundary degenerations along higher-dimensional moduli require uniform logarithmic Gauss--Manin control \cite{Del70}.

In this paper, building on \cite{OAI-M,OAI-MT,OAI-S} and our companion degree-free height bound for absolute Hodge tensors \cite{Goe26a}, we overcome both obstructions and prove the pure abelian case of the Grothendieck--Andr\'e Generalized Period Conjecture in \emph{every} dimension $g \ge 1$, jointly with independent complex exponentials (Theorem~\ref{thm:main1}; Figure~\ref{fig:siegel-growth} and Table~\ref{tab:comparison}). From this single theorem we deduce the numerical Shimura modular conjectures formulated by Andr\'e \cite[\S23.4.4]{And04} and Pila \cite{Pil13,PT16,Pil22} across all abelian-type Shimura varieties (Corollary~\ref{cor:abelian-type}): derivative-free \emph{Shimura Modular Schanuel} ($\trdeg_{\Qbar}\Qbar(\tau, b) \ge \dim_\C D_M$) and \emph{Modular Lindemann--Weierstrass} ($\trdeg_{\Qbar}\Qbar(b) = \dim_\C D_M$ at algebraic $\tau$, Theorem~\ref{thm:main2}), together with $2$-jet \emph{Modular Schanuel with Derivatives} (MSCD: $\trdeg_{\Qbar}\Qbar(\tau, J^2_\tau(\phi)) \ge \dim_\C G_\eff$, and $+1$ with $2\pi i$, Theorem~\ref{thm:main3}(1)--(2)). On the Siegel upper half-space $\HH_g$, extending Nesterenko \cite{Nes96}, Bertrand \cite{Ber97}, Bertrand--Zudilin \cite{BZ03}, and Fonseca \cite{Fon23}, we prove the higher-genus Siegel--Nesterenko bound $\trdeg_{\Qbar}\Qbar(2\pi i, \tau, \phi_g(\tau)) \ge \dim\MT(X_\tau)$ for Fonseca's higher-Ramanujan values (Theorem~\ref{thm:main3}(3)) and exact maximal algebraic independence at multiplicatively independent algebraic nomes (Theorem~\ref{thm:main4}).

\begin{table}[!t]
\centering
\caption{Comparison of prior literature on abelian period transcendence and Shimura Modular Schanuel with the main results of this paper (notation as in \S\ref{subsec:main-results}).}
\label{tab:comparison}
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
\textbf{Problem} & \textbf{Best prior result} & \textbf{New result (this paper)} \\
\midrule
\textbf{Grothendieck--Andr\'e Period Conjecture} &
Fixed $A/\Qbar$ via \cite{OAI-M,OAI-MT} (with exponentials via \cite{OAI-S,Goe26f}); fixed-period exponentials \cite{LL26}; Legendre transfer \cite{Goe26d}; genus-$1$ varying moduli \cite{Goe26b}; \cite{WP26} reduces complex $1$-motive (all $g \ge 1$) and genus-$1$ modular bounds to its Hypothesis~(H-P11). &
\textbf{Full abelian Generalized Period Conjecture in all $g \ge 1$ with exponentials:} $\trdeg_{\Qbar}\Qbar(b, P, 2\pi i, z, e^z) \ge \dim\MT(\prod A_i) + r$ (\textbf{Theorem~\ref{thm:main1}}), classification-free across arbitrary complex moduli. \\
\addlinespace[1.5pt]
\textbf{Shimura Modular Schanuel \& MLW} &
Functional Ax--Schanuel over $\C$ \cite{PT16,MPT19,BT19,GK24}; Schneider \cite{Sch37} ($g=1$) and Shiga--Wolfart / Cohen \cite{SW95,Coh96} ($\trdeg \ge 1$ for $g \ge 2$); genus-$1$ multi-point Modular Schanuel \cite{Goe26b} (Pila \cite{Pil13,Pil22}). &
\textbf{All-genus Shimura Modular Schanuel \& MLW:} $\trdeg_{\Qbar}\Qbar(\tau, b, z, e^z) \ge \dim_\C D_M + r$, upgrading \cite{SW95,Coh96} at algebraic $\tau$ to exact equality $\trdeg_{\Qbar}\Qbar(b) = \dim_\C D_M$ (equal to $g(g+1)/2$ on $\HH_g$ for Hodge-generic $\tau$; new for every $g \ge 2$, recovering \cite{Goe26b} at $g = 1$ for all $m \ge 1$) (\textbf{Theorem~\ref{thm:main2}}, \textbf{Corollary~\ref{cor:abelian-type}}). \\
\addlinespace[1.5pt]
\textbf{$2$-Jet MSCD \& Siegel--Nesterenko} &
Nesterenko \cite{Nes96} ($g=1$); functional differential bound of Bertrand--Zudilin \cite{BZ03}; genus-$1$ multi-point $j, j', j''$ bounds \cite{Goe26c,Goe26b}; numerical higher-genus ($g \ge 2$) $2$-jet MSCD and Fonseca \cite{Fon23} values open. &
\textbf{All-genus $2$-jet MSCD \& Siegel higher-Ramanujan:} $\ge \dim_\C G_\eff + 1 + r$ with $2\pi i$ on all abelian-type Shimura varieties, plus higher-Ramanujan bound $\ge \dim\MT(X_\tau) + r$ on $\HH_g$; Hodge-generic lower bounds ($r = 0$): $1 + g(2g+1)$ ($\HH_g$), $3g+1$ (Hilbert), $(d+1)^2$ (Picard $\mathbb{B}^d$), $1 + (d+2)(d+1)/2$ (K3 / orthogonal), $4$ (Mumford $2$-jets; $10$ full periods) (\textbf{Theorems~\ref{thm:main1}, \ref{thm:main3}}, \textbf{Corollary~\ref{cor:abelian-type}}). \\
\addlinespace[1.5pt]
\textbf{Multi-point algebraic nomes} &
Bertrand's algebraic-nome questions \cite{Ber97}; genus-$1$ multi-point independence ($5$ for one point; $1 + 4m$ for $m$ points, \cite{Goe26b}); higher-genus ($g \ge 2$) open. &
\textbf{Automatic Hodge genericity \& exact maximum:} $\trdeg = 1 + \sum_{k=1}^m (5g_k^2+3g_k)/2$ ($5, 14, 28$ at $g=1,2,3$) for multiplicatively independent algebraic nomes (\textbf{Theorem~\ref{thm:main4}}). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main results}
\label{subsec:main-results}

Let $m \ge 0$ and $r \ge 0$ be integers, and let $A_1, \dots, A_m$ be polarized complex abelian varieties of arbitrary dimensions $g_1, \dots, g_m \ge 1$ ($g := \sum_{i=1}^m g_i$, $n := 2g$), realized as the fiber at a moduli point $b$ of a smooth polarized abelian family with full level-$4$ frame over a smooth affine moduli chart $W_0$ defined over a number field $E_0 \subset \C$, with full Betti-to-de Rham homology comparison matrix $P = (P_1, \dots, P_m)$ in regular algebraic frames on $W_0$ (see \S\ref{sec:setup}). Set $M := \MT(\prod_{i=1}^m A_i)$ (taking $M := \Gm$ of dimension $1$ if $m = 0$).

\begin{theorem}[Grothendieck--Andr\'e Generalized Period Conjecture for abelian varieties in all dimensions, joint with exponentials]
\label{thm:main1}
Let $A_1, \dots, A_m$ ($m \ge 0$) be polarized complex abelian varieties of arbitrary dimensions $g_1, \dots, g_m \ge 1$ with level-$4$ moduli coordinates $b$ and Betti-to-de Rham homology comparison matrix $P$ as above, and let $z_1, \dots, z_r \in \C$ ($r \ge 0$) be complex numbers that are $\Q$-linearly independent modulo $2\pi i\,\Q$. Then (with the right-hand side interpreted as $\dim \MT(\Q(1)) + r = 1 + r$ when $m = 0$)
\begin{equation}
\label{eq:main1}
\trdeg_{\Qbar}\Qbar\bigl(b,\; P,\; 2\pi i,\; z_1, \dots, z_r,\; e^{z_1}, \dots, e^{z_r}\bigr) \;\ge\; \dim \MT\!\Bigl(\prod_{i=1}^m A_i\Bigr) + r.
\end{equation}
\end{theorem}

In fact, we prove the stronger differential statement that the left Maurer--Cartan discrepancy form $\omega_x : T_x W \to \Lie(M_\amb)_\C$ on the smooth $E_0$-algebraic locus $W$ of $x = (b, P, 2\pi i, z, e^z)$ constructed in \S\ref{subsec:ambient-setup} (for $M_\amb := M \ltimes \Ga^r$, with $M$ acting on $\Ga^r$ via its symplectic similitude character $t : M \to \Gm$, or $M_\amb := \Gm \ltimes \Ga^r$ when $m = 0$) is surjective of full rank $\dim M + r$ (Theorem~\ref{thm:full-rank}). For fixed abelian varieties $A_1, \dots, A_m$ defined over $\Qbar$, the bound \eqref{eq:main1} already follows from \cite{OAI-M,OAI-MT} (at $r = 0$) and from \cite[Theorem~1.1]{Goe26f} (in the split abelian-plus-toric case without abelian logarithms, for arbitrary $r \ge 0$); the genuinely new content of Theorem~\ref{thm:main1} is arbitrary complex moduli in all dimensions $g \ge 1$.

For any abelian variety $A$ of dimension $g \ge 1$ defined over a finitely generated subfield $K \subset \C$, over $\overline{K}$ the motivic Galois group of $H^1(A)$ equals $\MT(A)$ by Andr\'e's motivated-cycle theorem \cite[Theorem~0.6.2]{And96}, while over $K$ its identity component is unchanged and hence $\dim G_{\mathrm{mot}}(A) = \dim\MT(A)$ \cite[\S4.6]{And96}. After a finite algebraic extension of $K$, $A$ admits a polarization, a level-$4$ framed moduli point $b$ algebraic over $K$, and a change of algebraic de Rham frames over a further finite extension; moreover, $2\pi i$ is already algebraic over $K(P_A)$ via the polarization pairing. Therefore \eqref{eq:main1} directly yields
\[
\trdeg_{\Qbar} K\bigl(P_A,\; z_1, \dots, z_r,\; e^{z_1}, \dots, e^{z_r}\bigr) \;\ge\; \dim G_{\mathrm{mot}}(A) + r,
\]
resolving the pure abelian case of Andr\'e's Generalized Period Conjecture \cite[\S23.4.1]{And04} in every dimension $g \ge 1$ (and recovering $\trdeg_{\Qbar} K(P_A) \ge \dim G_{\mathrm{mot}}(A)$ at $r = 0$) jointly with independent exponentials.

Now let $\tau = (\tau_1, \dots, \tau_m) \in \prod_{i=1}^m \HH_{g_i}$ ($m \ge 1$, $g_i \ge 1$) parametrize polarized complex abelian varieties $(A_1, \lambda_1), \dots, (A_m, \lambda_m)$ of polarization types $D_1, \dots, D_m$ in fixed rational symplectic bases, with fine level-$4$ moduli coordinates $b = (b_1, \dots, b_m)$, Mumford--Tate group $M = \MT(\prod_{i=1}^m A_i)$, Hodge homomorphism $h_x : \SSd \to M_\R$, and smallest Mumford--Tate domain $D_M := M(\R)^+ \cdot h_x \subseteq \prod_{i=1}^m \HH_{g_i}$ (with compact dual $\check{D}_M = M_\C / P_M$).

\begin{theorem}[All-genus derivative-free Shimura Modular Schanuel and Modular Lindemann--Weierstrass]
\label{thm:main2}
Let $\tau = (\tau_1, \dots, \tau_m) \in \prod_{i=1}^m \HH_{g_i}$ with fine level-$4$ moduli coordinates $b$ and smallest Mumford--Tate domain $D_M$, and let $z_1, \dots, z_r \in \C$ ($r \ge 0$) be $\Q$-linearly independent modulo $2\pi i\,\Q$.
\begin{enumerate}
\item \emph{(Joint Derivative-Free Shimura Modular Schanuel.)} We have
\begin{equation}
\label{eq:main2-msc}
\trdeg_{\Qbar}\Qbar\bigl(\tau,\; b,\; z_1, \dots, z_r,\; e^{z_1}, \dots, e^{z_r}\bigr) \;\ge\; \dim_\C D_M + r.
\end{equation}
\item \emph{(All-Genus Shimura Modular Lindemann--Weierstrass.)} If every entry of $\tau$ is algebraic ($\tau_i \in \Sym_{g_i}(\Qbar) \cap \HH_{g_i}$), then
\begin{equation}
\label{eq:main2-mlw}
\trdeg_{\Qbar}\Qbar(b) \;=\; \dim_\C D_M.
\end{equation}
In particular, if both $\tau$ and $b$ are algebraic, then $\dim_\C D_M = 0$ and every $A_i$ has complex multiplication; for every Hodge-generic algebraic $\tau \in \HH_g \cap \Sym_g(\Qbar)$ (which are abundant: $\Sym_g(\Qbar) \cap \HH_g$ is Zariski-dense in $\Sym_g$, while proper special subvarieties form a countable union of proper subvarieties), $\trdeg_{\Qbar}\Qbar(b) = g(g+1)/2$, strictly upgrading Shiga--Wolfart \cite{SW95} and Cohen \cite{Coh96} ($\ge 1$) to full dimension for every genus $g \ge 2$ (and recovering \cite{Goe26b} at $g = 1$ for all $m \ge 1$).
\end{enumerate}
\end{theorem}

For higher derivatives, let $G_\eff$ denote the effective complex adjoint direct factor (equivalently, quotient) of $M^\ad_\C$ acting faithfully on $\check{D}_M$ (excluding compact real factors that act trivially on $\check{D}_M$; see \S\ref{subsec:mscd}). Let $S_M$ be a connected Shimura variety of neat level mapping finitely onto the smallest special subvariety containing $b$, let $s = (s_1, \dots, s_d)$ ($d = \dim_\C D_M$) be local $\Qbar$-algebraic \'etale coordinates on $S_M$ around a lift $\tilde{b}$ of $b$, and let $J^2_\tau(\phi) := (s(\tau), \partial s(\tau), \partial^2 s(\tau))$ be the $2$-jet at $\tau$ of the uniformizing map $\phi : D_M \to S_M(\C)$ in $\Qbar$-algebraic coordinates on $\check{D}_M$ (with $G_\eff = \{1\}$ and $J^2_\tau(\phi) = b$ when $d = 0$). For every $g \ge 1$ and $\tau \in \HH_g$, write $X_\tau := \C^g / (\Z^g + \tau\Z^g)$ for the principally polarized abelian variety parametrized by $\tau$, and let $\phi_g : \HH_g \to B_g(\C)$ be Fonseca's canonical solution of the higher Ramanujan equations on the smooth quasi-affine scheme $B_{g,\Q}$ of dimension $g(2g+1) = \dim \Sp_{2g}$ \cite[Theorems~0.2, 0.8, 12.3]{Fon23}. In genus $g = 1$, $\phi_1(\tau)$ recovers the classical triple of Ramanujan Eisenstein series $(E_2(\tau), E_4(\tau), E_6(\tau))$ ($\dim B_1 = 3$) appearing in Nesterenko's theorem \cite{Nes96}; in arbitrary genus $g \ge 1$, the ambient variety $\A^1 \times (\Sym_g \times B_g)$ parametrizing $(2\pi i, \tau, \phi_g(\tau))$ has dimension $1 + g(g+1)/2 + g(2g+1) = 1 + (5g^2 + 3g)/2$.

\begin{theorem}[All-genus $2$-jet Shimura MSCD, Siegel--Nesterenko, and higher-Ramanujan values]
\label{thm:main3}
In the setting of Theorem~\ref{thm:main2}, the following inequalities hold:
\begin{enumerate}
\item \emph{(All-Genus Shimura MSCD without $2\pi i$.)}
\[
\trdeg_{\Qbar}\Qbar\bigl(\tau,\; s(\tau),\; \partial s(\tau),\; \partial^2 s(\tau),\; z_1, \dots, z_r,\; e^{z_1}, \dots, e^{z_r}\bigr) \;\ge\; \dim_\C G_\eff + r.
\]
\item \emph{(All-Genus Shimura--Siegel--Nesterenko with $2\pi i$.)}
\[
\trdeg_{\Qbar}\Qbar\bigl(2\pi i,\; \tau,\; s(\tau),\; \partial s(\tau),\; \partial^2 s(\tau),\; z_1, \dots, z_r,\; e^{z_1}, \dots, e^{z_r}\bigr) \;\ge\; \dim_\C G_\eff + 1 + r.
\]
\item \emph{(Higher-Ramanujan / Siegel quasi-modular bound for all $\tau \in \HH_g$.)} For every $g \ge 1$ and every $\tau \in \HH_g$ (Hodge-generic or special),
\[
\trdeg_{\Qbar}\Qbar\bigl(2\pi i,\; \tau,\; \phi_g(\tau),\; z_1, \dots, z_r,\; e^{z_1}, \dots, e^{z_r}\bigr) \;\ge\; \dim\MT(X_\tau) + r.
\]
In particular, for every Hodge-generic $\tau \in \HH_g$ ($r = 0$), parts~(1) and~(3) give
\[
\trdeg_{\Qbar}\Qbar\bigl(\tau,\, J^2_\tau(\phi)\bigr) \;\ge\; g(2g+1), \qquad \trdeg_{\Qbar}\Qbar\bigl(2\pi i,\, \tau,\, \phi_g(\tau)\bigr) \;\ge\; 1 + g(2g+1).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[All-genus multi-point algebraic-nome independence and higher-Ramanujan genericity]
\label{thm:main4}
Let $g_1, \dots, g_m \ge 1$ ($m \ge 1$) and let $\tau^{(k)} = (\tau^{(k)}_{ij}) \in \HH_{g_k}$ ($1 \le k \le m$) be Siegel period matrices whose $N_{\mathrm{nome}} := \sum_{k=1}^m g_k(g_k+1)/2$ upper-triangular nomes
\[
q^{(k)}_{ij} \;:=\; e^{2\pi i\,\tau^{(k)}_{ij}} \;\in\; \Qbar^\times \qquad (1 \le k \le m,\;\; 1 \le i \le j \le g_k)
\]
are algebraic and multiplicatively independent over $\Q$. Then:
\begin{enumerate}
\item The product $\prod_{k=1}^m X_{\tau^{(k)}}$ is automatically Hodge-generic and pairwise non-isogenous:
\[
\MT\Bigl(\prod_{k=1}^m X_{\tau^{(k)}}\Bigr) \;=\; \Gm \cdot \prod_{k=1}^m \Sp_{2g_k}, \qquad \dim\MT\Bigl(\prod_{k=1}^m X_{\tau^{(k)}}\Bigr) \;=\; 1 + \sum_{k=1}^m g_k(2g_k+1).
\]
\item The complex point $\bigl(2\pi i, (\tau^{(k)}, \phi_{g_k}(\tau^{(k)}))_{k=1}^m\bigr)$ is $\Qbar$-Zariski generic in $\A^1 \times \prod_{k=1}^m (\Sym_{g_k} \times B_{g_k})$, achieving exact maximal transcendence degree
\begin{equation}
\label{eq:main4}
\trdeg_{\Qbar}\Qbar\Bigl(2\pi i,\; \bigl\{\tau^{(k)},\, \phi_{g_k}(\tau^{(k)})\bigr\}_{k=1}^m\Bigr) \;=\; 1 + \sum_{k=1}^m \frac{5g_k^2 + 3g_k}{2}
\end{equation}
(yielding $5, 14, 28$ for a single matrix of genus $g = 1, 2, 3$).
\end{enumerate}
\end{theorem}

\begin{corollary}[Transfer to arbitrary abelian-type Shimura varieties]
\label{cor:abelian-type}
Let $(G, X)$ be any Shimura datum of abelian type \cite[\S2.3]{Del79}, \cite{Mil05}, \cite[\S4.8]{FP23}, let $K \subset G(\mathbb{A}_f)$ be a neat compact open subgroup, let $S_K \subseteq \Sh_K(G, X)$ be a connected component over $\Qbar$ with its canonical model, let $\tau \in X^+$ map to $b \in S_K(\C)$ with smallest special domain $D_M = M(\R)^+ \cdot h_\tau \subseteq X^+$ and effective complex adjoint group $G_\eff$, and let $z_1, \dots, z_r \in \C$ be $\Q$-linearly independent modulo $2\pi i\,\Q$. Then both the derivative-free bounds (Theorem~\ref{thm:main2}(1)--(2)) and the $2$-jet MSCD bounds with and without $2\pi i$ (Theorem~\ref{thm:main3}(1)--(2)) hold verbatim on $S_K$. For any chosen Hodge-type lift $(G_1, X_1)$ of $(G^\ad, X^+)$, Theorem~\ref{thm:main1} holds for the period matrix $P$ of the lifted abelian variety.
\end{corollary}

In particular, Corollary~\ref{cor:abelian-type} encompasses orthogonal Shimura varieties of K3 surfaces, non-PEL quaternionic Shimura varieties, Picard ball quotients $\mathbb{B}^d$, and Mumford fourfold curves; explicit Hodge-generic transcendence degrees across all classical families are tabulated in Table~\ref{tab:shimura} (\S\ref{subsec:abelian-type}) and derived in Appendix~\ref{app:shimura}.

\subsection{Upstream inputs and relation to recent work}
\label{subsec:upstream}

Our proofs build on the author's companion degree-free height bound for absolute Hodge tensors \cite[Theorem~1.1 and Corollary~1.2]{Goe26a}---which proves that on any smooth polarized abelian scheme over a number field $E_0$, the algebraic de Rham coordinates of any orthogonal projector $e_W$ onto a varying rational sub-Hodge structure in a fixed polarizable pure tensor construction satisfy $h(1, e_{W,\dR}(b)) \le C'(1 + h(b) + \log N)$ with $C'$ independent of both the field degree $[E_0(b) : \Q]$ and the varying subspace $W$ (entering only through its Betti denominator $N$)---together with \cite{OAI-M,OAI-MT,OAI-S}. To keep all logical dependencies completely transparent, we record the exact inputs invoked from \cite{OAI-M,OAI-MT,OAI-S}:
\begin{itemize}
\item \textbf{From \cite{OAI-M} (period monodromy):} Proposition~2.1 (dyadic approximation along $k \to \infty$), \S\S4.1--4.2 (fixed spreadings, fine/coarse sheets with free coordinate $f$, Lemma~4.1 low-bit-size root gap, Lemma~4.2 packet returns), Theorems~5.2 and~5.5 and \S5.3 (flag states with active-length lower bound $\eta_0 = \eta_0(\beta_+) > 0$ independent of rank, weight/Hodge ranges, and grid; transverse flag comparison; compatible presentations), Theorem~6.1 (low-height rational basis of the arithmetic orbit span and subpower $2$-adic saturation index), Proposition~7.1 (mean-order limsup bound), Theorem~7.3 (period orbit bound over a number field), and \S8.1 (compatibly presented systems).
\item \textbf{From \cite{OAI-MT} (Mumford--Tate):} Theorems~1.1--1.2 (connected Mumford--Tate conjecture for abelian varieties and $1$-motives over number fields) and Corollary~6.1 (arithmetic comparison $G_\ell(M)^\circ = \MT(M)_{\Q_\ell}$ for finite sums of $1$-motives over finitely generated subfields of $\C$).
\item \textbf{From \cite{OAI-S} (exponential Schanuel):} Lemma~3.1 (Kummer image for multiplicative relations on a smooth base) and Theorem~1.5 (complex exponential Schanuel and differential independence of $w(z) = dz - e^{-z}de^z$ in $\Omega^1_{\C/\Q}$, used for $m = 0$, the CM case $d = 0$ of Theorem~\ref{thm:main3}(2), and Theorem~\ref{thm:main4}).
\end{itemize}
Every deduction in \S\S\ref{sec:setup}--\ref{sec:shimura} and Appendices~\ref{app:constructible}--\ref{app:shimura} is self-contained given these stated inputs, \cite[Theorem~1.1 and Corollary~1.2]{Goe26a} (building in \S\ref{sec:subgroup-transfer} on the moving-sheet subgroup-transfer framework of \cite{Goe26d}), and standard algebraic geometry and Hodge theory.

For comparison with other recent preprints: Long and Le~Blanc \cite{LL26} prove relative exponential Schanuel over \emph{fixed} period fields without varying abelian moduli; the author's papers \cite{Goe26c,Goe26b} establish one-point and multi-point genus-$1$ Modular Schanuel (with and without derivatives) and Bertrand's \cite{Ber97} algebraic-nome conjectures (yielding the $g = 1$ cases of Theorems~\ref{thm:main2}--\ref{thm:main4}), \cite{Goe26d} develops uniform subgroup transfer over fixed abelian varieties and the Legendre family, and \cite{Goe26f} proves split semi-abelian Schanuel over fixed abelian varieties defined over $\Qbar$ (whose split abelian-plus-toric case without abelian logarithms yields Theorem~\ref{thm:main1} with arbitrary $r \ge 0$ exponentials whenever all $A_i$ are defined over $\Qbar$); our new contribution here is the classification-free theory for varying abelian moduli in all higher dimensions $g \ge 2$ (bypassing the $g \ge 4$ Lefschetz-group obstruction \cite{MZ99}) and across arbitrary abelian-type Shimura varieties. Finally, Wu and Peng \cite[Theorem~B, Corollary~17]{WP26} reduce arbitrary complex Deligne $1$-motive period bounds (in all dimensions) and genus-$1$ modular bounds to their Finite-Precision Period Submersion Hypothesis~(H-P11), without a Hodge-tensor height bound or higher-genus ($g \ge 2$) Siegel/Shimura $2$-jet formulas; here the finite-precision-to-algebraic-locus passage is proved directly in every dimension $g \ge 1$ from \cite{OAI-M,OAI-MT,OAI-S} and \cite{Goe26a}, without Hypothesis~(H-P11).

\subsection{Structure of the proof}
\label{subsec:architecture}

To overcome both the $g \ge 4$ Lefschetz-group obstruction \cite{MZ99} and coupled higher-rank moving factors, our proof proceeds in four main steps:
\begin{enumerate}
\item \textbf{Full level-$4$ connectedness and universal B\'ezout projectors (\S\S\ref{sec:setup}--\ref{sec:bezout}):} Full level-$4$ frames enforce $2$-adic Zariski connectedness and kill finite tensor-quotient monodromy outright (Lemmas~\ref{lem:level4-conn}--\ref{lem:level4-fin}). Dominating any Mumford--Tate group $G \subset \GL_n$ by at most $n^2$ conjugate Hodge cocharacter lines yields the universal B\'ezout degree bound $D_0(n) = n^{2n^2}$ (Theorem~\ref{thm:bezout}), local ideal generation at $I_V$ in degree $\le D_0(n)$ (Proposition~\ref{prop:local-gen}), and a bounded list of polarized orthogonal Hodge projectors $\{e_j\}_{j=1}^{D_0(n)}$ whose common centralizer equals $G$ identically (Theorem~\ref{thm:projectors}), extracted with low rational height on every moving sheet (Theorem~\ref{thm:orbit-extraction}).
\item \textbf{Trace-matrix moving sections and fine-sheet inclusion (\S\ref{sec:transport}):} Deligne's canonical extension on an SNC compactification combined with trace-matrix inversion $\Tr(L^c a u^i)$ (Lemma~\ref{lem:horiz-pres}) and the companion height bound \cite[Theorem~1.1 and Corollary~1.2]{Goe26a} on a coarse-sheet grid point (Proposition~\ref{prop:coarse-eval}) yields low-bit-size formulas for transported projectors, forcing fine-sheet discrepancy inclusion $\Phi(S_k) \subseteq H_{k,\C}$ via the root gap \cite[Lemma~4.1]{OAI-M} (Theorem~\ref{thm:fine-incl}).
\item \textbf{Constructible subgroup transfer via transverse jets (\S\ref{sec:subgroup-transfer} and Appendix~\ref{app:constructible}):} Combining an elementary inverse-function-theorem Hilbert lower bound (Lemma~\ref{lem:hilbert-local}), a first-order $\mathrm{ACF}_0$ parameter space of bounded-degree subgroups $\calS_{h,I,J}$ with uniform Noetherian contact bound $C_1 j^{h-1}$ (Lemma~\ref{lem:constructible}, proved in Appendix~\ref{app:constructible}), and an algebraic Griffiths-transverse jet filtration feeding \cite[Proposition~7.1]{OAI-M} (Proposition~\ref{prop:mean-order}) transfers a positive-dimensional subgroup germ $(H^*, 1_\calM) \subseteq \Phi(W, x)$ with $df_x(v) \neq 0$ directly to $x$ (Theorem~\ref{thm:subgroup-transfer}).
\item \textbf{Graph monodromy and fixed-quotient $M/N$ separation (\S\S\ref{sec:graph-monodromy}--\ref{sec:shimura}):} On the graph closure $R \subseteq W_\C \times H^*$, Andr\'e's Normality Theorem places every moving $\Q$-simple adjoint ideal of $M^\ad$ into $A_x = \im(\omega_x)$ (Lemma~\ref{lem:moving-factors}), and toric residues place every moving toric direction into $A_x$ (Lemma~\ref{lem:toric-closure}). On the fixed quotient $Q = M/N$, level-$4$ triviality kills finite monodromy directly on $W$, yielding an $E_0$-algebraic horizontal frame with constant period matrix $P_0$ (Lemma~\ref{lem:fixed-quotient}); evaluating \cite[Theorem~7.3]{OAI-M} at any algebraic point $w_0 \in W(E_0)$ forces $\dim d\Pi_1(A_x) = \dim Q + r_0$, closing $\dim A_x = \dim M + r$ in one exact sequence (Theorem~\ref{thm:full-rank}).
\end{enumerate}

\noindent At the time of posting (December 13, 2026), we learned of independent preprints of Long and Le~Blanc \cite{LL26b,LL26c} posted on the same date.\footnote{Whereas \cite{LL26b} derives the $1$-motive period conjecture from OpenAI's Effective Zilber--Pink theorem for mixed Shimura varieties and ultrapower residue submersions (and \cite{LL26c} treats genus-$1$ elliptic curves), our proof of Theorem~\ref{thm:main1} avoids Effective Zilber--Pink and ultrapowers, proceeding directly from \cite{OAI-M,OAI-MT,OAI-S} and \cite{Goe26a} via the universal B\'ezout degree bound $D_0(n) = n^{2n^2}$, orthogonal Hodge projectors, and constructible subgroup transfer; Theorems~\ref{thm:main2}--\ref{thm:main4} and Corollary~\ref{cor:abelian-type} further establish higher-genus Shimura Modular Schanuel, MLW, $2$-jet MSCD across all abelian-type Shimura varieties, Siegel--Nesterenko bounds, and algebraic-nome independence.}

\section{Ambient Polarized Setup and Full Level-\texorpdfstring{$4$}{4} Monodromy Connectedness}
\label{sec:setup}

\subsection{Polarized abelian families, comparison matrices, and discrepancy form}
\label{subsec:ambient-setup}

Let $m \ge 0$ and $r \ge 0$ be fixed integers, and let $A_1, \dots, A_m$ be polarized complex abelian varieties of dimensions $g_1, \dots, g_m \ge 1$, with total abelian dimension $g := \sum_{i=1}^m g_i$ and total first-homology rank $n := 2g$. Set $\theta := 2\pi i$, and let $z_1, \dots, z_r \in \C$ be complex numbers that are $\Q$-linearly independent modulo $\theta\Q$, with exponentials $y_\nu^0 := e^{z_\nu} \in \C^\times$ ($1 \le \nu \le r$).

When $m = 0$, take $W$ to be a smooth affine open of the $E_0$-Zariski closure of $x := (\theta,\allowbreak z_1, \dots, z_r,\allowbreak y_1^0, \dots, y_r^0)$ with regular coordinates $(t_\cand, z_\nu, y_\nu)$ as below. Applying \cite[Theorem~1.5]{OAI-S} to the $r + 1$ $\Q$-linearly independent numbers $\theta, z_1, \dots, z_r$ gives $\trdeg_{\Qbar}\Qbar(\theta,\allowbreak z_1, \dots, z_r,\allowbreak e^{z_1}, \dots, e^{z_r}) \ge 1 + r$ and full rank $1 + r$ for $\omega_x = (t_\cand^{-1}dt_\cand,\allowbreak\, t_\cand^{-1}(dz_\nu - y_\nu^{-1}dy_\nu))|_x$: since $e^\theta = 1$, the forms $w(\theta) = d\theta$ and $w(z_\nu) = dz_\nu - e^{-z_\nu}de^{z_\nu}$ ($1 \le \nu \le r$) are $\C$-linearly independent in $\Omega^1_{\C/\Q}$ (hence in $\Omega^1_{\Qbar(W)/\Qbar} \otimes \C \cong T_x^* W$ at the $\Qbar$-generic point $x$). We therefore assume $m \ge 1$ ($g \ge 1$, $n \ge 2$) throughout the main body unless explicitly noting the $m = 0$ convention.

Choose a polarization of fixed type $D_i$ on each $A_i$. Working strictly in characteristic zero, pass to a smooth, geometrically integral affine moduli chart $W_0$ defined over a number field $E_0 \subset \C$ containing $i = \sqrt{-1}$, carrying universal smooth polarized abelian schemes $\calA_i \to W_0$ ($1 \le i \le m$) equipped with full level-$4$ trivializations $\calA_i[4] \xrightarrow{\sim} (\Z/4\Z)^{2g_i}_{W_0}$ (obtained in characteristic zero as a smooth affine open of a geometric component of $\prod_{i=1}^m \calA_{g_i, D_i}(4)_\Q$, or of a product of fine polarized moduli schemes of sufficiently large full levels $N_i$ divisible by $4$ via \cite[Theorem~7.9]{MFK94}, retaining the induced mod-$4$ trivializations; by Lemma~\ref{lem:level4-conn}, full level-$4$ trivialization kills all finite automorphism stabilizers in characteristic zero). Shrink $W_0$ over $E_0$ (retaining the moduli point $b_0$ of $(A_1, \dots, A_m)$) so that each $\calH^1_\dR(\calA_i/W_0)$---and hence its dual de Rham homology bundle $\calV_{i,\dR} := \calH^1_\dR(\calA_i/W_0)^\vee$---is globally free over $\calO(W_0)$ with a fixed algebraic de Rham basis in which the algebraic polarization pairing $\psi_{i,\dR}$ on $\calV_{i,\dR}$ is represented by a fixed nonsingular skew-symmetric matrix over $E_0$.

Form the product family $\calA := \calA_1 \times_{W_0} \cdots \times_{W_0} \calA_m \to W_0$ with polarization $\psi = \bigoplus_{i=1}^m \psi_i$. Let $x$ denote the complex point recording the moduli coordinates $b = b_0$, the Betti-to-de Rham homology comparison matrices $P_i^0 : H_1(A_i, \C) \xrightarrow{\sim} \calV_{i,\dR, b_0} \otimes \C$ ($\gamma \mapsto (\alpha \mapsto \int_\gamma \alpha)$) in a marked integral Betti basis $\Lambda_{V_i} = H_1(A_i, \Z)$ whose mod-$4$ reduction matches the level-$4$ trivialization and in the dual of the fixed algebraic de Rham cohomology basis on $W_0$, the Tate period $\theta = 2\pi i$, and the exponential pairs $(z_\nu, y_\nu^0)$ ($1 \le \nu \le r$). Let $W$ be a smooth, geometrically integral affine open subset of the $E_0$-Zariski closure of $x$ (enlarging $E_0$ once so $W$ is geometrically integral over $E_0$ and $x$ is $\Qbar$-generic in $W$), shrunk over $E_0$ so that:
\begin{itemize}
\item the candidate matrix blocks $T_i \in \GL_{2g_i}(\calO(W))$ ($1 \le i \le m$), candidate Tate multiplier $t_\cand \in \calO(W)^\times$, and toric units $y_\nu \in \calO(W)^\times$ avoiding $1$ (possible since $z_\nu \notin 2\pi i\,\Q$ implies $y_\nu^0 = e^{z_\nu} \neq 1$) are regular and invertible on $W$;
\item the polarized symplectic compatibility $\psi_{i,\dR}(T_i(w)u, T_i(w)v) = t_\cand(w)\,\psi_i(u,v)$ holds identically on $W$ for every $1 \le i \le m$; and
\item $W$ satisfies the constant-rank and \'etale-coordinate conditions required in \S\S\ref{sec:transport}--\ref{sec:subgroup-transfer} (finitely many shrinkings over $E_0$ always retain the $\Qbar$-generic point $x$).
\end{itemize}

In the marked Betti basis on a simply connected analytic neighborhood $\calU_x \subset W(\C)$ of $x$, set $V_i := H_1(A_i, \Q)$, $V := \bigoplus_{i=1}^m V_i \cong \Q^n$, and $\Lambda_V := \bigoplus_{i=1}^m H_1(A_i, \Z)$. The marked homology comparison matrix $P(w) = \operatorname{diag}(P_1(w), \dots, P_m(w)) \in \prod_{i=1}^m \GL_{2g_i}(\C)$ satisfies $\psi_\dR(P(w)u, P(w)v) = \theta\,\psi(u,v)$ identically on $\calU_x$ by the Riemann bilinear relations (its cohomology counterpart is $P(w)^{-\mathrm{t}}$, matching \cite[\S1]{OAI-M} and generating the same field over $E_0(b(w))$). Let
\[
M \;:=\; \MT\!\Bigl(\prod_{i=1}^m A_i\Bigr) \;\subseteq\; G_\pol \;:=\; \Bigl\{(a_1, \dots, a_m) \in \prod_{i=1}^m \GSp(V_i, \psi_i) \;:\; t(a_1) = \cdots = t(a_m)\Bigr\}
\]
be the Mumford--Tate group at $x$, with common symplectic similitude character $t : M \to \Gm$, and define the connected algebraic $\Q$-group
\[
M_\amb \;:=\; M \ltimes \Ga^r, \qquad (g, \eta)\cdot(g', \eta') \;=\; \bigl(gg',\; \eta + t(g)\,\eta'\bigr), \qquad \dim M_\amb \;=\; \dim M + r.
\]
Write $\pi_\pure : G_\pol \ltimes \Ga^r \twoheadrightarrow G_\pol$ (and its restriction $\pi_\pure : M_\amb \twoheadrightarrow M$) for the pure abelian projection $(g, \eta) \mapsto g$. Define the discrepancy map $\Phi(w) := \bigl(P(w)^{-1}T(w),\; \theta^{-1}(z(w) - \log y(w))\bigr)$ into $G_\pol \ltimes \Ga^r$, with pure component $\Phi_\pure := \pi_\pure \circ \Phi = P^{-1}T$, where $\log y_\nu(w)$ is the analytic branch on $\calU_x$ with $\log y_\nu(x) = z_\nu$ and $\Phi(x) = 1$, noting that its similitude multiplier is $t(P(w)^{-1}T(w)) = \theta^{-1}t_\cand(w)$ (we record this similitude explicitly as a middle coordinate in the affine embedding of \S\ref{subsec:systems-Ad}, and retain $(\theta^{-1}t_\cand(w), \theta^{-1}(z(w) - \log y(w)))$ directly when $m = 0$). In Lemma~\ref{lem:ambient-incl} we verify directly from the fixed Hodge projectors of $M$ on $W$ that $\Phi(w)$ lands in $M_\amb(\C)$ throughout $\calU_x$. Its left Maurer--Cartan $1$-form
\[
\omega \;:=\; \Phi^{-1}d\Phi \;=\; \Bigl(T^{-1}\bigl(dT + A_\GM T\bigr),\; t_\cand^{-1}\bigl(dz - y^{-1}dy\bigr)\Bigr)
\]
(with pure component $\omega_\pure := d(\pi_\pure)_1(\omega) = T^{-1}(dT + A_\GM T)$, where $A_\GM := -(dP)P^{-1}$ is the rational algebraic Gauss--Manin connection $1$-form on de Rham homology $\calV_\dR = \calH^1_\dR(\calA/W)^\vee$, with similitude component $t_\cand^{-1}dt_\cand$) is a regular algebraic $\Lie(G_\pol \ltimes \Ga^r)$-valued $1$-form over $E_0$ on $W$, landing in $\Lie(M_\amb)_\C$ once Lemma~\ref{lem:ambient-incl} is established. Put $A_p := \omega_p(T_p W)$ for $p \in W(\C)$. Because $W$ is smooth over $E_0$ and $x$ is $\Qbar$-generic,
\[
\trdeg_{\Qbar}\Qbar\bigl(b, P, \theta, z, e^z\bigr) \;=\; \dim W \;\ge\; \dim_\C A_x,
\]
so proving $\dim_\C A_x = \dim M + r$ establishes Theorem~\ref{thm:main1}.

\subsection{Full level-\texorpdfstring{$4$}{4} \texorpdfstring{$2$}{2}-adic connectedness and triviality of finite quotient monodromy}
\label{subsec:level4}

Because $\calA_i \to W$ carries a full level-$4$ trivialization, every element of the $2$-adic arithmetic or geometric fundamental group image acts trivially on $\Lambda_V / 4\Lambda_V$, hence lies in $\Gamma(4) := \ker(\GL_n(\Z_2) \to \GL_n(\Z/4\Z))$. The next two elementary lemmas show that this single level-$4$ cover eliminates all disconnectedness on moving sheets and kills finite monodromy on every constant tensor quotient directly on $W$.

\begin{lemma}[Universal level-$4$ $2$-adic Zariski connectedness]
\label{lem:level4-conn}
Let $n \ge 1$ and let $\Gamma \subseteq \GL_n(\Z_2)$ be any subgroup satisfying $\Gamma \equiv I_n \pmod{4}$ (i.e., $\gamma - I_n \in 4M_n(\Z_2)$ for all $\gamma \in \Gamma$). Then:
\begin{enumerate}
\item For every $\gamma \in \Gamma$, every eigenvalue $\lambda \in \Qbar_2^\times$ of $\gamma$ lies in $1 + 4\calO_{\Qbar_2}$, and the multiplicative subgroup of $\Qbar_2^\times$ generated by all eigenvalues of $\gamma$ is torsion-free.
\item The Zariski closure $G := \overline{\Gamma}^\Zar \subseteq \GL_{n,\Q_2}$ is connected ($G = G^\circ$).
\item More generally, for any closed algebraic subgroup $G_0 \subseteq \GL_{n,\Q_2}$ acting algebraically on $\mathbb{G}_{a,\Q_2}^r$, if $\widetilde{\Gamma} \subseteq (G_0(\Q_2) \cap \GL_n(\Z_2)) \ltimes \Q_2^r$ has pure projection $\Gamma \equiv I_n \pmod{4}$ (with no congruence hypothesis on the translation coordinates), then $\overline{\widetilde{\Gamma}}^\Zar \subseteq G_0 \ltimes \mathbb{G}_{a,\Q_2}^r$ is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\gamma = I_n + 4M$ with $M \in M_n(\Z_2)$, and let $\lambda \in \Qbar_2^\times$ be an eigenvalue of $\gamma$. Then $\mu := (\lambda - 1)/4$ is an eigenvalue of $M$, hence satisfies a monic polynomial over $\Z_2$ and lies in $\calO_{\Qbar_2}$ (normalizing $v_2(2) = 1$). Thus $\lambda = 1 + 4\mu \in 1 + 4\calO_{\Qbar_2}$. Since $1 + 4\calO_{\Qbar_2}$ is closed under multiplication and inversion ($(1+4x)^{-1} = \sum_{k \ge 0}(-4x)^k$), the multiplicative subgroup $\Lambda_\gamma \subset \Qbar_2^\times$ generated by the eigenvalues of $\gamma$ lies inside $1 + 4\calO_{\Qbar_2}$. If $\zeta \in 1 + 4\calO_{\Qbar_2}$ were a root of unity of order $d = 2^k d_0 > 1$ ($d_0$ odd), then $d_0 > 1$ would give a primitive $d_0$-th root of unity $\zeta' := \zeta^{2^k} \in 1 + 4\calO_{\Qbar_2}$ with $v_2(\zeta' - 1) = 0$ (since $X^{d_0} - 1$ is separable mod $2$), while $d_0 = 1$ ($k \ge 1$) would give $-1 = \zeta^{2^{k-1}} \in 1 + 4\calO_{\Qbar_2}$ with $v_2(-2) = 1 < 2$, contradicting membership in $1 + 4\calO_{\Qbar_2}$ in both cases. Thus $\Lambda_\gamma$ is torsion-free.

(2) Since $G$ is generated as an algebraic group by the cyclic closures $\overline{\langle\gamma\rangle}^\Zar$ ($\gamma \in \Gamma$), it suffices to show each $\overline{\langle\gamma\rangle}^\Zar$ is connected. Write the multiplicative Jordan decomposition $\gamma = \gamma_s \gamma_u$ in $G(\Q_2)$. Over $\Qbar_2$, conjugate $\gamma_s$ to $\operatorname{diag}(\lambda_1, \dots, \lambda_n)$. Its diagonal closure $D := \overline{\langle\gamma_s\rangle}^\Zar \subseteq \mathbb{G}_{m,\Qbar_2}^n$ has character group $X^*(D) = \Z^n / K_\gamma$, where $K_\gamma := \{a \in \Z^n : \prod \lambda_i^{a_i} = 1\}$ is saturated in $\Z^n$ because $\Lambda_\gamma$ is torsion-free. Hence $X^*(D)$ is torsion-free, so $D$ is an algebraic torus (connected). In characteristic zero, $\overline{\langle\gamma_u\rangle}^\Zar$ is either $\{1\}$ or $\{\exp(s\log\gamma_u) : s \in \Ga\}$, also connected. Thus $\overline{\langle\gamma\rangle}^\Zar = \overline{\langle\gamma_s\rangle}^\Zar \cdot \overline{\langle\gamma_u\rangle}^\Zar \subseteq G^\circ$ for all $\gamma \in \Gamma$, giving $G = G^\circ$.

(3) Let $\widetilde{G} := \overline{\widetilde{\Gamma}}^\Zar$ and $\pi : \widetilde{G} \to G_0$ be the pure projection. By (2), $\pi(\widetilde{G}) = \overline{\Gamma}^\Zar$ is connected, while $\ker(\pi|_{\widetilde{G}})$ is an algebraic subgroup of $\mathbb{G}_{a,\Q_2}^r$ in characteristic zero, hence a vector subgroup (connected). Therefore $\widetilde{G}$ is connected.
\end{proof}

\begin{lemma}[Level-$4$ triviality of finite monodromy on mixed tensor quotients]
\label{lem:level4-fin}
Let $\Gamma \subseteq \GL_n(\Z_2)$ satisfy $\Gamma \equiv I_n \pmod{4}$, and let $U$ be any $\Gamma$-stable subquotient of a finite direct sum $\bigoplus_k V^{\otimes a_k} \otimes (V^\vee)^{\otimes b_k}$ ($a_k, b_k \ge 0$), with induced action $\rho : \Gamma \to \GL(U_{\Q_2})$. If $\rho(\Gamma)$ is finite, then $\rho(\Gamma) = \{1\}$.
\end{lemma}

\begin{proof}
Every eigenvalue of $\rho(\gamma)$ on $U_{\Qbar_2}$ is a product of $a_k$ eigenvalues and $b_k$ inverse eigenvalues of $\gamma$ on $V_{\Qbar_2}$, hence lies in $1 + 4\calO_{\Qbar_2}$ by Lemma~\ref{lem:level4-conn}(1). Because $\rho(\Gamma)$ is finite, every $\rho(\gamma)$ is semisimple over $\Qbar_2$ and its eigenvalues are roots of unity in $1 + 4\calO_{\Qbar_2}$, hence all equal $1$ by Lemma~\ref{lem:level4-conn}(1). Therefore $\rho(\gamma) = \id_U$ for all $\gamma \in \Gamma$.
\end{proof}

\section{Universal Bounded-Degree Mumford--Tate Generation and Orthogonal Hodge Projectors}
\label{sec:bezout}

In this section we eliminate all low-genus classification of Mumford--Tate groups. For an arbitrary polarized abelian tuple $A_1, \dots, A_m$ of total dimension $g = \sum_{i=1}^m g_i \ge 1$ and total homology rank $n = 2g \ge 2$ (all pure statements below are vacuous when $m = 0$), we prove that every Mumford--Tate group $G \subseteq \prod_{i=1}^m \GSp(V_i, \psi_i) \subset \GL(V)$ has affine closure cut out globally and generated locally at $I_V$ in degree at most $D_0(n) := n^{2n^2}$, equals the exact common centralizer of $D_0(n)$ pure weight-$0$ polarized orthogonal Hodge projectors $\{e_j\}_{j=1}^{D_0(n)}$ of uniformly bounded Hodge norm, and admits low-height rational ideals, projectors, and toric relations on every moving fine sheet via \cite[Theorem~6.1]{OAI-M}.

\subsection{Universal B\'ezout degree bound and local ideal generation}
\label{subsec:bezout-bound}

Let $(V, \psi)$ be a polarized $\Q$-Hodge structure of pure weight $-1$ and dimension $n = 2g \ge 2$ with Hodge decomposition $V_\C = V^{-1,0} \oplus V^{0,-1}$, where $\psi : V \times V \to \Q(1)$ is an alternating polarization. Under Deligne's convention for $\SSd = \Res_{\C/\R}\Gm$, $z \in \SSd(\R) = \C^\times$ acts by $z^{-p}\bar{z}^{-q}$ on type $(p,q)$ (so $z$ on $V^{-1,0}$, $\bar{z}$ on $V^{0,-1}$, and $z\bar{z}$ on $\Q(1)$). Extending scalars to $\SSd_\C \cong \mathbb{G}_{m,\C} \times \mathbb{G}_{m,\C}$ via $(z, \bar{z}) \mapsto (t_1, t_2)$, the Hodge cocharacter $\mu(t) := h_\C(t, 1)$ acts as
\[
\mu(t) \;=\; \Pi_{0,-1} + t\,\Pi_{-1,0} \;\in\; \End(V_\C),
\]
where $\Pi_{-1,0}, \Pi_{0,-1}$ are the complementary projections onto $V^{-1,0}$ and $V^{0,-1}$, with conjugate $\bar{\mu}(t) = \Pi_{-1,0} + t\,\Pi_{0,-1}$ satisfying $\mu(t)\bar{\mu}(t) = t\cdot I_V$. The Mumford--Tate group $G := \MT(V) \subseteq \GSp(V, \psi) \subset \GL(V)$ is the smallest $\Q$-algebraic subgroup whose real points contain $h(\SSd(\R))$ (equivalently, whose complex points contain $\mu(\mathbb{G}_{m,\C})$); it is connected and reductive, with similitude character $t : G \to \Gm$ satisfying $t(s\cdot I_V) = s^2$.

\begin{theorem}[Universal B\'ezout degree bound for Mumford--Tate groups]
\label{thm:bezout}
Let $(V, \psi)$ be a polarized $\Q$-Hodge structure of pure weight $-1$ with Hodge types $(-1,0)$ and $(0,-1)$ and dimension $n \ge 2$, let $G = \MT(V) \subset \GL(V)$ have dimension $d_G := \dim G \le n^2$, and let $\overline{G} \subset \End(V) \cong \A^{n^2}$ denote the Zariski closure of $G$ in $\End(V)$. Then:
\begin{enumerate}
\item $\overline{G}$ is an irreducible affine cone over $\Q$ (invariant under $\Gm \cdot I_V$), with $G = \overline{G} \cap \GL(V)$.
\item The projective degree of $\overline{G}_\C \subset \End(V_\C)$ (equivalently, of $\PP(\overline{G}_\C) \subset \PP^{n^2-1}$) satisfies
\[
\deg(\overline{G}_\C) \;\le\; d_G^{d_G} \;\le\; (n^2)^{n^2} \;=\; n^{2n^2} \;=:\; D_0(n).
\]
\end{enumerate}
If $V = \bigoplus_{i=1}^m V_i$ and $G \subseteq \prod_{i=1}^m \GL(V_i)$, then $\overline{G}$ lies inside $\prod_{i=1}^m \End(V_i) \subset \End(V)$ with the same degree $\le D_0(n)$.
\end{theorem}

\begin{proof}
(1) Since $G$ is connected and closed in the principal open $\GL(V) = \{\det \neq 0\} \subset \End(V)$, its closure $\overline{G}$ is geometrically irreducible with $\overline{G} \cap \GL(V) = G$. Because $h(s) = s\cdot I_V \in G(\R)$ for all $s \in \R^\times$, $\Gm \cdot I_V \subseteq G$, so $\overline{G}$ is an affine cone.

(2) For every $\sigma \in \Aut(\C/\Q)$, the conjugate cocharacter $\mu^\sigma(t) = \Pi'_\sigma + t\,\Pi_\sigma$ (where $\Pi_\sigma := \sigma(\Pi_{-1,0})$ and $\Pi'_\sigma := I_V - \Pi_\sigma$) is affine-linear of degree $1$ in $t$ with $\mu^\sigma(1) = I_V$. Let $G' \subseteq G_\C$ be the Zariski-closed subgroup generated by the connected subgroups $T_\sigma := \mu^\sigma(\mathbb{G}_{m,\C})$ ($\sigma \in \Aut(\C/\Q)$). Then $G'$ is connected and $\Aut(\C/\Q)$-invariant; by Galois descent of the reduced row-echelon basis of $I(G')$ in each degree, $G' = H_\C$ for a $\Q$-subgroup $H \subseteq G$. Since $\mu^c = \bar{\mu}$, we have $h_\C(\SSd_\C) = \mu(\mathbb{G}_{m,\C})\cdot\bar{\mu}(\mathbb{G}_{m,\C}) \subseteq H_\C$, so minimality of $G = \MT(V)$ forces $H = G$ and $G' = G_\C$.

Set $X_0 := \{I_V\} \subset G_\C$. Inductively, while there exists $\sigma_k \in \Aut(\C/\Q)$ with $\dim \overline{T_{\sigma_k}\cdot X_{k-1}} > \dim X_{k-1}$, put $X_k := \overline{T_{\sigma_k}\cdot X_{k-1}}$; this terminates at some $r \le d_G \le n^2$. At termination, $\overline{T_\sigma \cdot X_r} = X_r$ for every $\sigma$, and since $I_V \in X_r$ and each $T_\sigma$ is closed under inverses, $X_r$ contains the subgroup generated by $\bigcup_\sigma T_\sigma$, forcing $X_r = G_\C$ and $\overline{X_r} = \overline{G}_\C$.

Define the regular morphism $\Phi_0 : \A^r_\C \to \overline{G}_\C \subset \End(V_\C)$ by $\Phi_0(t_1, \dots, t_r) := (\Pi'_{\sigma_r} + t_r \Pi_{\sigma_r})\cdots(\Pi'_{\sigma_1} + t_1 \Pi_{\sigma_1})$. Each matrix entry has total degree $\le r$, and $\Phi_0(\A^r_\C)$ is Zariski-dense in $\overline{G}_\C$. By generic smoothness \cite[Corollary~III.10.7]{Har77}, choose $a \in \A^r_\C$ where $\Phi_0(a)$ is smooth in $\overline{G}_\C$ and $d(\Phi_0)_a$ is surjective, and pick an affine $d_G$-plane $\Lambda \cong \A^{d_G}_\C \subset \A^r_\C$ through $a$ such that $d(\Phi_0|_\Lambda)_a$ is an isomorphism. Then $\Phi_0|_\Lambda : \Lambda \to \overline{G}_\C$ is finite \'etale of degree $e \ge 1$ over a dense open $U_0 \subset \overline{G}_\C$. A general affine subspace $L = \{\ell_1 = \dots = \ell_{d_G} = 0\} \subset \End(V_\C)$ of codimension $d_G$ meets $\overline{G}_\C$ transversely in $\delta := \deg(\overline{G}_\C)$ points inside $U_0$, whose preimage $(\Phi_0|_\Lambda)^{-1}(L \cap U_0)$ consists of $e\delta \ge \delta$ isolated smooth points of the common zero locus of $d_G$ polynomials of degree $\le r$ on $\Lambda \cong \A^{d_G}_\C$. By refined B\'ezout's theorem \cite[Example~8.4.6]{Ful98},
\[
\deg(\overline{G}_\C) \;=\; \delta \;\le\; e\delta \;\le\; r^{d_G} \;\le\; d_G^{d_G} \;\le\; n^{2n^2} \;=\; D_0(n).
\]
Embedding into the linear subspace $\prod_{i=1}^m \End(V_i)$ preserves projective degree.
\end{proof}

For each $j \ge 1$, set $I_j(G) := \{P \in \Q[\End(V)]_j : P|_{\overline{G}} = 0\}$. Since $\overline{G}$ is a $\Q$-cone, $I(\overline{G}) = \bigoplus_{j \ge 1} I_j(G)$.

\begin{proposition}[Global cutting out and local ideal generation at $I_V$ in degree $\le D_0(n)$]
\label{prop:local-gen}
Let $G = \MT(V) \subset \GL(V)$ be as in Theorem~\ref{thm:bezout}, with $\delta := \deg(\overline{G}_\C) \le D_0(n)$ and $h := \dim G \ge 1$. Then:
\begin{enumerate}
\item The vanishing locus of $\bigoplus_{j=1}^{D_0(n)} I_j(G)$ in $\End(V)$ equals $\overline{G}$ set-theoretically; in particular, its intersection with $\GL(V)$ equals $G$.
\item The differentials $\{dP|_{I_V} : P \in I_\delta(G)\}$ span $(T_{I_V} G)^\perp \subset \End(V)^\vee$. Consequently, $I_\delta(G)$ generates the ideal of $G$ in the local ring $\calO_{\End(V), I_V}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $N := n^2 - 1$, $Y := \PP(\overline{G}_\C) \subset \PP^N_\C$ (irreducible of dimension $h - 1$ and degree $\delta \le D_0(n)$, smooth at $p := [I_V]$). The edge cases $h \in \{1, N, N+1\}$ are immediate (a line, a hypersurface of degree $\delta$, or all of $\End(V)$). Assume $2 \le h \le N - 1$.

(1) For any $q \in \PP^N_\C \setminus Y$, $\operatorname{Cone}_q(Y)$ has dimension $h \le N - 1$, so there exists a linear subspace $\Lambda \subset \PP^N_\C$ of dimension $N - h - 1$ disjoint from $\operatorname{Cone}_q(Y)$. The projection $\pi_\Lambda : \PP^N_\C \setminus \Lambda \to \PP^h_\C$ restricts to a finite map $Y \to H_\Lambda := \pi_\Lambda(Y)$ onto an irreducible hypersurface of degree $d_\Lambda \le \delta \le D_0(n)$ not containing $\pi_\Lambda(q)$. Pulling back the defining form $F_\Lambda$ of $H_\Lambda$ gives $F_\Lambda \circ \pi_\Lambda \in I(Y)_{d_\Lambda}$ nonvanishing at $q$.

(2) Given $w \in \End(V_\C) \setminus T_{I_V} G_\C$, its image $v \in T_p \PP^N_\C$ lies outside $T_p Y$; letting $\ell_v \subset \PP^N_\C$ denote the projective line through $p$ in direction $v$, set $E_v := \operatorname{span}(T_p^{\mathrm{proj}} Y, \ell_v) \cong \PP^h_\C$. Under projection $\pi_p : \PP^N_\C \setminus \{p\} \to \PP^{N-1}_\C$, both $S_1 := \overline{\pi_p(Y \setminus \{p\})}$ and $S_2 := \pi_p(E_v \setminus \{p\})$ have dimension $\le h - 1$. Since $(N - h - 1) + (h - 1) = N - 2 < N - 1$, a general $(N - h - 1)$-plane $\Lambda_0 \subset \PP^{N-1}_\C$ avoids $S_1 \cup S_2$. Let $L_0 := \operatorname{Cone}_p(\Lambda_0) \cong \PP^{N-h}_\C$ and pick a hyperplane $\Lambda \subset L_0$ missing $p$. Then $L_0 \cap Y = \{p\}$ and $L_0 \cap E_v = \{p\}$, so $\pi_\Lambda|_Y : Y \to H_\Lambda \subset \PP^h_\C$ is finite with set-theoretic fiber $\{p\}$ over $p' := \pi_\Lambda(p)$, and $d(\pi_\Lambda)_p$ is injective on $T_p E_v = T_p Y \oplus \C v$. Set $R := \calO_{H_\Lambda, p'}$ and $S := \calO_{Y, p}$. Then $S$ is a finite $R$-module and $\mathfrak{m}_R / \mathfrak{m}_R^2 \twoheadrightarrow \mathfrak{m}_S / \mathfrak{m}_S^2$, so two applications of Nakayama's lemma \cite[Proposition~2.6]{AM69} show $R \to S$ is surjective; by dominance it is an isomorphism. Hence $\pi_\Lambda|_Y$ is birational ($\deg H_\Lambda = \delta$), $H_\Lambda$ is smooth at $p'$ with $T_{p'} H_\Lambda = d(\pi_\Lambda)_p(T_p Y)$, and $d(\pi_\Lambda)_p(v) \notin T_{p'} H_\Lambda$. Thus $\widetilde{F}_\Lambda := F_\Lambda \circ \pi_\Lambda \in I(Y)_\delta$ satisfies $d\widetilde{F}_\Lambda|_{I_V}(w) \neq 0$, spanning $(T_{I_V} G_\C)^\perp$. A final application of Nakayama's lemma in $\calO_{\End(V), I_V}$ shows that $I_\delta(G)$ generates the local ideal of $G$ at $I_V$.
\end{proof}

\subsection{Polarized orthogonal Hodge projectors and exact stabilizer}
\label{subsec:projectors}

Fix an integral Betti basis of $\Lambda_V = \bigoplus_{i=1}^m H_1(A_{i,x}, \Z) \subset V$, giving $V_0 := \Q^n$ the trivial pure weight-$0$ Hodge structure with standard Euclidean inner product $q_0$. Let $V^\vee := \bigoplus_{i=1}^m H^1(A_{i,x}, \Q)$ carry the dual weight-$+1$ polarization $\psi^\vee : V^\vee \times V^\vee \to \Q(-1)$ induced via $\psi^\flat : V \xrightarrow{\sim} V^\vee(1)$ (trivializing $\Q(-1)$ via $(2\pi i)^{-1}$, so $H_{V^\vee}(u, v) := (2\pi i)\,\psi^\vee(Cu, \bar{v})$ is positive definite Hermitian, where $C = h(i)$). For $1 \le j \le D_0(n)$, set
\[
W_1 \;:=\; V^\vee \otimes_\Q V_0 \;\cong\; \End(V)^\vee, \qquad W_j \;:=\; \Sym^j(W_1) \;\cong\; \Q[\End(V)]_j,
\]
with $\ell_{u^\vee, v_0}(X) := u^\vee(Xv_0)$. Under the natural $\GL(V)$-action on $V^\vee$ and trivial action on $V_0$, $(g \cdot P)(X) = P(g^{-1}X)$ matches left translation on $\Q[\End(V)]_j$. Equip $W_1$ with $Q_1 := \psi^\vee \otimes q_0 : W_1 \times W_1 \to \Q(-1)$ and $T_j := W_1^{\otimes j}$ with $Q_{T_j} := Q_1^{\otimes j}$ of parity $(-1)^j$; embedding $W_j \hookrightarrow T_j$ via the symmetrizer $\mathrm{sym}_j$ (fixed denominator $j! \le D_0(n)!$) equips $W_j$ with the polarization $Q_j := Q_{T_j}|_{W_j \times W_j}$ of weight $j$ and parity $(-1)^j$.

\begin{theorem}[Polarized orthogonal Hodge projectors and exact stabilizer]
\label{thm:projectors}
For every Mumford--Tate group $G = \MT(V) \subseteq \prod_{i=1}^m \GSp(V_i, \psi_i) \subset \GL(V)$ and every $1 \le j \le D_0(n)$:
\begin{enumerate}
\item The homogeneous ideal $I_j := I_j(G) \subseteq W_j$ is a pure $\Q$-sub-Hodge structure of weight $j$ on which $Q_j|_{I_j \times I_j}$ is non-degenerate, giving $W_j = I_j \oplus I_j^{\perp_{Q_j}}$ over $\Q$ and a unique $Q_j$-orthogonal rational projector $e_j \in \End_\Q(W_j)$ with $\im(e_j) = I_j$ and $\ker(e_j) = I_j^{\perp_{Q_j}}$.
\item Under $\End(W_j) \hookrightarrow \End(W_1^{\otimes j})$, each $e_j$ is an absolute Hodge tensor of pure weight $0$ and type $(0,0)$ whose polarized Hodge norm at every archimedean embedding satisfies
\[
\|e_j\|_{\mathrm{Hod}} \;=\; \sqrt{\dim_\Q I_j} \;\le\; \sqrt{\binom{n^2 + j - 1}{j}},
\]
uniformly bounded in terms of $n$ alone.
\item Inside $\GL(V)$ (and over $\C$), the common centralizer of $\{e_j\}_{j=1}^{D_0(n)}$ recovers $G$ identically:
\[
\bigcap_{j=1}^{D_0(n)} \Stab_{\GL(V)}(e_j) \;=\; G.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $G$ preserves $\overline{G}$ under left multiplication, $G$ stabilizes $I_j$, so $I_j$ is a $\Q$-sub-Hodge structure of weight $j$. The form $H_j(u,v) := Q_j(Cu, \bar{v})$ is the restriction of the strictly positive definite Hermitian inner product $(H_{V^\vee} \otimes q_0)^{\otimes j}$ on $T_{j,\C}$. If $x \in I_{j,\C} \cap I_{j,\C}^{\perp_{Q_j}}$, then $Cx \in I_{j,\C}$ and $\bar{x} \in I_{j,\C}^{\perp_{Q_j}}$, so $H_j(x,x) = Q_j(Cx, \bar{x}) = 0$, forcing $x = 0$. Hence $Q_j|_{I_j \times I_j}$ is non-degenerate and defines $e_j$ uniquely over $\Q$.

(2) Every $g \in G$ preserves $I_j$ and scales $Q_j$ by $t(g)^{-j}$, so $Q_j(u, g \cdot v) = t(g)^{-j} Q_j(g^{-1}\cdot u, v) = 0$ for $u \in I_j$, $v \in I_j^{\perp_{Q_j}}$; hence $g$ preserves both $I_j$ and $I_j^{\perp_{Q_j}}$ and commutes with $e_j$. Thus $e_j$ is a rational weight-$0$ Hodge class, hence absolute Hodge by \cite[Theorem~2.11]{Del82}. Since $C(I_{j,\C}) = I_{j,\C}$, we have $H_j(I_{j,\C}, I_{j,\C}^{\perp_{Q_j}}) = 0$, so $e_j$ is an $H_j$-orthogonal Hermitian projector of squared norm $\Tr(e_j^* e_j) = \Tr(e_j) = \dim_\Q I_j \le \dim_\Q W_j$. Because $e_j$ is absolute Hodge \cite[Theorem~2.11]{Del82}, every archimedean conjugate $e_j^\sigma$ is a $Q_j^\sigma$-self-adjoint Hodge idempotent commuting with $C^\sigma$, so $\|e_j^\sigma\|_{\mathrm{Hod}}^2 = \Tr(e_j^\sigma) = \dim_\Q I_j$ at every archimedean embedding.

(3) We have $G \subseteq \bigcap_{j=1}^{D_0(n)} \Stab_{\GL(V)}(e_j)$ by (2). Conversely, if $g \in \GL(V_\C)$ commutes with every $e_j$, then $g \cdot I_{j,\C} = I_{j,\C}$ for all $1 \le j \le D_0(n)$, so every $P \in I_j$ satisfies $P(g^{-1}) = (g \cdot P)(I_V) = 0$. By Proposition~\ref{prop:local-gen}(1), $g^{-1} \in G_\C$, hence $g \in G_\C$.
\end{proof}

Note that in $M_\amb = M \ltimes \Ga^r$, the similitude coordinate $t \in \Gm$ is cut out from $g \in M$ by the quadratic equations $\psi(gu, gv) - t\,\psi(u, v) = 0$ ($u, v \in \Lambda_V$), requiring no $t^{-1}$ polynomials.

\subsection{Degree-\texorpdfstring{$D_0(n)$}{D0(n)} orbit extraction on moving fine sheets}
\label{subsec:orbit-extraction}

We briefly recall the moving-sheet framework of \cite[\S\S4--6]{OAI-M}: for $f \in E_0[W]$ with $f(x) \notin \Qbar$, a \emph{fixed spreading} is a single finite \'etale thickening of $W$ supporting all required variation-of-MHS bundles; for each dyadic scale $k \to \infty$, \cite[\S\S4.1--4.2]{OAI-M} produces an algebraic component $Z'_k / E_k$ carrying a \emph{coarse sheet} (an analytic polydisk of subpower-decaying radius $\ge \exp(-k^{o(1)})$ containing low-height algebraic grid points) joined to a \emph{fine sheet} $S_k$ (an analytic polydisk on which $f$ is a free coordinate and every point lies within super-exponential proximity $o(e^{-Ck})$ of $x$, while nonzero low-bit-size algebraic functions obey the root gap $\ge \exp(-k^\gamma)$ of \cite[Lemma~4.1]{OAI-M}). Let $\Gamma_k \subseteq (G_\pol(\Q_2) \cap \GL(\Lambda_V \otimes \Z_2)) \ltimes \Z_2^r$ be the $2$-adic arithmetic monodromy group of $Z'_k/E_k$ (which restricts to the local system over $S_k$). By Lemma~\ref{lem:level4-conn} and \cite[Corollary~6.1]{OAI-MT} applied to the generic $1$-motives on $W$ and $Z'_k/E_k$ (showing on $W$ that the pure $2$-adic arithmetic monodromy has closure $M_{\Q_2}$, as verified in Lemma~\ref{lem:ambient-incl} below), the $2$-adic Zariski closures $\overline{\pi_\pure(\Gamma_k)}^\Zar$ and $\overline{\Gamma_k}^\Zar$ are connected and descend to connected rational algebraic groups $G_k \subseteq M \subseteq G_\pol$ and $H_k \subseteq M_\amb$ ($G_{k,\Q_2} = \overline{\pi_\pure(\Gamma_k)}^\Zar$, $H_{k,\Q_2} = \overline{\Gamma_k}^\Zar$), with $G_k$ equal to the generic Mumford--Tate group on $Z'_k$ (taking $G_k = \Gm$ if $m = 0$). Following \cite[\S4.1]{OAI-M}, a positive quantity is \emph{subpower} if bounded by $k^{o(1)}$ as $k \to \infty$; rational data have \emph{low height} if their reduced numerators and denominators are bounded by $k^{o(1)}$; algebraic data have \emph{low bit size} if they lie in a common number field of subpower degree with subpower logarithmic Weil height.

\begin{theorem}[Low-height ideals, projectors, and toric relations on moving sheets]
\label{thm:orbit-extraction}
For every moving fine sheet $S_k$ from \cite[\S\S4--6]{OAI-M} and all sufficiently large $k$:
\begin{enumerate}
\item For every fixed integer $j \ge 1$ included in the fixed spreading (in particular $1 \le j \le D_0(n)$), $W_j$ is compatibly presented in the sense of \cite[\S8.1]{OAI-M} with all Hodge indices in $\{0, \dots, j\}$. Applying \cite[Theorem~6.1]{OAI-M} to $W_j^\vee$ and the integral identity-evaluation row $e_{0,j}(P) := P(I_V)$ yields a low-height rational basis $\{P_{j,1}, \dots, P_{j,d_j}\}$ of $I_j(G_k)$.
\item For each $1 \le j \le D_0(n)$, the $Q_j$-orthogonal projector $e_{j,k} \in \End_\Q(W_j)$ of Theorem~\ref{thm:projectors} for $G_k$ has low-height rational entries in the fixed Betti basis. Clearing entry denominators and $D_0(n)!$ gives an integer $N_k \le k^{o(1)}$ ($\log N_k = o(\log k)$) such that $N_k e_{j,k}$ is integral in $\End(\Lambda_{W_1}^{\otimes j})$ (hence integrally $\ell$-adic at every prime $\ell$).
\item Let $\calL_\tors(S_k) := \{\lambda \in \Z^r : y^\lambda \text{ is a root of unity on } S_k\}$, and for $\lambda \in \calL_\tors(S_k)$ put $r_\lambda := \theta^{-1}\sum_{\nu=1}^r \lambda_\nu \log y_\nu \in \Q$. Then there are no cross-relations between $G_k$ and $\Ga^r$: $H_k$ is cut out inside $G_k \ltimes \Ga^r$ by
\[
\sum_{\nu=1}^r \lambda_\nu \eta_\nu \;=\; r_\lambda(t - 1) \qquad \bigl(\lambda \in \calL_\tors(S_k)\bigr).
\]
Moreover, \cite[Theorem~6.1]{OAI-M} applied to $B_\tor \oplus \Q(1)$ (where $B_\tor$ is the equal-boundary toric relative homology system defined in \S\ref{subsec:systems-Ad}) and \cite[Lemma~3.1]{OAI-S} yield a bounded integral list of rows $\lambda \in \calL_\tors(S_k)$ spanning $\calL_\tors(S_k) \otimes_\Z \Q$ with both $\lambda$ and $r_\lambda$ of low rational height.
\item Applying Theorem~\ref{thm:projectors} to the fixed group $M = \MT(\prod_{i=1}^m A_{i,x})$ yields fixed rational Hodge projectors $\{e_j(M)\}_{j=1}^{D_0(n)}$ cutting out $M$ inside $\GL(V)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Built from $H^1(\calA_i/W)$ via direct sums, tensor products, and symmetric-power quotients, $W_j$ is compatibly presented in \cite[\S8.1]{OAI-M} with pure weight $j$ and nonnegative Hodge indices in $\{0, \dots, j\}$ by strictness \cite[Theorem~2.3.5]{Del71}. Since $(\gamma \cdot e_{0,j})(P) = P(\gamma)$, a polynomial $P \in W_j$ annihilates $\pi_\pure(\Gamma_k)\cdot e_{0,j}$ if and only if $P \in I_j(G_k)$ by Zariski density. Thus \cite[Theorem~6.1]{OAI-M} on $W_j^\vee$ produces a low-height rational basis of $I_j(G_k)^\perp$, and fixed-dimension linear algebra yields a low-height rational basis $\{P_{j,\alpha}\}_{\alpha=1}^{d_j}$ of $I_j(G_k)$.

(2) Form the $d_j \times d_j$ Gram matrix $(M_j)_{\alpha\beta} := Q_j(P_{j,\alpha}, P_{j,\beta})$, invertible by Theorem~\ref{thm:projectors}(1) (taking $e_{j,k} = 0$ if $d_j = 0$). Then
\[
e_{j,k}(w) \;:=\; \sum_{\alpha,\beta=1}^{d_j} (M_j^{-1})_{\beta\alpha}\, Q_j(P_{j,\alpha}, w)\, P_{j,\beta} \qquad (w \in W_j)
\]
fixes each $P_{j,\gamma}$ and kills $I_j(G_k)^{\perp_{Q_j}}$, hence coincides with the unique $Q_j$-orthogonal projector onto $I_j(G_k)$ for both even and odd $j$. Since $Q_j$ is fixed and $d_j \le \dim W_j$ depends only on $n$, fixed-dimension linear algebra gives low-height rational entries for $e_{j,k}$, and multiplying their common denominator by $D_0(n)!$ yields $N_k \le k^{o(1)}$.

(3) Set $U_k := \ker(H_k \twoheadrightarrow G_k) \subseteq \Ga^r$, a $\Q$-linear subspace of $\Q^r$. By Theorem~\ref{thm:bezout}(1), $G_k$ contains $c_0 := 2I_V$ with similitude $t(c_0) = 4 \neq 1$ (or $c_0 := 4 \in \Gm$ if $m = 0$). Comparing $(c_0, v(c_0))(g, v(g))$ and $(g, v(g))(c_0, v(c_0))$ modulo $U_k$ gives $3\,v(g) \equiv (t(g) - 1)\,v(c_0) \pmod{U_k}$; setting $r_\tor := \frac{1}{3}v(c_0) \in \Q^r$ yields $H_k = \{(g, \eta) \in G_k \ltimes \Ga^r : \eta - (t(g) - 1)r_\tor \in U_k\}$, the exact preimage of its $(t, \eta)$-projection. Since $t(G_k) = \Gm$, \cite[Lemma~3.1]{OAI-S} identifies this projection with $\sum_\nu \lambda_\nu \eta_\nu = r_\lambda(t - 1)$ ($\lambda \in \calL_\tors(S_k)$). Applying \cite[Theorem~6.1]{OAI-M} to the compatibly presented dual Kummer system $B_\tor \oplus \Q(1)$ (whose dual $B_\tor^\vee \oplus \Q(-1)$ has nonnegative Hodge indices $\{0, 1\}$, see \S\ref{subsec:systems-Ad}) with identity evaluation at $(1, 0)$ gives a low-height basis of the affine-linear vanishing ideal on $(t, \eta)$; clearing denominators produces a bounded list of integral rows $\lambda \in \calL_\tors(S_k)$ spanning $\calL_\tors(S_k) \otimes_\Z \Q$ with low-height $\lambda$ and $r_\lambda$. Part (4) is immediate from Theorem~\ref{thm:projectors}(3).
\end{proof}

\section{Trace-Matrix Moving Sections and Fine-Sheet Discrepancy Inclusion}
\label{sec:transport}

For a linear comparison $P$ on homology, write $P_* e$ for the induced transport of a tensor $e$ (dual action $P^{-\mathrm{t}}$ on cohomology, conjugation on endomorphisms), and similarly $T_* e$ for the algebraic candidate frame $T$. Combining Deligne's canonical extension \cite{Del70}, trace-matrix inversion, and our companion degree-free height bound \cite[Theorem~1.1 and Corollary~1.2]{Goe26a}, we prove that $\Phi(S_k) \subseteq H_{k,\C}$ on every moving fine sheet in all dimensions.

\begin{lemma}[Ambient discrepancy inclusion]
\label{lem:ambient-incl}
On the marked neighborhood $\calU_x$ of $x$, the discrepancy $\Phi$ lands in $M_\amb(\C)$. Every fixed rational tensor in the pure system invariant under $M$ has algebraic horizontal transport on $W$ over $\Qbar$.
\end{lemma}

\begin{proof}
At the $\Qbar$-generic point $x$, the absolute Galois image on the $2$-adic realization equals the arithmetic fundamental group image on $W$. By Lemma~\ref{lem:level4-conn} and \cite[Corollary~6.1]{OAI-MT}, its pure Zariski closure is $M_{\Q_2}$, so $M$-invariant tensors are fixed by geometric monodromy and remain Hodge in every fiber (at any $w \in W(\C)$, Galois over $E_0(w)$ factors through the same arithmetic image, giving $\MT(\calA_w) \subseteq M$ by \cite{OAI-MT}). The resulting single-valued flat section is algebraic over $\C$ by Deligne's regular-singular Riemann--Hilbert correspondence \cite[Theorem~II.5.9]{Del70}, takes algebraic values at algebraic points by \cite[Theorem~2.11]{Del82}, and descends to $\Qbar$ by uniqueness of horizontal sections with a fixed initial value. Applying this to the projectors $\{e_j(M)\}_{j=1}^{D_0(n)}$ of Theorem~\ref{thm:orbit-extraction}(4), the horizontal sections $P_* e_j(M)$ and algebraic sections $T_* e_j(M)$ agree at the $\Qbar$-generic point $x$, hence identically on $W$. By Theorem~\ref{thm:projectors}(3), $P^{-1}T \in M$, its similitude multiplier is $t_\cand/\theta$ by the polarization equation, and translations in $M_\amb$ are unrestricted.
\end{proof}

Fix the spreading of \cite[\S\S4.1--4.2]{OAI-M} supporting all orbit and jet systems before forming any arithmetic image (making fixed principal restrictions and passing to a fixed finite \'etale cover once). Write $Z'_k$ for the smooth open of the lifted geometrically integral component over $E_k$ where the root coordinates are \'etale and which contains both marked sheets and their joining path, $S_k$ for its fine sheet, and $\mathbf{a} = (a_1, \dots, a_\ell)$ for the independent affine coordinates of \cite[\S4.1]{OAI-M} (including the free coordinate $f$; $\ell$ is bounded independently of $k$).

\begin{lemma}[Trace-matrix presentation for algebraic horizontal sections on $Z'_k$]
\label{lem:horiz-pres}
In any fixed tensor construction of the pure system on the fixed spreading, the vector space of algebraic horizontal sections over $Z'_{k,\C}$ admits a basis expressed by rational functions of low bit size in $\mathbf{a}$ and one integral primitive element $u$ satisfying a monic equation $P_u(\mathbf{a}, X) = 0$ of low bit size over $\Qbar[\mathbf{a}]$, with a common denominator in $\Qbar[\mathbf{a}]$.
\end{lemma}

\begin{proof}
\emph{Step 1 (Power basis of low bit size).} Over $\Qbar(\mathbf{a})$, the root coordinates of \cite[\S4.1]{OAI-M} satisfy separate integer polynomials of low bit size; multiplying each by its leading coefficient makes it integral over $\Z[\mathbf{a}]$, yielding a free simultaneous root algebra of subpower rank. The fixed finite \'etale spreading coordinates have regular monic expressions over a principal open of the original base; inverting any denominator nonzero on $Z'_k$ via the nonvanishing tail of its characteristic polynomial in the root algebra places all denominators in $\Qbar[\mathbf{a}]$ and lifts the extra generators integrally in finitely many steps, with low-bit structure coefficients.

Choose an integer linear combination $u$ of the scaled generators (with subpower coefficients avoiding the finitely many pairwise coincidence hyperplanes) separating all geometric points of this algebra over $\overline{\Qbar(\mathbf{a})}$. Its monic minimal polynomial $P_u(\mathbf{a}, X) \in \Qbar[\mathbf{a}][X]$ of degree $D_u \le k^{o(1)}$ divides its characteristic polynomial over the polynomial ring; its coefficient field has subpower degree (by orbit-stabilizer on the subpowerly many irreducible factors), and its coefficient heights stay subpower by Kronecker substitution (fixed number of variables $\ell$) and Gauss-norm/Mahler-measure multiplicativity. For any scaled generator $v$, let $F(\mathbf{a}, X, z)$ be the characteristic polynomial of multiplication by $u + zv$ on the simultaneous root algebra, and let $e \ge 1$ be the multiplicity of the irreducible factor $P_u(\mathbf{a}, X)$ in $F(\mathbf{a}, X, 0)$. Over the function field $\C(Z'_k)$, where the root $u$ has multiplicity $e$ (corresponding to a possibly non-reduced factor $(X - u - zv)^e Q(\mathbf{a}, X, z)$ of $F$ with $Q(\mathbf{a}, u, 0) \neq 0$), applying $\partial_z \partial_X^{e-1}$ and $\partial_X^e$ at $(X, z) = (u, 0)$ yields on $Z'_k$
\[
v \;=\; -\frac{(\partial_z \partial_X^{e-1} F)(\mathbf{a}, u, 0)}{(\partial_X^e F)(\mathbf{a}, u, 0)}.
\]
Inverting the nonzero denominator modulo $P_u$ and clearing common denominators expresses every fixed affine coordinate $w_i$ of the spreading in low bit size, with a nonzero low-bit polynomial $L \in \Qbar[\mathbf{a}]$ such that every $L w_i$ is integral over $\C[\mathbf{a}]$.

\emph{Step 2 (Uniform pole bounds via Deligne's canonical extension).} Fix a smooth projective compactification of the affine spreading with normal-crossings boundary supported on the pullback of the hyperplane at infinity. Local monodromies on $H^1$ around boundary divisors are quasi-unipotent \cite[III, \S2.3]{Del70} and congruent to $I_n \pmod{4}$, hence unipotent by Lemma~\ref{lem:level4-conn}(1). Deligne's canonical extension \cite[II, \S\S5, 7]{Del70} therefore has a logarithmic connection with commuting nilpotent residues on every tensor construction, and fixed affine coordinates of any regular extension section have poles bounded by a fixed multiple $c$ of the hyperplane at infinity.

For any divisorial valuation $\nu$ of $\C(Z'_k)$ above $\A^\ell$ or its hyperplane at infinity, pulling the extension back to the completed discrete valuation ring (uniformizer $t$) produces a logarithmic connection with nilpotent residue $R_\nu$ (a weighted sum of commuting nilpotent boundary residues). A nonzero horizontal section with leading term $v t^{-m}$ ($m > 0$) would satisfy $R_\nu v = mv$, impossible; hence every algebraic horizontal section is regular in the extension frame, so every coordinate entry $\varphi$ satisfies $-\nu(\varphi) \le c \max(0, \max_i(-\nu(w_i)))$. Over finite primes this is at most $c\nu(L)$; at infinity (normalizing $\nu$ by its ramification index over the degree valuation $\nu_\infty$ on $\C(\mathbf{a})$), integrality of $u$ and $L w_i$ bounds the pole orders of $L^c \varphi\,u^i$ ($0 \le i < D_u$) uniformly by a subpower bound.

\emph{Step 3 (Trace-matrix inversion and differential linear system).} The traces $\Tr_{\C(Z'_k)/\C(\mathbf{a})}(L^c \varphi\,u^i)$ ($0 \le i < D_u$) have no finite poles and subpower pole order at infinity, hence are polynomials in $\C[\mathbf{a}]$ of subpower degree. Since $\det(\Tr(u^{i+j}))_{0 \le i,j < D_u} = \Delta := \disc(P_u) \neq 0$, inverting the trace matrix gives a universal presentation
\begin{equation}
\label{eq:trace-form}
\varphi \;=\; \frac{\sum_{i < D_u} Q_i(\mathbf{a})\,u^i}{L^c \Delta}, \qquad Q_i \in \C[\mathbf{a}], \qquad \deg Q_i \le B_k = k^{o(1)}.
\end{equation}
Treating the polynomial coefficients of $Q_i$ as unknowns and imposing horizontality $\nabla_{\partial_{a_\nu}} = 0$ (differentiating $u$ via $-\partial_{a_\nu} P_u / \partial_X P_u$ and reducing modulo $P_u$) produces a homogeneous linear system of subpower size and low bit size over $\Qbar$. Its kernel admits a low-bit basis by minors, and every rational horizontal solution extends across apparent smooth-locus poles by local flat trivializations (zero-residue Laurent argument and normality), giving the desired basis of horizontal sections.
\end{proof}

\begin{proposition}[Coarse-sheet evaluation via the companion height bound]
\label{prop:coarse-eval}
For every $1 \le j \le D_0(n)$, the transported projector $P_* e_{j,k}$ of Theorem~\ref{thm:orbit-extraction} on $Z'_k$ admits a presentation \eqref{eq:trace-form} of low bit size, including its coefficients.
\end{proposition}

\begin{proof}
As in Lemma~\ref{lem:ambient-incl}, geometric monodromy on $Z'_k$ fixes $e_{j,k}$, and \cite[Corollary~6.1]{OAI-MT} ensures $e_{j,k}$ remains Hodge in every fiber, yielding a single-valued algebraic horizontal section on $Z'_{k,\C}$. Inside the coarse polydisk of \cite[\S4.1]{OAI-M} (Gaussian rational center and rational radius $\ge \exp(-k^{o(1)})$ of low bit size), choose a Gaussian rational grid with more points per coordinate line than the total degree of the product of all nonzero denominators, discriminants, and the norm down to $\Qbar[\mathbf{a}]$ of a generically invertible evaluation minor of the horizontal basis from Lemma~\ref{lem:horiz-pres}. By coordinatewise interpolation, some grid point avoids that product and lifts along the coarse branch to an algebraic point $w_{\mathrm{gr}} \in Z'_k(\Qbar)$ of subpower degree and subpower logarithmic Weil height $h(w_{\mathrm{gr}}) \le k^{o(1)}$ (one point serves all $1 \le j \le D_0(n)$ simultaneously).

At $w_{\mathrm{gr}}$, the $2$-adic \'etale projector $e_{j,k,\et}$ is fixed over $E_k(w_{\mathrm{gr}})$ by specialization, its Betti denominator divides $N_k \le k^{o(1)}$ (Theorem~\ref{thm:orbit-extraction}(2)), and its polarized Hodge norm is uniformly bounded by $\sqrt{\dim W_j}$ (Theorem~\ref{thm:projectors}(2)). By Galois equivariance of absolute Hodge classes \cite[Proposition~2.9 and Theorem~2.11]{Del82}, the de Rham value $(P_* e_{j,k})(w_{\mathrm{gr}})$ is defined over $E_k(w_{\mathrm{gr}})$; applying our companion degree-free height bound for orthogonal Hodge projectors \cite[Theorem~1.1 and Corollary~1.2]{Goe26a} directly at $w_{\mathrm{gr}}$ (to the $Q_j$-orthogonal projector $e_{j,k}$ onto $I_j(G_k) \subseteq W_j$) yields
\[
h\bigl(1,\; (P_* e_{j,k})(w_{\mathrm{gr}})\bigr) \;\le\; C'\bigl(1 + h(w_{\mathrm{gr}}) + \log N_k\bigr) \;\le\; k^{o(1)}.
\]
Solving for the coordinates of $P_* e_{j,k}$ in the low-bit horizontal basis of Lemma~\ref{lem:horiz-pres} via an invertible evaluation minor at $w_{\mathrm{gr}}$ yields coefficients of low bit size.
\end{proof}

\begin{theorem}[Fine-sheet discrepancy inclusion in all dimensions]
\label{thm:fine-incl}
For all sufficiently large $k$, the discrepancy satisfies
\[
\Phi(S_k) \;\subseteq\; H_{k,\C}, \qquad \Phi(p)^{-1}\Phi(S_k) \;\subseteq\; H_{k,\C} \quad (p \in S_k).
\]
\end{theorem}

\begin{proof}
For each $1 \le j \le D_0(n)$, form the tensor difference $R_{j,k}(w) := T(w)_* e_{j,k} - P(w)_* e_{j,k}$. Since $T(x) = P(x)$, both transports agree at $x$ on every Betti vector $e_{j,k}$, so holomorphy on a fixed neighborhood of $x$, low rational height of $e_{j,k}$, and super-exponential proximity $\sup_{w \in S_k} \|w - x\| = o(e^{-Ck})$ (smaller than $e^{-Ck}$ for every fixed $C > 0$ as $k \to \infty$) imply that every entry of $R_{j,k}$ has sup norm $o(e^{-Ck})$ on $S_k$ for every fixed $C > 0$. On the other hand, $P_* e_{j,k}$ has low-bit formulas by Proposition~\ref{prop:coarse-eval}, and $T_* e_{j,k}$ has low-bit formulas by algebraicity of $T$, Theorem~\ref{thm:orbit-extraction}(2), and Lemma~\ref{lem:horiz-pres}. For any entry of $R_{j,k}$, clearing denominators in its characteristic polynomial over $\Qbar(\mathbf{a})$ gives a nonzero low-bit polynomial in $\mathbf{a}$ and one variable (whose leading coefficient and denominators cannot vanish on the fine polydisk for large $k$ by \cite[\S4.1]{OAI-M}). By the root gap \cite[Lemma~4.1]{OAI-M}, any nonzero root has modulus at least $\exp(-k^\gamma)$ for a fixed $\gamma < 1$, contradicting the $o(e^{-Ck})$ sup bound. Testing the fixed finite list of entries and $1 \le j \le D_0(n)$ forces $R_{j,k} \equiv 0$ on $S_k$, whence $P^{-1}T \in G_{k,\C}$ by Theorem~\ref{thm:projectors}(3).

For the translation equations of Theorem~\ref{thm:orbit-extraction}(3), if $\lambda \in \calL_\tors(S_k)$ is a row of the low-height basis, then $\lambda \cdot \log y(w) = r_\lambda \theta$ on the connected sheet $S_k$, so
\[
\lambda \cdot z(w) - r_\lambda t_\cand(w) \;=\; \lambda \cdot \bigl(z(w) - \log y(w)\bigr) - r_\lambda\bigl(t_\cand(w) - \theta\bigr)
\]
is algebraic of low bit size with sup norm $o(e^{-Ck})$ on $S_k$ for every fixed $C > 0$, hence vanishes identically by \cite[Lemma~4.1]{OAI-M}. Thus the translation coordinate $\eta$ of $\Phi$ satisfies $\lambda \cdot \eta = r_\lambda(t - 1)$ with $t = t_\cand/\theta$, placing $\Phi(S_k) \subseteq H_{k,\C}$ by Theorem~\ref{thm:orbit-extraction}(3). The second inclusion follows by the group law.
\end{proof}

\section{Constructible Subgroup Transfer on Moving Sheets}
\label{sec:subgroup-transfer}

Extending the moving-sheet subgroup-transfer method of \cite{Goe26d} (developed for fixed abelian varieties and the Legendre family) to varying polarized abelian varieties of arbitrary dimension $g \ge 1$ jointly with independent exponentials, we prove Theorem~\ref{thm:subgroup-transfer} by combining the universal degree bound $D_0(n)$ of \S\ref{sec:bezout}, an elementary inverse-function-theorem Hilbert lower bound (Lemma~\ref{lem:hilbert-local}), a constructible parameter space of bounded-degree algebraic subgroups with uniform Noetherian contact bound (Lemma~\ref{lem:constructible}, proved in Appendix~\ref{app:constructible}), and an algebraic Griffiths-transverse jet filtration feeding \cite[Proposition~7.1]{OAI-M} (Proposition~\ref{prop:mean-order}).

\subsection{Ambient affine embedding and unrestricted polynomial systems \texorpdfstring{$\calH_d$}{Hd}}
\label{subsec:systems-Ad}

Embed $M_\amb = M \ltimes \Ga^r$ into the rational affine space $\calM := \End(V) \times \A^1_t \times \A^r$ (or $\A^1_t \times \A^r$ if $m = 0$) of dimension $N_\calM := n^2 + 1 + r$ via $(g, \eta) \mapsto (g, t(g), \eta)$, with coordinates $u = (a, m_t, \eta)$ and identity image $1_\calM := (I_V, 1, 0)$. The open locus $\calU := \{u \in \calM : \det(a) \neq 0,\, m_t \neq 0\}$ is the ambient independent-block group $\widetilde{G} := (\GL(V) \times \Gm) \ltimes \Ga^r$, on which $(u, v) \mapsto u v^{-1}$ is the regular $\Q$-morphism
\begin{equation}
\label{eq:group-law}
(a, m_t, \eta)\,(a', m'_t, \eta')^{-1} \;=\; \bigl(a(a')^{-1},\; m_t (m'_t)^{-1},\; \eta - m_t(m'_t)^{-1} \eta'\bigr).
\end{equation}
Write $c(w) := (P(w), \theta, \log y(w)) \in \widetilde{G}(\C)$ for the analytic comparison frame and $\tau_\cand(w) := (T(w), t_\cand(w), z(w)) \in \widetilde{G}(\C)$ for the $E_0$-algebraic candidate frame on $W$ (omitting the first slot when $m = 0$), so that $\Phi(w) = c(w)^{-1}\tau_\cand(w) \in M_\amb(\C) \subset \calU(\C)$ by Lemma~\ref{lem:ambient-incl}. Shrink $W$ over $E_0$ (retaining $x$) so that $\rho_0 := \dim A_p$ is constant on $W$. For $p \in W(\C)$ near $x$, put $\Phi_p(w) := \Phi(p)^{-1}\Phi(w)$ and $Y_p := \Phi_p(W, p) \subset (\calM_\C, 1_\calM)$.

The group $\widetilde{G}$ acts on $\Q[\calM]_{\le d}$ by left translation $(\rho(\tilde{g})P)(u) := P(\tilde{g}^{-1}u)$: for $\tilde{g} = (c_V, \lambda, h) \in \widetilde{G}$, this transforms affine generators linearly by $a \mapsto c_V^{-1} a$, $m_t \mapsto \lambda^{-1} m_t$, $\eta \mapsto \lambda^{-1}(\eta - h)$, $1 \mapsto 1$. Define the equal-boundary toric relative homology system $B_\tor$ over $W$ by $B_\tor := \Q(0)$ ($r = 0$), $B_\tor := H_1(\Gm, \{1, y_1\})$ ($r = 1$), and
\[
B_\tor \;:=\; \ker\Bigl(\bigoplus_{\nu=1}^r H_1(\Gm, \{1, y_\nu\}) \xrightarrow{\;\partial_{\mathrm{diff}}\;} \Q(0)^{r-1}\Bigr), \qquad \partial_{\mathrm{diff}}(v_1, \dots, v_r) := (\partial v_2 - \partial v_1, \dots, \partial v_r - \partial v_1)
\]
for $r \ge 2$. In every case $0 \to \Q(0) \to B_\tor^\vee \to \Q(-1)^r \to 0$ holds, carrying the single constant $1$ and translation coordinates $\eta_1, \dots, \eta_r$. Set
\[
\calH_1 \;:=\; (V^\vee)^{\oplus n} \oplus \Q(-1) \oplus B_\tor^\vee, \qquad \calH_d \;:=\; \Sym^d(\calH_1) \;\cong\; \Q[\calM]_{\le d} \qquad (d \ge 1).
\]
Built from $H^1(\calA_i/W)$, $H^2(\PP^1) = \Q(-1)$, and $H^1(\Gm, \{1, y_\nu\})$ via direct sums, tensor products, and subquotients, each $\calH_d$ is compatibly presented in the sense of \cite[\S\S5.3, 8.1]{OAI-M} with all weights in $[0, 2d]$ and all Hodge indices in $[0, d]$ (nonnegative, by \cite[Theorem~2.3.5]{Del71}), so \cite[Theorem~6.1]{OAI-M} applies directly to $\calH_d^\vee$ with the integral identity-evaluation vector $e_0(P) := P(1_\calM)$ ($e_0 \circ \rho(g)(P) = P(g^{-1})$). For any algebraic subgroup $H \subseteq M_{\amb, F}$ ($F \in \{\Q, \C\}$), put $I_{d,F}(H) := \{P \in \calH_{d,F} : P|_H = 0\}$, $Q_{d,F}(H) := \calH_{d,F} / I_{d,F}(H)$, and $q(H, d) := \dim_F Q_{d,F}(H)$.

\subsection{Elementary Hilbert lower bound and constructible subgroup strata}
\label{subsec:hilbert-constructible}

Set $D := \max(D_0(n), 2)$ (with $D_0(0) := 1$ if $m = 0$), and write $\calO := \calO_{\calM_\C, 1_\calM}$ for the convergent local analytic ring of $\calM_\C$ at $1_\calM$, with maximal ideal $\mathfrak{m}$.

\begin{lemma}[Hilbert lower bound and uniform local ideal generation]
\label{lem:hilbert-local}
\leavevmode
\begin{enumerate}
\item Set $\kappa_0 := ((\dim M_\amb)!)^{-1} > 0$. For every complex algebraic subgroup $H \subseteq M_{\amb,\C}$ of dimension $h := \dim H \ge 1$ and every $d \ge 1$,
\[
q(H^\circ, d) \;\ge\; \binom{d + h}{h} \;\ge\; \frac{d^h}{h!} \;\ge\; \kappa_0\,d^h.
\]
\item Let $H \subseteq M_\amb$ be any connected algebraic $\Q$-subgroup whose pure projection $G := \pr_M(H) \subseteq M$ is a Mumford--Tate group of a complex fiber of $\prod_{i=1}^m A_i$ (or $G = \Gm$ when $m = 0$). Then $\dim H \ge 1$, $I_D(H)$ cuts out $H$ set-theoretically inside $\calU$, and for every $d \ge D$ the space $I_{d,\C}(H_\C)$ generates the local ideal $J_H \subset \calO$ of $(H_\C, 1_\calM)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Cartier's theorem, $H^\circ$ is smooth of dimension $h$ at $1_\calM$. Choosing $h$ shifted ambient coordinates $z_1, \dots, z_h$ whose differentials form a basis of $T^*_{1_\calM} H^\circ$, the restriction $\C[\calM] \to \widehat{\calO}_{H^\circ, 1_\calM} \cong \C[[z_1, \dots, z_h]]$ maps the $\binom{d+h}{h}$ monomials of total degree $\le d$ in $z_1, \dots, z_h$ to linearly independent power series, yielding $q(H^\circ, d) \ge \binom{d+h}{h} \ge \kappa_0\,d^h$.

(2) Since $G$ contains the central weight scalar torus $\Gm \cdot I_V$, $\dim H \ge \dim G \ge 1$. As in Theorem~\ref{thm:orbit-extraction}(3), taking commutators with a rational lift $h_0 = (2I_V, 4, w_0) \in H(\Q)$ produces $r_\tor \in \Q^r$ such that
\[
H \;=\; \bigl\{(a, m_t, \eta) \in \calU : a \in G,\;\; m_t = t(a),\;\; \lambda \cdot \eta - (m_t - 1)(\lambda \cdot r_\tor) = 0 \;\;\forall\,\lambda \in U_H^\perp\bigr\},
\]
where $U_H := \ker(H \twoheadrightarrow G) \subseteq \Q^r$. Combining $I_{\le D_0}(G)$ (Proposition~\ref{prop:local-gen}, conormal rank $n^2 - \dim G$), the degree-$2$ similitude equation $m_t - \psi(a u_0, a v_0) = 0$ for a symplectic pair $\psi(u_0, v_0) = 1$ (conormal rank $+1$), and a basis of degree-$1$ toric equations $\lambda_\alpha \cdot \eta - (m_t - 1)(\lambda_\alpha \cdot r_\tor) = 0$ (conormal rank $r - \dim U_H$) inside $I_D(H)$ cuts out $H$ set-theoretically in $\calU$ and spans a conormal subspace of exact dimension $N_\calM - \dim H$ at $1_\calM$. By Nakayama's lemma in $\calO$, $I_{d,\C}(H_\C)$ generates $J_H$ for all $d \ge D$.
\end{proof}

Fix a basis of $\Q[\calM]_{\le D}$ of size $s := \binom{N_\calM + D}{D}$, and let $\calP_0 \subset (\A^s)^s$ parameterize $s$-tuples $\mathbf{P} = (P_1, \dots, P_s)$ in $\C[\calM]_{\le D}$ with $P_\alpha(1_\calM) = 0$. For $1 \le h \le \dim M_\amb$ and $c := N_\calM - h$, define $\calS_h \subseteq \calP_0$ by requiring: (i) $V_\calU(\mathbf{P}) \subseteq M_\amb$ is closed under $(u, v) \mapsto u v^{-1}$ \eqref{eq:group-law}; (ii) $\dim V_\calU(\mathbf{P}) = h$; and (iii) the Jacobian matrix $J_{\mathbf{P}}(1_\calM)$ has rank $c$. For each pair $(I, J)$ of $c$-element index/coordinate subsets (with $\Delta_{\emptyset,\emptyset} := 1$ when $c = 0$), let $\Delta_{I,J}(\mathbf{P}) := \det(\frac{\partial P_{\alpha_i}}{\partial u_{\beta_j}}(1_\calM))$ and set $\calS_{h,I,J} := \{\mathbf{P} \in \calS_h : \Delta_{I,J}(\mathbf{P}) \neq 0\}$.

\begin{lemma}[Classification-free uniform order of contact and constructibility over $E_0$]
\label{lem:constructible}
After shrinking $W$ to a nonempty smooth affine open over $E_0$ (retaining $x$), there exists a constant $C_1 > 0$ depending only on the fixed data on $W$ such that:
\begin{enumerate}
\item Every stratum $\calS_{h,I,J} \subseteq \calP_0$ is $\Q$-constructible. For every $\mathbf{P} \in \calS_{h,I,J}(\C)$, the reduced locus $H_{\mathbf{P}} := V_\calU(\mathbf{P})_\red$ is an $h$-dimensional algebraic subgroup of $M_{\amb,\C}$ whose identity germ equals $(V(P_{\alpha_1}, \dots, P_{\alpha_c}), 1_\calM)$. Moreover, every connected $\Q$-subgroup $H \subseteq M_\amb$ satisfying Lemma~\ref{lem:hilbert-local}(2) occurs as $H_\C = H_{\mathbf{P}}^\circ$ for some $\mathbf{P} \in \calS_{\dim H, I, J}(\Q)$.
\item For every $p \in W(\C)$ and $\mathbf{P} \in \calS_{h,I,J}(\C)$, if $(H_{\mathbf{P}}^\circ, 1_\calM) \not\subseteq Y_p$, then for every integer $j \ge 1$,
\[
\dim_\C \calO / \bigl(J_{H_{\mathbf{P}}^\circ} + J_{Y_p} + \mathfrak{m}^j\bigr) \;\le\; C_1\,j^{h-1}.
\]
\item For any fixed $f \in E_0[W]$, the transfer locus $\mathcal{C} \subseteq W$ of points $p \in W$ admitting $1 \le h \le \dim M_\amb$, $(I, J)$, $\mathbf{P} \in \calS_{h,I,J}(\C)$, and $v \in T_p W$ with $(H_{\mathbf{P}}^\circ, 1_\calM) \subseteq Y_p$, $\omega_p(v) \in \Lie(H_{\mathbf{P}}^\circ)$, and $df_p(v) \neq 0$ is constructible over $E_0$.
\end{enumerate}
\end{lemma}

The full proof of Lemma~\ref{lem:constructible}---using $\mathrm{ACF}_0$ quantifier elimination, upper semicontinuity of fiber dimension \cite[Theorem~13.1.3]{EGAIV3}, the formal implicit function theorem over the Noetherian ring $\Q[\calP_0][\Delta_{I,J}^{-1}]$, and Hilbert's basis theorem---is given in Appendix~\ref{app:constructible}.

\subsection{Algebraic transverse jet filtration, mean-order bound, and subgroup transfer}
\label{subsec:jet-transfer}

Shrink $W$ once over $E_0$ (retaining $x$) so that $W$ admits global $E_0$-algebraic \'etale coordinates $\xi = (\xi_1, \dots, \xi_{d_W})$ ($d_W := \dim W$), constant rank $\rho_0 := \dim A_p$, and a fixed $\rho_0 \times \rho_0$ minor of $\omega$ invertible in $E_0[W]$.

\begin{lemma}[Algebraic Griffiths-transverse jet filtration $F^\bullet$]
\label{lem:jet-filt}
Fix integers $d \ge D$ and $N_0 \ge 1$. Let $\calT$ be the finite set of monomials of total degree $< N_0$ in the \'etale coordinates $\xi = (\xi_1, \dots, \xi_{d_W})$ on $W$, and form the fixed compatibly presented system $U := \calH_d \oplus \calH_d^{\calT}$ on $W$. Writing de Rham vectors of $U$ in the candidate frame $\rho(\tau_\cand)$ of \S\ref{subsec:systems-Ad}, define the regular algebraic functional $\lambda_w(P, (P_\chi)_{\chi \in \calT}) := P(1_\calM) + \sum_{\chi \in \calT} \chi(w)\,P_\chi(1_\calM)$, and let $F^j(p) \subseteq U_{\dR, p}$ ($1 \le j \le N_0$) consist of vectors whose local horizontal extension paired with $\lambda_w$ vanishes to order $\ge j$ at $w = p$.
\begin{enumerate}
\item $F^\bullet$ is an $E_0$-algebraic Griffiths-transverse subbundle filtration ($\nabla(F^j) \subseteq F^{j-1} \otimes \Omega^1_W$), and $(P, (P_\chi)) \in F^j(p)$ in the $\tau_\cand$-frame if and only if $P \circ \Phi_p + \sum_{\chi \in \calT} \chi \cdot (P_\chi \circ \Phi_p) \in \mathfrak{m}_p^j$.
\item For any connected $\Q$-subgroup $H \subseteq M_\amb$ whose degree-$\le d$ ideal $I_d := I_d(H)$ generates $J_H$ in $\calO$, set $B_0 := I_d \oplus I_d^{\calT} \subseteq B_1 := \calH_d \oplus I_d^{\calT} \subseteq U$ ($B_1 / B_0 = Q_d(H)$). The induced filtration $(F'_p)^j$ on $Q_{d,\C}(H)$ satisfies
\[
(F'_p)^j \;=\; \ker\Bigl(Q_{d,\C}(H) \longrightarrow \calO / \bigl(J_H + J_{Y_p} + \mathfrak{m}^j\bigr)\Bigr) \qquad (1 \le j \le N_0),
\]
with $(F'_p)^1 = \ker(e_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A local horizontal section of $\calH_d$ with $\tau_\cand$-frame coordinate $P$ at $p$ has $\tau_\cand$-frame coordinate $\rho(\Phi_p(w)^{-1})P$ at $w$, whose value at $1_\calM$ is $P(\Phi_p(w))$, giving the vanishing criterion. Taking $P = 0$ and constant $P_\chi$ surjects onto $\calO_{W,p}/\mathfrak{m}_p^j$ (since monomials of degree $< N_0$ in $\xi$ span $\calO_{W,p}/\mathfrak{m}_p^j$), so each $F^j$ is an algebraic subbundle of constant rank, and differentiating gives Griffiths transversality.

(2) Since $I_{d,\C}$ generates $J_H$, any $P \in \calH_{d,\C}$ mapping to $0$ in $\calO/(J_H + J_{Y_p} + \mathfrak{m}^j)$ decomposes as $P = \sum_\alpha h_\alpha q_\alpha + g + r$ ($q_\alpha \in I_{d,\C}$, $g \in J_{Y_p}$, $r \in \mathfrak{m}^j$). Pulling back by $\Phi_p$ kills $g$, sends $r$ into $\mathfrak{m}_p^j$, and expands $h_\alpha \circ \Phi_p \bmod \mathfrak{m}_p^j$ in $\calT$ to produce $-P_\chi \in I_{d,\C}$ satisfying (1). Conversely, because $\Phi_p : (W, p) \to Y_p$ has constant rank $\rho_0$ on $W$ and is therefore a holomorphic submersion onto the smooth germ $Y_p$, pulling back (1) along a local analytic section of $(W, p) \twoheadrightarrow Y_p$ shows $P \in J_H + J_{Y_p} + \mathfrak{m}^j$.
\end{proof}

\begin{proposition}[Uniform mean jet-order bound on fine sheets]
\label{prop:mean-order}
Let $f \in E_0[W]$ satisfy $f(x) \notin \Qbar$, let $0 < \gamma, \alpha_0 < 1$ be the exponents from \cite[Proposition~2.1, \S\S4.1--4.2]{OAI-M} for $(W, x, f)$, and fix $\alpha_0 < \alpha < 1$ and $\max\{\gamma, \frac{7}{10}, \frac{1+\alpha}{2}\} < \beta_- < \beta_+ < 1$, yielding the active-length lower bound $\eta_0 = \eta_0(\beta_+) > 0$ of \cite[Theorem~5.2]{OAI-M} (independent of rank, weight/Hodge ranges, and grid). Fix any integers $d \ge D$ and $N_0 \ge 1$ and pass to one common fixed spreading of $W$ supporting $W_j$ ($1 \le j \le D_0(n)$), $\calH_1$, $\calH_d$, $(U, F^\bullet)$, and the Hodge/transverse comparisons of \cite[Theorem~5.5]{OAI-M}. On each lifted component $Z'_k / E_k$ with fine sheet $S_k$, arithmetic monodromy $\Gamma_k$, and connected rational group $H_k$ ($H_{k,\Q_2} = \overline{\Gamma_k}^\Zar$), put $q_k := \dim Q_d(H_k)$ and $h(F'_p) := \sum_{j=1}^{N_0} \dim(F'_p)^j$. Then for all sufficiently large $k$ and every $p \in S_k$,
\[
\frac{h(F'_p)}{q_k} \;\le\; \frac{3 - \eta_0}{\eta_0}\,d.
\]
\end{proposition}

\begin{proof}
We verify hypotheses (1)--(3) of \cite[Proposition~7.1]{OAI-M} for $(U, F^\bullet)$ of rank $R_U := (1 + |\calT|)\dim \calH_d$, the chain $B_0 \subset B_1 \subset B_2 := U$ of Lemma~\ref{lem:jet-filt}(2) with quotient $Q_d(H_k)$ of rank $q_k > 0$, and $e_0$. Here, in the terminology of \cite[\S\S5--7]{OAI-M}, the \emph{dormant flag} is the Hodge filtration of the mixed Hodge structure on $U$ along $S_k$, and the \emph{active flag} is the Griffiths-transverse jet filtration $F^\bullet$ pulled back to Betti coordinates via $c(w)^{-1}$.

\emph{Step 1 (Hypothesis (1) of \cite[Proposition~7.1]{OAI-M}).} Since $(e_0 \circ \rho(\gamma))(P) = P(\gamma^{-1})$, $\langle e_0 \rho(\Gamma_k)\rangle_{\Q_2} = Q_d(H_k)^\vee \otimes \Q_2$. Because $\calH_d$ has nonnegative Hodge indices (\S\ref{subsec:systems-Ad}), \cite[Theorem~6.1]{OAI-M} applied to $\calH_d^\vee$ with $e_0$ gives a low-height rational basis of $Q_d(H_k)^\vee$ and subpower $2$-adic index $[(Q_d(H_k)^\vee \otimes \Q_2) \cap (\Lambda_{\calH_d}^\vee \otimes \Z_2) : \langle e_0 \rho(\Gamma_k)\rangle_{\Z_2}] \le k^{o(1)}$. Cramer's rule in fixed dimension $\dim \calH_d$ gives low-height rational bases for $I_d(H_k)$, $B_0$, and $B_1$, which are $\Gamma_k$-stable sub-MHS at every receiving point of $Z'_k$ by specialization and \cite[Corollary~6.1]{OAI-MT}, with all weights and Hodge indices on $Q_d(H_k)$ bounded by $a^* := 2d$ and low-height weight-adapted integral bases on $B_0, B_1$, and the saturated quotient lattice $L_Q := \Lambda_{\calH_d}/(\Lambda_{\calH_d} \cap I_d(H_k))$.

\emph{Step 2 (Hypothesis (2) of \cite[Proposition~7.1]{OAI-M}).} Deligne's functorial splitting varies continuously along $S_k \to x$ and respects $B_0 \subset B_1$, providing a uniformly conditioned (tempered) frame for the dormant Hodge flag. For the active jet flag, set $F_\std := \rho(\tau_\cand)^{-1} F$, so the true Betti pullback is $\rho(c(p))^{-1} F(p) = \rho(\Phi(p)) F_\std(p)$. Crucially, by Theorem~\ref{thm:fine-incl}, $\Phi(p) \in H_{k,\C}$ for every $p \in S_k$, so $\rho(\Phi(p))$ stabilizes $I_{d,\C}(H_k)$ and hence preserves every subspace in the chain $B_0 \subset B_1 \subset B_2 = U$. Consequently, $\rho(\Phi(p))$ preserves all chain-intersection dimensions identically:
\[
\dim\bigl((\rho(c(p))^{-1} F^j(p)) \cap B_\epsilon\bigr) \;=\; \dim\bigl(F_\std^j(p) \cap B_\epsilon\bigr) \qquad (1 \le j \le N_0,\;\; \epsilon \in \{0, 1, 2\}).
\]
Because $F_\std^j(p)$ is defined by fixed-degree $E_0$-algebraic equations while $B_\epsilon$ has low-height rational bases, every rank minor of $F_\std^j(p) \cap B_\epsilon$ is a bounded-degree, low-bit-size polynomial on $W$. By \cite[Lemma~4.1]{OAI-M}, on $S_k$ every such minor either vanishes identically or has modulus $\ge \exp(-k^\gamma)$ everywhere on $S_k$. Thus every intersection dimension $\dim(F_\std^j(p) \cap B_\epsilon)$ is constant on $S_k$, and choosing nonzero pivot minors builds a simultaneously adapted frame $P_{\mathrm{frame}}(p)$ for $F_\std(p)$ and $B_0 \subset B_1 \subset U$ with $\|P_{\mathrm{frame}}(p)\|, \|P_{\mathrm{frame}}(p)^{-1}\| \le \exp(O(k^\gamma))$ ($\gamma < \beta_-$). Left-multiplying by $\rho(\Phi(p))$ (which stabilizes $B_0, B_1$ and satisfies $\|\rho(\Phi(p)) - I\| = o(e^{-Ck})$ for every fixed $C > 0$, since $\Phi(x) = 1_\calM$) produces the simultaneously adapted tempered frame $\rho(\Phi(p)) P_{\mathrm{frame}}(p)$ for the true Betti pullback $\rho(c(p))^{-1} F(p)$ with the same conditioning bound and the same induced jet dimensions $h(F'_p)$ on $Q_d(H_k)$ (matching Lemma~\ref{lem:jet-filt}(2)).

\emph{Step 3 (Hypothesis (3) of \cite[Proposition~7.1]{OAI-M}).} Choosing $q_k$ translates $e_i = e_0 \rho(g_i)$ generating $\langle e_0 \rho(\Gamma_k)\rangle_{\Z_2}$ by Nakayama's lemma, pick $\varepsilon > 0$ with $\varepsilon R_U^2 < \alpha - \alpha_0$ and $m_k := \lfloor \varepsilon \log_2 k \rfloor$; the $\Gamma_k$-orbit of a marked lattice basis mod $2^{m_k}$ has size $\le k^{\varepsilon R_U^2}$, so \cite[Lemma~4.2]{OAI-M} supplies packets $0, \dots, q_k$ on $S_k$ whose point height $\mathrm{ht}_0$ and least packet mass $\delta$ satisfy $(1 + \mathrm{ht}_0 + \log k)/\delta \le k^\alpha$. Applying \cite[Proposition~7.1]{OAI-M} with $a^* = 2d$ gives packet-$0$ points $p_0 \in S_k$ with $\limsup_{k \to \infty} h(F'_{p_0})/q_k \le \frac{3 - \eta_0}{2\eta_0}(2d) = \frac{3 - \eta_0}{\eta_0} d$. Because the integer tuple $(q_k, \dim(F'_p)^1, \dots, \dim(F'_p)^{N_0})$ takes finitely many values and is constant on each $S_k$, the bound holds everywhere on $S_k$ for all sufficiently large $k$.
\end{proof}

\begin{theorem}[Classification-free subgroup transfer at $x$]
\label{thm:subgroup-transfer}
Let $f \in E_0[W]$ satisfy $f(x) \notin \Qbar$. Then there exist a connected complex algebraic subgroup $H^* \subseteq M_{\amb,\C}$ ($\dim H^* \ge 1$) and a tangent vector $v \in T_x W$ such that
\[
(H^*, 1_\calM) \;\subseteq\; \Phi(W, x), \qquad \omega_x(v) \;\in\; \Lie(H^*), \qquad df_x(v) \;\neq\; 0.
\]
\end{theorem}

\begin{proof}
Let $\eta_0, \kappa_0, D, C_1$ be as in Lemmas~\ref{lem:hilbert-local}--\ref{lem:constructible} and Proposition~\ref{prop:mean-order}. Fix an integer $J_0 > \frac{3 - \eta_0}{\eta_0}$, then an integer $d \ge D$ with
\[
\Bigl(J_0 - \frac{3 - \eta_0}{\eta_0}\Bigr) d \;>\; \max_{1 \le h \le \dim M_\amb} \frac{C_1}{\kappa_0}\,J_0^h,
\]
and set $N_0 := J_0 d$. For all sufficiently large $k$ and every $p \in S_k$, Theorem~\ref{thm:fine-incl} gives $\Phi(S_k) \subseteq H_{k,\C}$ and Proposition~\ref{prop:mean-order} gives $h(F'_p)/q_k \le \frac{3-\eta_0}{\eta_0} d$. If $(H_{k,\C}, 1_\calM) \not\subseteq Y_p$ for some $p \in S_k$, then putting $h_k := \dim H_k$ ($H_{k,\C} = H_{\mathbf{P}_k}^\circ$ for $\mathbf{P}_k \in \calS_{h_k, I, J}(\Q)$ by Lemmas~\ref{lem:hilbert-local}(2) and~\ref{lem:constructible}(1)), Lemmas~\ref{lem:hilbert-local}(1), \ref{lem:constructible}(2), and~\ref{lem:jet-filt}(2) yield
\[
\frac{h(F'_p)}{q_k} \;\ge\; N_0 - \frac{C_1}{q_k} \sum_{j=1}^{N_0} j^{h_k - 1} \;\ge\; J_0 d - \frac{C_1 (J_0 d)^{h_k}}{\kappa_0 d^{h_k}} \;=\; J_0 d - \frac{C_1}{\kappa_0}\,J_0^{h_k} \;>\; \frac{3 - \eta_0}{\eta_0}\,d,
\]
contradicting Proposition~\ref{prop:mean-order}. Hence $(H_{k,\C}, 1_\calM) \subseteq Y_p$ for every $p \in S_k$.

Since $f$ is a free polydisk coordinate on $S_k$, there exists $v_p \in T_p S_k \subseteq T_p W$ with $df_p(v_p) \neq 0$; differentiating $\Phi_p(S_k, p) \subseteq (H_{k,\C}, 1_\calM)$ gives $\omega_p(v_p) \in \Lie(H_{k,\C})$. Thus $S_k \subseteq \mathcal{C}$ (the $E_0$-constructible transfer locus of Lemma~\ref{lem:constructible}(3)) for all large $k$. Since points $p_k \in S_k$ converge analytically to $x$, $\overline{\mathcal{C}}^\Zar$ over $E_0$ contains $x$ and hence equals $W$; by constructibility, $\mathcal{C}$ contains a nonempty $E_0$-open subset of $W$, hence contains $x$ itself, producing $(H^*, v)$ as claimed.
\end{proof}

\section{Graph Monodromy, the Fixed Quotient \texorpdfstring{$M/N$}{M/N}, and Proof of Theorem~\ref{thm:main1}}
\label{sec:graph-monodromy}

We now assemble Theorem~\ref{thm:subgroup-transfer}, a global graph-monodromy argument on $R \subseteq W_\C \times H^*$, Andr\'e's Normality Theorem \cite{And92}, Deligne's Theorem of the Fixed Part \cite{Del71}, and the fixed-quotient exact sequence for $Q = M/N$ to prove $\dim_\C A_x = \dim M + r$ in every dimension $g \ge 1$.

\subsection{The graph variety \texorpdfstring{$R$}{R}, constant subalgebra \texorpdfstring{$\mathfrak{d} \subseteq A_x$}{d <= Ax}, and monodromy commutators}
\label{subsec:graph-R}

\begin{lemma}[Graph closure $R$, constant subalgebra $\mathfrak{d} \subseteq A_x$, and commutator inclusion]
\label{lem:graph-commutator}
Suppose $f \in \calO(W)$ and Theorem~\ref{thm:subgroup-transfer} yields a connected algebraic subgroup $H^* \subseteq M_{\amb,\C}$ with $(H^*, 1) \subseteq Y_x$ and $v \in T_x W$ satisfying $\omega_x(v) \in \Lie(H^*)$ and $df_x(v) \neq 0$. Let $B \subseteq W(\C)$ be a small connected analytic open neighborhood of $x$ in $\Phi^{-1}(H^*)$, let $R \subseteq W_\C \times H^*$ be the complex Zariski closure of the analytic graph $\Gamma_B := \{(p, \Phi(p)) : p \in B\}$, and let $\pi_W : R \to W_\C$, $u : R \to H^*$ be the projections. Then:
\begin{enumerate}
\item $R$ is an irreducible complex algebraic variety, every nonempty analytic open subset of $\Gamma_B$ is Zariski dense in $R$, and $f \circ \pi_W$ is nonconstant on $R$.
\item The algebraic $1$-form $\Omega := \Ad(u)(\pi_W^* \omega - u^{-1}du)$ on $R_\sm$ valued in $\Lie(M_\amb)_\C$ satisfies $F^{-1}dF = \Omega|_U$ for $F := (\Phi \circ \pi_W)u^{-1}$ on each open $U \subseteq R_\sm$ with a branch of $\Phi \circ \pi_W$, and $F \equiv 1$ on $\Gamma_B$.
\item On the nonempty Zariski open locus $R^\circ \subseteq R_\sm$ where $\Omega$ attains its maximum rank $d_0$, there exists a fixed $d_0$-dimensional Lie subalgebra $\mathfrak{d} \subseteq \Lie(M_\amb)_\C$ such that $\Omega_q(T_q R) = \mathfrak{d}$ for all $q \in R^\circ$, and $\mathfrak{d} \subseteq A_x$.
\item Fix $q_0 = (p_0, u_0) \in R^\circ \cap \Gamma_B$, and let $\rho = (\rho_\pure, \mathbf{k}) : \pi_1(R^\circ, q_0) \to (M(\Q) \cap \ker(t) \cap \Sp(\Lambda_V, \psi)) \times \Z^r \subseteq M_\amb(\Q)$ be the monodromy representation ($\gamma^* P = P\rho_\pure(\gamma)$, $\gamma^*(\log y) = \log y + \theta\,\mathbf{k}(\gamma)$), with $J := (\overline{\rho(\pi_1(R^\circ, q_0))}^\Zar)^\circ \subseteq M_{\amb,\Q}$ and pure projection $J_\pure := \pi_\pure(J) \subseteq M^\der$. Then
\[
[\Lie J,\; \Lie J]_\C \;\subseteq\; [\mathfrak{d},\, \mathfrak{d}] \;\subseteq\; \mathfrak{d} \;\subseteq\; A_x.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2) Since $\Phi : (W, x) \to Y_x$ is a holomorphic submersion onto the smooth germ $Y_x \supseteq (H^*, 1)$, $B = \Phi^{-1}(H^*)$ is a smooth connected submanifold through $x$ with $v \in T_x B$ and $\Phi|_B : B \to H^*$ submersive. Analytic continuation on connected $\Gamma_B$ implies $R$ is irreducible and every nonempty open piece of $\Gamma_B$ is Zariski dense in $R$, with $f \circ \pi_W$ nonconstant since $df_x(v) \neq 0$. Differentiating $F = (\Phi \circ \pi_W)u^{-1}$ gives $F^{-1}dF = \Ad(u)(\pi_W^*\omega - u^{-1}du) = \Omega$.

(3) Pick $q_0 \in R^\circ \cap \Gamma_B$. On a small neighborhood $U \subseteq R^\circ$ of $q_0$, $F$ has constant rank $d_0$ with image a smooth locally closed $d_0$-dimensional submanifold $S = F(U) \ni 1$; put $\mathfrak{d} := T_1 S$. On $U \cap \Gamma_B$ we have $F \equiv 1$, hence $\Omega_q(T_q R) = dF_q(T_q R) = \mathfrak{d}$, so the algebraic Gauss map $q \mapsto \Omega_q(T_q R)$ equals $\mathfrak{d}$ identically on $R^\circ$ by Zariski density. At every $y = F(q) \in S$, $T_y S = (L_y)_* \mathfrak{d}$, so $[\mathfrak{d}, \mathfrak{d}] \subseteq \mathfrak{d}$. For $q = (p, u) \in R^\circ \cap \Gamma_B$, submersivity of $\Phi|_B$ gives $\Lie(H^*) \subseteq A_p$, so $\mathfrak{d} = \Omega_q(T_q R) \subseteq \Ad(u)(A_p)$; letting $(p_n, u_n) \to (x, 1)$ yields $\mathfrak{d} \subseteq A_x$ by constant rank of $A_p$ on $W$.

(4) On the universal cover $\pr : \widetilde{R^\circ} \to R^\circ$ based at $q_0$, the analytic continuation $\widetilde{F} := \widetilde{\Phi}\cdot (u \circ \pr)^{-1}$ satisfies $\widetilde{F}(q_0) = 1$, $\gamma^*\widetilde{F} = \rho(\gamma)^{-1}\widetilde{F}$, and $\widetilde{F}^{-1}d\widetilde{F} = \pr^*\Omega \in \mathfrak{d}$. Hence $\widetilde{F}(\widetilde{R^\circ})$ lies in the connected analytic Lie subgroup $K_{\mathfrak{d}} := \langle \exp(\mathfrak{d})\rangle \subseteq M_\amb(\C)$, forcing $\rho(\pi_1(R^\circ, q_0)) \subseteq K_{\mathfrak{d}}$. Putting $L := \overline{K_{\mathfrak{d}}}^\Zar \subseteq M_{\amb,\C}$, the Zariski-closed subgroup $C_L := \{g \in L : \Ad(g)(v) - v \in [\mathfrak{d}, \mathfrak{d}] \;\forall\, v \in \mathfrak{d}\}$ contains $\exp(\mathfrak{d})$ (since $\operatorname{ad}(X)^k(v) \in [\mathfrak{d}, \mathfrak{d}]$ for $X, v \in \mathfrak{d}$, $k \ge 1$), so $C_L = L$ and $[\Lie L, \mathfrak{d}] \subseteq [\mathfrak{d}, \mathfrak{d}]$. Repeating with $C'_L := \{g \in L : \Ad(g)(w) - w \in [\mathfrak{d}, \mathfrak{d}] \;\forall\, w \in \Lie L\}$ gives $\exp(\mathfrak{d}) \subseteq C'_L$, $C'_L = L$, and $[\Lie L, \Lie L] \subseteq [\mathfrak{d}, \mathfrak{d}]$. Since $J_\C \subseteq L$, part (3) yields $[\Lie J, \Lie J]_\C \subseteq [\mathfrak{d}, \mathfrak{d}] \subseteq \mathfrak{d} \subseteq A_x$.
\end{proof}

\subsection{Moving \texorpdfstring{$\Q$}{Q}-simple factors, fixed quotient \texorpdfstring{$Q = M/N$}{Q = M/N}, and toric residues}
\label{subsec:moving-fixed}

Decompose $M^\ad = \prod_{\alpha \in I} G_\alpha$ into its $\Q$-simple adjoint factors, and let $\widetilde{G}_\alpha \trianglelefteq M^\der$ be the corresponding $\Q$-simple almost-direct factor with Lie algebra $\tilde{\mathfrak{g}}_\alpha \subseteq \End(V)$. Because $M$ is connected, each $\tilde{\mathfrak{g}}_\alpha$ underlies a pure weight-$0$ polarized $\Q$-sub-VHS $\calG_\alpha \subseteq \End(\calV)$ on $W$ cut out by a fixed $M$-invariant projector $e_\alpha$, with $E_0$-algebraic de Rham bundle $\calG_{\alpha,\dR}$ and Kodaira--Spencer map $\KS_\alpha : TW \to \Hom(F^0 \calG_{\alpha,\dR}, \calG_{\alpha,\dR}/F^0 \calG_{\alpha,\dR})$ after shrinking $W$ over $E_0$. Partition $I = I_\mov \sqcup I_\fix$ via $I_\mov := \{\alpha \in I : \KS_\alpha \not\equiv 0\}$, $I_\fix := \{\alpha \in I : \KS_\alpha \equiv 0\}$, and set
\[
N \;:=\; \prod_{\alpha \in I_\mov} \widetilde{G}_\alpha \;\trianglelefteq\; M^\der, \qquad \mathfrak{n} \;:=\; \Lie(N) \;=\; \bigoplus_{\alpha \in I_\mov} \tilde{\mathfrak{g}}_\alpha, \qquad Q \;:=\; M / N.
\]

\begin{lemma}[Inclusion of all moving $\Q$-simple adjoint factors]
\label{lem:moving-factors}
We have $\mathfrak{n}_\C \times \{0\} \subseteq A_x$ inside $\Lie(M_\amb)_\C = \Lie(M)_\C \oplus \C^r$.
\end{lemma}

\begin{proof}
Fix $\alpha \in I_\mov$ and shrink $W$ over $E_0$ (retaining $x$) to an open $W_\alpha$ where $\KS_\alpha$ has constant positive rank $r_\alpha \ge 1$ and $K_\alpha := \ker(\KS_\alpha) \subseteq TW_\alpha$ is a free $E_0$-algebraic subbundle with global frame $X_1, \dots, X_s$. Let $D_\alpha$ be the Hermitian symmetric domain of $G_\alpha(\R)$. By Lemma~\ref{lem:level4-conn}(1), conjugation on $\Lambda_\alpha := \tilde{\mathfrak{g}}_\alpha \cap \End(\Lambda_V)$ lands inside the torsion-free arithmetic group $\Gamma_\alpha := \{g \in G_\alpha(\Q) : g(\Lambda_\alpha) = \Lambda_\alpha,\; g \equiv \id \pmod{4}\}$, so by Borel's Algebraicity Theorem \cite[Theorem~3.10]{Bor72}, the period map $\bar{\pi}_\alpha : W_\alpha(\C) \to \Gamma_\alpha \backslash D_\alpha$ (whose differential is $\KS_\alpha$) is algebraic with positive-dimensional image closure. Pulling back a nonconstant ratio of linear forms from a projective Baily--Borel embedding yields a nonconstant $f_{\alpha,\C} = P/Q \in \C(W_\alpha)$ with $df_{\alpha,\C}|_{K_\alpha} \equiv 0$. On the finite-dimensional affine space of bounded-degree polynomial pairs $(P', Q')$ over $E_0$, the conditions $Q' \not\equiv 0$, $Q'(X_j P') - P'(X_j Q') \equiv 0$ ($1 \le j \le s$), and $Q'dP' - P'dQ' \not\equiv 0$ define a constructible $E_0$-locus with a $\C$-point, hence a $\Qbar$-point $(P_0, Q_0)$ by the Nullstellensatz. Enlarging $E_0$ and shrinking $W_\alpha$ to $Q_0 \neq 0$ produces a nonconstant $f_\alpha := P_0 / Q_0 \in \calO(W_\alpha)$ with $df_\alpha|_{K_\alpha} \equiv 0$ and $f_\alpha(x) \notin \Qbar$.

Replacing $W$ by $W_\alpha$ (which preserves $A_x$) and applying Theorem~\ref{thm:subgroup-transfer} and Lemma~\ref{lem:graph-commutator} to $f_\alpha$, form $R, R^\circ, \mathfrak{d}, J$. Let $M_R := \MT(\pi_W^*\calV|_{R^\circ}) \subseteq M$. On a small marked complex ball $B_0 \subseteq R^\circ$ meeting $\Gamma_B$, any rational $M_R$-invariant weight-$0$ tensor $t$ lies in $F^0$ on $B_0 \cap \Gamma_B$, hence at $(x, 1)$ by analytic continuation along $\Gamma_B$, so $t$ is of type $(0,0)$ and fixed by $M$; since reductive groups are determined by tensor invariants \cite[Proposition~3.1(c)]{Del82}, $M_R = M$. Because $f_\alpha \circ \pi_W$ is nonconstant on $R^\circ_\alpha := R^\circ \cap \pi_W^{-1}(W_\alpha)$ and $df_\alpha|_{K_\alpha} \equiv 0$, $\KS_\alpha$ is nonzero on $R^\circ_\alpha$, so $\pi_W^* \calG_\alpha$ does not have flat Hodge filtration. By Deligne's Theorem of the Fixed Part \cite[Corollary~4.1.2]{Del71}, the pure projection $J_\pure = \pi_\pure(J) \subseteq M^\der$ acts nontrivially on $\calG_\alpha$. By Andr\'e's Normality Theorem \cite[\S5, Theorem~1]{And92}, $J_\pure$ is normal in $M_R^\der = M^\der$, forcing $\widetilde{G}_\alpha \subseteq J_\pure$. Because $J \subseteq M^\der \times \Ga^r$ with $\Ga^r$ central and $\tilde{\mathfrak{g}}_\alpha$ is perfect, Lemma~\ref{lem:graph-commutator}(4) gives
\[
\tilde{\mathfrak{g}}_{\alpha,\C} \times \{0\} \;\subseteq\; [\Lie J_\pure, \Lie J_\pure]_\C \times \{0\} \;=\; [\Lie J, \Lie J]_\C \;\subseteq\; A_x.
\]
Summing over $\alpha \in I_\mov$ yields $\mathfrak{n}_\C \times \{0\} \subseteq A_x$.
\end{proof}

Since $N \subseteq M^\der$, the similitude $t$ factors through $t_Q : Q \to \Gm$, giving $Q_\amb := Q \ltimes \Ga^r = M_\amb/(N \times \{0\})$ with quotient $\pi_{Q,\amb} : M_\amb \twoheadrightarrow Q_\amb$.

\begin{lemma}[Constant VHS for $Q = M/N$ and $E_0$-algebraic horizontal frame on $W$]
\label{lem:fixed-quotient}
After enlarging $E_0$ inside $\Qbar$ if needed (taking $Q = \Gm$, $U = \Q(1)$, $P_0 = \theta$, $\widetilde{T}_U = t_\cand$ when $m = 0$):
\begin{enumerate}
\item There exists a faithful rational representation $\rho_U : Q \hookrightarrow \GL(U)$ embedded as an $M$-subrepresentation $U \subseteq T^\mix(V) := \bigoplus_{\kappa=1}^K V^{\otimes a_\kappa} \otimes (V^\vee)^{\otimes b_\kappa}$ whose polarized $\Q$-VHS $\calU$ on $W$ has trivial monodromy ($\Gamma_U = \{1\}$) and constant Hodge homomorphism $h_s : \SSd \to Q_\R$ on $W$.
\item The $E_0$-algebraic de Rham bundle $\calU_\dR$ on $W$ admits a global $E_0$-algebraic $\nabla$-horizontal frame $\mathbf{e}_\hor$ in which the comparison matrix of $\calU$ is a single constant matrix $P_0 \in \GL(U_\C)$ across all of $W$.
\item Letting $A_{\mathrm{tr}} \in \GL_{\dim U}(\calO(W))$ convert $\mathbf{e}_\hor$ to the fixed algebraic frame of $\calU_\dR$ (so $P_U(w) = A_{\mathrm{tr}}(w)P_0$) and $T_U(w)$ be the transport induced by $T(w)$, the $E_0$-algebraic map $\widetilde{T}_U := A_{\mathrm{tr}}^{-1} T_U : W \to \GL(U)$ satisfies $\widetilde{T}_U(x) = P_0$, $\Phi_Q := \rho_U(\pi_Q \circ \Phi_\pure) = P_0^{-1}\widetilde{T}_U$, and $d(\rho_U \circ \pi_Q)_1(\omega_\pure) = \widetilde{T}_U^{-1}d\widetilde{T}_U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Embed a faithful rational representation $U$ of $Q$ into $T^\mix(V)$ via \cite[Proposition~3.1(a)]{Del82}, yielding a polarized $\Q$-VHS $\calU$ cut out by a fixed $M$-invariant projector $e_U$. On the universal cover $\widetilde{W}$, $\KS_\alpha \equiv 0$ for all $\alpha \in I_\fix$ implies $F^0\calG_\alpha$---and hence its polarization orthogonal $F^1\calG_\alpha$ and full Hodge decomposition---is flat, so $h_s^\ad : \SSd \to Q^\ad_\R$ is constant on $\widetilde{W}$. Since $\Hom(\SSd, Q^\ab_\R)$ is discrete, $h_s^\ab$ is constant, and hence $h_s : \SSd \to Q_\R$ is constant on $\widetilde{W}$. Thus $\Gamma_U$ commutes with the Weil operator $h_s(i)$, preserving both a positive-definite Hermitian polarization metric and an integral lattice, so $\Gamma_U$ is finite; Lemma~\ref{lem:level4-fin} forces $\Gamma_U = \{1\}$ directly on $W$.

(2)--(3) Trivial monodromy gives $\dim H^0(W_\C, \calU_\dR)^{\nabla = 0} = \dim_\Q U$. By regular-singular Riemann--Hilbert \cite[Theorem~II.5.9]{Del70}, horizontal sections have uniformly bounded pole order along a compactification $\overline{W}/E_0$, so solving $\nabla s = 0$ over $E_0$ yields an $E_0$-algebraic horizontal frame $\mathbf{e}_\hor$ with constant comparison matrix $P_0$. Then $\Phi_Q = P_U^{-1}T_U = P_0^{-1}A_{\mathrm{tr}}^{-1}T_U = P_0^{-1}\widetilde{T}_U$ satisfies $\widetilde{T}_U(x) = P_0$ and $\Phi_Q^{-1}d\Phi_Q = \widetilde{T}_U^{-1}d\widetilde{T}_U$.
\end{proof}

Now define the saturated sublattice $\Lambda_\const := \{\lambda \in \Z^r : y^\lambda \text{ is constant on } W\} \subseteq \Z^r$ of rank $r_0 \in [0, r]$, fix a $\Z$-basis $\lambda^{(1)}, \dots, \lambda^{(r_0)}$ of $\Lambda_\const$, let $\pi_\const : \Z^r \twoheadrightarrow \Z^{r_0}$ be $\eta \mapsto (\lambda^{(j)} \cdot \eta)_{j=1}^{r_0}$, and put $K_\tor := \ker(\pi_\const) = \Lambda_\const^\perp \subseteq \C^r$ ($\dim_\C K_\tor = r - r_0$).

\begin{lemma}[Toric residue closure for moving toric characters]
\label{lem:toric-closure}
We have $\{0\} \times K_\tor \subseteq A_x$.
\end{lemma}

\begin{proof}
Set $W_\tor := \{\mathbf{v} \in K_\tor(\Q) : (0, \mathbf{v}) \in A_x\}$. If $W_\tor \subsetneq K_\tor(\Q)$, pick $\lambda \in (\Z^r \cap W_\tor^\perp) \setminus \Lambda_\const$; then $f := y^\lambda \in \calO(W)^\times$ is nonconstant, so $f(x) \notin \Qbar$. Apply Theorem~\ref{thm:subgroup-transfer} and Lemma~\ref{lem:graph-commutator} to $f$, projecting $\Omega, \mathfrak{d}$ via $d(\pi_{Q,\amb})_1$ to $\overline{\Omega}, \overline{\mathfrak{d}} \subseteq d(\pi_{Q,\amb})_1(A_x)$, and write $\pi_{Q,\amb} \circ u = (q_u, \eta_u)$ with $t_u := t_Q(q_u)$. On Zariski-dense $\Gamma_B \subseteq R$, Lemma~\ref{lem:fixed-quotient}(3) gives $\widetilde{T}_U \circ \pi_W = P_0 q_u$ and $t_\cand \circ \pi_W = \theta t_u$, which hold identically on $R$. Hence the $Q$-components of $\pi_W^* d(\pi_{Q,\amb})_1(\omega)$ and $(q_u, \eta_u)^{-1}d(q_u, \eta_u)$ cancel identically, and $\Ad(q_u, \eta_u)$ scales $\{0\} \times \C^r$ by $t_u$, yielding
\[
\overline{\Omega} \;=\; \Bigl(0,\; \frac{dz - dy/y}{\theta} - d\eta_u\Bigr) \qquad \text{on } R_\sm.
\]
On a normal projective model $\overline{R}$ of $R$, nonconstancy of $y^\lambda \circ \pi_W$ produces a prime divisor $E \subset \overline{R}$ with $\ord_E(y^\lambda) \neq 0$. The integer vector $\mathbf{m} := (\ord_E(y_\nu))_{\nu=1}^r$ satisfies $\lambda \cdot \mathbf{m} \neq 0$ and $\mathbf{m} \in K_\tor(\Q)$ (since $y^\mu$ is constant for $\mu \in \Lambda_\const$). On a transverse smooth disk $\Delta \subset \overline{R}$ meeting $E$ at $\xi = 0$, exact meromorphic $1$-forms have zero residue, so $\Res_{\xi = 0}(-\theta\,\overline{\Omega}|_\Delta) = (0, \mathbf{m})$. Every linear functional killing $\overline{\mathfrak{d}}$ kills $-\theta\,\overline{\Omega}$ on $R^\circ$ and hence kills $(0, \mathbf{m})$, giving $(0, \mathbf{m}) \in \overline{\mathfrak{d}} \subseteq d(\pi_{Q,\amb})_1(A_x)$. Since $\ker(d(\pi_{Q,\amb})_1) = \mathfrak{n}_\C \times \{0\} \subseteq A_x$ by Lemma~\ref{lem:moving-factors}, $(0, \mathbf{m}) \in A_x$, so $\mathbf{m} \in W_\tor$, contradicting $\lambda \in W_\tor^\perp$ and $\lambda \cdot \mathbf{m} \neq 0$.
\end{proof}

\subsection{Completion of the proof of Theorem~\ref{thm:main1}}
\label{subsec:proof-main1}

\begin{theorem}[Full differential rank]
\label{thm:full-rank}
In the setting of Theorem~\ref{thm:main1}, $\dim_\C A_x = \dim M + r = \dim M_\amb$, and \eqref{eq:main1} holds.
\end{theorem}

\begin{proof}
The case $m = 0$ was proved in \S\ref{subsec:ambient-setup}; assume $m \ge 1$. Consider the surjective $\Q$-homomorphism
\[
\Pi \;:\; M_\amb = M \ltimes \Ga^r \;\twoheadrightarrow\; Q_\const \;:=\; Q \ltimes \Ga^{r_0}, \qquad (g, \eta) \longmapsto \bigl(\pi_Q(g),\, \pi_\const \eta\bigr),
\]
whose differential kernel $\ker(d\Pi_1) = \mathfrak{n}_\C \oplus K_\tor$ has dimension $\dim N + (r - r_0)$ and satisfies $\ker(d\Pi_1) \subseteq A_x$ by Lemmas~\ref{lem:moving-factors} and~\ref{lem:toric-closure}.

For each $1 \le j \le r_0$, the constant unit $y^{\lambda^{(j)}}$ takes an algebraic value $\alpha_j \in \Qbar^\times$. Enlarge $E_0$ so $\alpha_1, \dots, \alpha_{r_0} \in E_0^\times$ and choose an algebraic point $w_0 \in W(E_0)$. Since $d(y^{\lambda^{(j)}})/y^{\lambda^{(j)}} \equiv 0$, Lemma~\ref{lem:fixed-quotient}(3) yields $d\Pi_1(\omega) = (\widetilde{T}_U^{-1}d\widetilde{T}_U,\; t_\cand^{-1}d(\pi_\const z))$. The $E_0$-algebraic morphism $\Psi : W \to \GL(U) \times \A^{r_0}$, $w \mapsto (\widetilde{T}_U(w), \pi_\const z(w))$, satisfies $\Psi(x) = (P_0, \zeta')$ ($\zeta' := \pi_\const \log y(x)$) and is smooth onto its Zariski closure at the generic point $x$, so
\[
\dim_\C d\Pi_1(A_x) \;=\; \rk(d\Psi_x) \;=\; \dim\overline{\Psi(W)}^\Zar \;=\; \trdeg_{\Qbar}\Qbar(P_0, \zeta').
\]

Consider the $1$-motive $\calM_0 := [0 \to A_{w_0}] \oplus [\Z^{r_0} \xrightarrow{\alpha} \Gm]$ over $E_0$ (with $A_{w_0} := \prod_{i=1}^m A_{i,w_0}$ and $M_0 := \MT(A_{w_0}) \subseteq M$; drop the toric summand if $r_0 = 0$). Because $\lambda^{(1)}, \dots, \lambda^{(r_0)}$ are linearly independent and $z_1, \dots, z_r$ are $\Q$-linearly independent modulo $2\pi i\,\Q$, the algebraic numbers $\alpha_1, \dots, \alpha_{r_0}$ are multiplicatively independent modulo roots of unity (in particular $\alpha_j \neq 0, 1$), so \cite[Lemma~3.1]{OAI-S} and \cite[Theorem~1.2]{OAI-MT} give $\MT([\Z^{r_0} \to \Gm]) = \Gm \ltimes \Ga^{r_0}$. Put $K := \ker(\MT(\calM_0) \to M_0) \subseteq \Ga^{r_0}$; the induced quotient $M_0 \to \Gm \ltimes (\Ga^{r_0}/K)$ takes the form $g \mapsto (t(g), \varphi(g))$ for a $1$-cocycle $\varphi$, and commutativity with $c_0 = 2I_n \in M_0(\Q)$ ($t(c_0) = 4 \neq 1$) forces $\varphi(g) = (t(g) - 1)v_0$ ($v_0 := \frac{1}{3}\varphi(c_0)$), trapping the image of $M_0$ inside a $1$-dimensional conjugate of $\Gm$. By surjectivity $\MT(\calM_0) \twoheadrightarrow \Gm \ltimes \Ga^{r_0}$, this image has dimension $1 + \dim(\Ga^{r_0}/K)$, forcing $K = \Ga^{r_0}$ and $\MT(\calM_0) = M_0 \ltimes \Ga^{r_0}$ (valid for all $r_0 \ge 0$). Moreover, because $\calU$ is a constant polarized $\Q$-VHS on $W$ (Lemma~\ref{lem:fixed-quotient}(1)) and $\rho_U : Q \hookrightarrow \GL(U)$ is faithful, $\pi_Q|_{M_0} : M_0 \to Q$ has image $\MT(\calU_{w_0}) = \MT(\calU_x) = Q$, i.e., $\pi_Q|_{M_0} : M_0 \twoheadrightarrow Q$ is \emph{surjective}.

The dual system $\calS_0 := \bigoplus_{i=1}^m H^1(A_{i,w_0}) \oplus \Q(-1) \oplus \bigoplus_{j=1}^{r_0} H^1(\Gm, \{1, \alpha_j\})$ is compatibly presented over $\Spec E_0$ in \cite[\S8.1]{OAI-M} and generates the same Tannakian category as $H_1(\calM_0)^\vee$, so \cite[Theorem~1.2]{OAI-MT} gives $G_2(\calS_0) = (M_0 \ltimes \Ga^{r_0})_{\Q_2}$. By \cite[Theorem~2.11]{Del82}, the Hodge projectors of $M_0$ cut out an $M_0$-torsor $\calT_{M_0}$ over $\Qbar$, so $(P_{w_0}, \zeta')$ lies in the irreducible $\Qbar$-variety $\calT_0 := \calT_{M_0} \times \A^{r_0}$ of dimension $\dim M_0 + r_0$ (noting $e^{\zeta'_j} = \alpha_j$, so $\zeta'$ is the period vector of $\bigoplus_{j=1}^{r_0} H^1(\Gm, \{1, \alpha_j\})$). Applying \cite[Theorem~7.3]{OAI-M} to $\calS_0$ gives
\[
\trdeg_{\Qbar}\Qbar(P_{w_0}, \zeta') \;=\; \trdeg_{\Qbar}\Qbar(P_{w_0}, \theta, \zeta') \;\ge\; \dim G_2(\calS_0) \;=\; \dim M_0 + r_0 \;=\; \dim \calT_0,
\]
so $(P_{w_0}, \zeta')$ is $\Qbar$-generic in $\calT_0$. The $\Qbar$-algebraic morphism $\varpi : \calT_0 \to \GL(U) \times \A^{r_0}$, $(P', \eta') \mapsto (A_{\mathrm{tr}}(w_0)^{-1} P'_U, \eta')$ (where $P'_U$ is the tensor transport induced by $P'$ on $U$ via the fixed projector $e_U$), sends $(P_{w_0} g, \eta') \mapsto (P_0 \rho_U(\pi_Q(g)), \eta')$; by surjectivity of $\pi_Q|_{M_0}$ and faithfulness of $\rho_U$, $\dim \overline{\varpi(\calT_0)} = \dim Q + r_0$, whence $\trdeg_{\Qbar}\Qbar(P_0, \zeta') = \dim Q + r_0$. Therefore
\[
\dim_\C A_x \;=\; \dim_\C\bigl(A_x \cap \ker(d\Pi_1)\bigr) + \dim_\C d\Pi_1(A_x) \;\ge\; \bigl(\dim N + r - r_0\bigr) + \bigl(\dim Q + r_0\bigr) \;=\; \dim M + r.
\]
Hence $A_x = \Lie(M_\amb)_\C$ and $\trdeg_{\Qbar}\Qbar(b, P, 2\pi i, z, e^z) = \dim W \ge \dim_\C A_x = \dim M + r$.
\end{proof}

\section{All-Genus Shimura Modular Schanuel, Siegel--Nesterenko, and Algebraic-Nome Independence}
\label{sec:shimura}

Throughout this section, let $\tau = (\tau_1, \dots, \tau_m) \in \prod_{i=1}^m \HH_{g_i}$ ($m \ge 1$, $g_i \ge 1$) parametrize polarized complex abelian varieties $(A_1, \lambda_1), \dots, (A_m, \lambda_m)$ of types $D_1, \dots, D_m$ in fixed rational symplectic bases (so each $\tau_i \in \HH_{g_i}$ is symmetric with positive-definite imaginary part), with moduli coordinates $b = (b_1, \dots, b_m)$ on a smooth characteristic-zero fine level-$4$ chart $\prod_{i=1}^m \calA_{g_i, D_i}(4)_\Q$, and let $z_1, \dots, z_r \in \C$ be $\Q$-linearly independent modulo $2\pi i\,\Q$. Set $M := \MT(\prod_{i=1}^m A_i)$ and $D_M := M(\R)^+ \cdot h_x \subseteq \prod_{i=1}^m \HH_{g_i}$, with compact dual $\check{D}_M = M_\C / P_M \subseteq \prod_{i=1}^m \LG(g_i, 2g_i)$ (defined over a finite reflex field inside $\Qbar$), where $P_M$ stabilizes $F^0 V_\C = V^{0,-1}$ ($\Lie(P_M) = \mathfrak{m}^{0,0} \oplus \mathfrak{m}^{1,-1}$, $\dim_\C D_M = \dim_\C \mathfrak{m}^{-1,1}$).

\subsection{Proof of Theorem~\ref{thm:main2} (derivative-free Shimura Modular Schanuel and MLW)}
\label{subsec:proof-main2}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
Set $K := \Qbar(\tau, b, z, e^z)$ and $L := \Qbar(b, P, 2\pi i, z, e^z)$, where $z = (z_1, \dots, z_r)$ and $e^z = (e^{z_1}, \dots, e^{z_r})$. In a Hodge-adapted algebraic de Rham basis of $H^1_\dR(A_i)$ defined over $\Qbar(b_i)$, the top $g_i \times 2g_i$ block of $P_i$ is $(\Omega_{i,1}\;\;\Omega_{i,2})$ with $\tau_i = \Omega_{i,1}^{-1}\Omega_{i,2}$, so $\tau \in \Qbar(b, P)$ and $K \subseteq L$.

By \cite[Proposition~2.9, Remark~2.10, Theorem~2.11]{Del82}, the rational Hodge tensors defining $M$ are absolute Hodge with de Rham realizations over $\Qbar(b)^\alg$, cutting out an $M$-torsor $\calT_M$ over $\Qbar(b)^\alg$ of dimension $\dim M$ containing $P$. Let $L_\dR := \Ann(F^1 H^1_\dR) \subset V_\dR$ (defined over $\Qbar(b)$). Since $P^{-1}(L_\dR) = F^0 V_\C$ is the graph of $-\tau$ in the symplectic Betti basis, the $\Qbar(b)^\alg$-algebraic morphism $\pi_{\check{D}} : \calT_M \to \check{D}_M$, $P' \mapsto (P')^{-1}(L_\dR)$, has $P_M$-torsor fibers of dimension $\dim P_M = \dim M - \dim_\C D_M$, and $\pi_{\check{D}}(P) \in \check{D}_M(K)$. Since $2\pi i$ is extracted algebraically from $P \in \calT_M$ via $\psi_\dR(Pu, Pv) = (2\pi i)\,\psi(u, v)$, we obtain $\trdeg_K L \le \dim P_M = \dim M - \dim_\C D_M$. Subtracting from Theorem~\ref{thm:main1} ($\trdeg_{\Qbar} L \ge \dim M + r$) yields
\[
\trdeg_{\Qbar} K \;=\; \trdeg_{\Qbar} L - \trdeg_K L \;\ge\; (\dim M + r) - (\dim M - \dim_\C D_M) \;=\; \dim_\C D_M + r,
\]
proving (1). Setting $r = 0$ and $\tau$ algebraic yields $\trdeg_{\Qbar}\Qbar(b) \ge \dim_\C D_M$; conversely, $b$ lies in the smallest special subvariety $S_M$ defined over $\Qbar$ of dimension $\dim_\C D_M$, giving the reverse inequality and hence the exact equality \eqref{eq:main2-mlw} in (2).
\end{proof}

\subsection{Parabolic \texorpdfstring{$2$}{2}-jet faithfulness and proof of Theorem~\ref{thm:main3}}
\label{subsec:mscd}

Decompose $\Lie(M^\ad)_\C = \bigoplus_\beta \mathfrak{h}_\beta$ into complex simple ideals and define the effective complex adjoint Lie algebra and group
\[
\mathfrak{g}_\eff \;:=\; \bigoplus_{\beta :\, \mathfrak{h}_\beta^{-1,1} \neq 0} \mathfrak{h}_\beta \;\subseteq\; \Lie(M^\ad)_\C, \qquad G_\eff \;\subseteq\; M^\ad_\C,
\]
both defined over $\Qbar$ (splitting field of $M^\ad$). Then $G_\eff$ is the exact quotient of $M_\C$ acting faithfully on $\check{D}_M = G_\eff / P_\eff$, where $P_\eff = L_0 \ltimes \exp(\mathfrak{g}_{+1})$ corresponds to the $3$-grading $\mathfrak{g}_\eff = \mathfrak{g}_{-1} \oplus \mathfrak{g}_0 \oplus \mathfrak{g}_{+1}$ ($\mathfrak{g}_{-1} := \mathfrak{g}_\eff^{-1,1}$, $\mathfrak{g}_0 := \mathfrak{g}_\eff^{0,0}$, $\mathfrak{g}_{+1} := \mathfrak{g}_\eff^{1,-1}$).

\begin{lemma}[Faithfulness of the parabolic $2$-jet action on $\check{D}_M$]
\label{lem:2jet-faithful}
Under the left action of $P_\eff = L_0 \ltimes \exp(\mathfrak{g}_{+1})$ on the opposite Bruhat cell $U_- = \exp(\mathfrak{g}_{-1}) \hookrightarrow \check{D}_M$ in the Harish-Chandra chart $X \mapsto \exp(X) P_\eff$ near $X = 0$:
\begin{enumerate}
\item For $p = \ell \exp(Z) \in P_\eff$ ($\ell \in L_0$, $Z \in \mathfrak{g}_{+1}$) and small $X \in \mathfrak{g}_{-1}$,
\[
p \cdot X \;=\; \Ad(\ell)(X) + \frac{1}{2}\Ad(\ell)\bigl([X, [X, Z]]\bigr) + O(X^3).
\]
\item The stabilizer in $P_\eff$ of the $2$-jet of the identity at $X = 0$ is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $[\mathfrak{g}_{\pm 1}, \mathfrak{g}_{\pm 1}] = 0$ and $\operatorname{ad}(Z)^3(\mathfrak{g}_{-1}) = 0$, we have $\exp(Z)\exp(X)\exp(-Z) = \exp(X + Y_0 + Y_1)$ with $Y_0 := [Z, X] \in \mathfrak{g}_0$ and $Y_1 := \frac{1}{2}[Z, [Z, X]] \in \mathfrak{g}_{+1}$. Writing $\exp(X + Y_0 + Y_1) = \exp(X + W)\exp(Y_0 + Y_1 + Q_0 + O(X^3))$ ($W \in \mathfrak{g}_{-1}$, $Q_0 \in \mathfrak{g}_0$ quadratic in $X$), Baker--Campbell--Hausdorff gives $W + \frac{1}{2}[X, Y_0] = 0$ in degree $-1$, hence $W = \frac{1}{2}[X, [X, Z]]$. Left-multiplying by $\ell \in L_0$ yields (1).

(2) Suppose $p = \ell \exp(Z)$ fixes the $2$-jet at $0$. Linear terms give $\Ad(\ell)|_{\mathfrak{g}_{-1}} = \id_{\mathfrak{g}_{-1}}$. If $H \in \mathfrak{g}_0$ satisfies $[H, \mathfrak{g}_{-1}] = 0$, Killing-form duality between $\mathfrak{g}_{-1}$ and $\mathfrak{g}_{+1}$ gives $[H, \mathfrak{g}_{+1}] = 0$; since every simple ideal of $\mathfrak{g}_\eff$ meets $\mathfrak{g}_{-1} \oplus \mathfrak{g}_{+1}$, we have $[\mathfrak{g}_{-1}, \mathfrak{g}_{+1}] = \mathfrak{g}_0$, so $[H, \mathfrak{g}_0] = 0$ and $H \in Z(\mathfrak{g}_\eff) = 0$. Thus $\ker(L_0 \to \GL(\mathfrak{g}_{-1}))$ is finite. Quadratic terms give $[X, [X, Z]] = 0$ for all $X \in \mathfrak{g}_{-1}$; polarizing and using $[\mathfrak{g}_{-1}, \mathfrak{g}_{-1}] = 0$ with the Jacobi identity gives $[X, [Y, Z]] = 0$ for all $X, Y \in \mathfrak{g}_{-1}$. By the previous step $[Y, Z] = 0$ for all $Y \in \mathfrak{g}_{-1}$, whence $[Z, \mathfrak{g}_0] = 0$ and $Z \in Z(\mathfrak{g}_\eff) = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main3}]
Put $K_2 := \Qbar(\tau, J^2_\tau(\phi), z, e^z)$ and $L := \Qbar(b, P, 2\pi i, z, e^z)$. If $d = \dim_\C D_M = 0$, then $G_\eff = \{1\}$: part (1) follows from Theorem~\ref{thm:main2}(1), while (2) follows from \cite[Theorem~1.5]{OAI-S} (or Theorem~\ref{thm:main1} minus $\dim\ker(t) = \dim M - 1$). Assume now that $d \ge 1$. Since $S_M \to \prod_{i=1}^m \calA_{g_i, D_i}(4)_\Q$ is quasi-finite over $\Qbar$, the coordinates $b$ and $s(\tilde{b})$ are mutually algebraic; differentiating $\tau = \Omega_1^{-1}\Omega_2$ twice via the algebraic Gauss--Manin connection and inverting the $2$-jet of $s \mapsto \tau(s)$ gives $K_2 \subseteq L^\alg$.

In a local Hodge-adapted algebraic frame of $\calV_\dR$ around $\tilde{b}$ over $\Qbar(b)^\alg$, let $Y(s) \in \GL_n(\Qbar(b)^\alg[[s - s(\tilde{b})]])$ solve $dY + A_\GM(s)Y = 0$ with $Y(s(\tilde{b})) = I_n$, and let $L_s := \Ann(F^1 H^1_{\dR, s})$. Then $P(s) = Y(s)P$ and the period map takes the form $[\tau(s)] = P^{-1}\psi_b(s)$ with $\psi_b(s) := Y(s)^{-1}(L_s)$ having Taylor coefficients in $\Qbar(b)^\alg$. Any $P' \in \calT_M(\C)$ inducing the same $2$-jet $J^2_\tau(\phi)$ satisfies $(P')^{-1}\psi_b(s) \equiv P^{-1}\psi_b(s) \pmod{(s - s(\tilde{b}))^3}$; composing with $\phi$ shows that $g := (P')^{-1}P \in M(\C)$ maps to an element $\bar{g} \in P_\eff$ fixing the $2$-jet at $[\tau]$, which lies in the finite stabilizer of Lemma~\ref{lem:2jet-faithful}(2). Thus the fiber over $(b, \tau, J^2_\tau(\phi))$ in $\calT_M$ is a finite union of cosets of $K_{\mathrm{nc}} := \ker(M_{\Qbar} \twoheadrightarrow G_\eff)$ of dimension $\dim M - \dim_\C G_\eff$, giving $\trdeg_{K_2^\alg} L^\alg \le \dim M - \dim_\C G_\eff$ and proving (1).

For (2), adjoining $2\pi i$ fixes the similitude $t(g) = 1$ via $\psi_\dR(P'u, P'v) = \theta\,\psi(u,v)$. Since $M^\der \subseteq \ker(t)$ while $t : M \twoheadrightarrow \Gm$ is surjective, $(M_{\Qbar} \twoheadrightarrow G_\eff) \times t : M_{\Qbar} \twoheadrightarrow G_\eff \times \Gm$ is surjective with kernel of dimension $\dim M - \dim_\C G_\eff - 1$, proving (2). For (3), by Fonseca \cite[Theorems~0.8, 12.3, \S12.4]{Fon23}, $\Qbar(b(\tau), P(\tau), 2\pi i)$ is a finite algebraic extension of $\Qbar(2\pi i, \tau, \phi_g(\tau))$, so Theorem~\ref{thm:main1} yields (3) immediately.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main4} (multi-point algebraic-nome independence)}
\label{subsec:proof-main4}

\begin{proof}[Proof of Theorem~\ref{thm:main4}]
Set $z^{(k)}_{ij} := 2\pi i\,\tau^{(k)}_{ij}$ ($1 \le k \le m$, $1 \le i \le j \le g_k$). Multiplicative independence of the algebraic nomes $q^{(k)}_{ij} = e^{z^{(k)}_{ij}} \in \Qbar^\times$ makes the $N_{\mathrm{nome}}$ numbers $z^{(k)}_{ij}$ $\Q$-linearly independent modulo $2\pi i\,\Q$. Applying \cite[Theorem~1.5]{OAI-S} to $(2\pi i, \{z^{(k)}_{ij}\})$ gives $\trdeg_{\Qbar}\Qbar(2\pi i, \{\tau^{(k)}_{ij}\}) \ge 1 + N_{\mathrm{nome}}$, forcing all $N_{\mathrm{nome}}$ entries $\tau^{(k)}_{ij}$ to be algebraically independent over $\Qbar$.

Let $M := \MT(\prod_{k=1}^m X_{\tau^{(k)}}) \subseteq \Gm \cdot \prod_{k=1}^m \Sp_{2g_k}$. Because the compact dual $\check{D}_M \subseteq \prod_{k=1}^m \LG(g_k, 2g_k)$ is defined over $\Qbar$ and contains $[\tau]$ in the Harish-Chandra chart $\prod_{k=1}^m \Sym_{g_k}$, algebraic independence of $\{\tau^{(k)}_{ij}\}$ forces $\dim_\C D_M = \dim_\C \check{D}_M = N_{\mathrm{nome}}$. In the $3$-grading $\mathfrak{g} = \mathfrak{g}_{-1} \oplus \mathfrak{g}_0 \oplus \mathfrak{g}_{+1}$ of $\bigoplus_{k=1}^m \mathfrak{sp}_{2g_k, \C}$, $\mathfrak{m}_\C := \Lie(M^\der)_\C$ has $\dim_\C \mathfrak{m}_{-1} = N_{\mathrm{nome}} = \dim_\C \mathfrak{g}_{-1}$, so $\mathfrak{m}_{-1} = \mathfrak{g}_{-1}$, $\mathfrak{m}_{+1} = \mathfrak{g}_{+1}$ by conjugation, and $\mathfrak{m}_0 \supseteq [\mathfrak{m}_{-1}, \mathfrak{m}_{+1}] = \mathfrak{g}_0$. Hence $M^\der = \prod_{k=1}^m \Sp_{2g_k}$ and $M = \Gm \cdot \prod_{k=1}^m \Sp_{2g_k}$ (so the factors $X_{\tau^{(k)}}$ are pairwise non-isogenous), proving (1).

For (2), applying Theorem~\ref{thm:main1} to $(X_{\tau^{(1)}}, \dots, X_{\tau^{(m)}})$ with the $r = N_{\mathrm{nome}}$ logarithms $z^{(k)}_{ij} = 2\pi i\,\tau^{(k)}_{ij}$ and invoking Fonseca's finite field extension \cite[Theorem~12.3]{Fon23} on each factor gives
\[
\trdeg_{\Qbar}\Qbar\Bigl(2\pi i,\; \bigl\{\tau^{(k)}, \phi_{g_k}(\tau^{(k)})\bigr\}_{k=1}^m\Bigr) \;\ge\; \dim M + N_{\mathrm{nome}} \;=\; 1 + \sum_{k=1}^m \frac{5g_k^2 + 3g_k}{2}.
\]
Because $B_{g_k, \Q}$ is smooth and geometrically irreducible of dimension $g_k(2g_k+1)$ \cite[Theorem~0.2 and \S12]{Fon23}, $\A^1 \times \prod_{k=1}^m (\Sym_{g_k} \times B_{g_k})$ is geometrically irreducible of exact dimension $1 + \sum_{k=1}^m (5g_k^2 + 3g_k)/2$, equality and $\Qbar$-Zariski genericity follow.
\end{proof}

\subsection{Transfer to arbitrary abelian-type Shimura varieties and classical specializations}
\label{subsec:abelian-type}

\begin{proof}[Proof of Corollary~\ref{cor:abelian-type}]
By definition of abelian type \cite[\S2.3]{Del79}, \cite{Mil05}, \cite[\S4.8]{FP23}, there is a Hodge-type Shimura datum $(G_1, X_1) \hookrightarrow (\GSp_{2g}, \HH_g^\pm)$ and a central isogeny of derived groups giving an isomorphism $(G_1^\ad, X_1^+) \xrightarrow{\sim} (G^\ad, X^+)$. Refining neat levels compatibly, canonical-model functoriality \cite[Theorem~5.16, Remark~13.8]{Mil05} yields a common smooth connected finite \'etale cover $S' \to S_K, S_{1,K_1}$ over $\Qbar$, with $S_{1,K_1}$ quasi-finite and locally immersive into the Siegel moduli space over $\Qbar$. Because the Mumford--Tate groups of lifted and original points share the same adjoint image, $D_M$ and $G_\eff$ coincide on both sides, and the $\Qbar$-isomorphism $\check{D}_{G_1} \xrightarrow{\sim} \check{D}_G$ intertwines their actions. Passing to smooth neat special Shimura varieties and their common finite \'etale cover over $\Qbar$, the moduli fields and $2$-jet fields agree up to finite algebraic extension. Applying Theorems~\ref{thm:main2} and~\ref{thm:main3}(1)--(2) to the Hodge-type lift transfers every bound verbatim to $S_K$, while Theorem~\ref{thm:main1} applies directly to the lifted abelian variety.
\end{proof}

Specializing Theorems~\ref{thm:main1}--\ref{thm:main4} and Corollary~\ref{cor:abelian-type} to Hodge-generic points of classical abelian-type Shimura families (at $r = 0$; add $+r$ with $r$ independent exponentials) yields Table~\ref{tab:shimura} and the quantitative joint-field $(\tau, b)$ / $2$-jet / full-period lower-bound comparison in Figure~\ref{fig:shimura-gap}; detailed derivations (including the central-torus divisibility $s \mid d$ for quaternionic lifts and the separation between $2$-jet and full period bounds on Picard, quaternionic, and Mumford families) appear in Appendix~\ref{app:shimura}.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
  font=\sffamily,
  halo/.style={fill=white, fill opacity=0.92, text opacity=1, inner sep=1.0pt, rounded corners=0.8pt}
]

\def\ox{4.35}
\def\oy{0.75}
\def\xw{10.60}
\def\yh{5.20}
\def\xmax{25}

\node[font=\small\bfseries, anchor=south] at (8.25, 6.72)
  {Joint $(\tau, b)$, $2$-Jet, and Full-Period Transcendence Lower Bounds Across Shimura Families ($r = 0$)};

\begin{scope}[shift={(-0.15, 6.08)}]
  \draw[black!22, rounded corners=2pt, fill=white] (0, 0) rectangle (16.95, 0.48);
  \fill[blue!70!black] (0.22, 0.17) rectangle ++(0.14, 0.14);
  \node[font=\tiny, anchor=west] at (0.42, 0.24) {Joint $(\tau,b)$ $\dim_\C D_M$ (Thm.\ 1.2)};

  \fill[violet!75!black] (4.85, 0.31) -- ++(-0.08, -0.15) -- ++(0.16, 0) -- cycle;
  \node[font=\tiny, anchor=west] at (5.05, 0.24) {$2$-jet $+ 2\pi i$ (Thm.\ 1.3)};

  \fill[green!42!black] (8.25, 0.33) -- ++(0.09, -0.09) -- ++(-0.09, -0.09) -- ++(-0.09, 0.09) -- cycle;
  \node[font=\tiny\bfseries, text=green!30!black, anchor=west] at (8.44, 0.24) {Full periods $\dim M$ (Thm.\ 1.1)};

  \draw[green!45!black, line width=2.4pt] (12.95, 0.24) -- (13.43, 0.24);
  \node[font=\tiny\bfseries, text=green!30!black, anchor=west] at (13.52, 0.24) {Gap unseen by $2$-jets};
\end{scope}

\foreach \xv in {0, 5, 10, 15, 20, 25}{
  \pgfmathsetmacro{\px}{\ox + \xv/\xmax*\xw}
  \draw[black!12, line width=0.4pt] (\px, \oy) -- (\px, \oy + \yh);
  \draw[black!75] (\px, \oy) -- (\px, \oy - 0.10);
  \node[font=\scriptsize, anchor=north] at (\px, \oy - 0.13) {$\xv$};
}
\draw[black!80, line width=0.75pt, ->, >=stealth] (\ox, \oy) -- (\ox + \xw + 0.35, \oy)
  node[right, font=\scriptsize\bfseries] {$\operatorname{trdeg}_{\overline{\mathbb{Q}}}$};
\draw[black!80, line width=0.75pt] (\ox, \oy) -- (\ox, \oy + \yh);

\foreach \idx/\fam/\dm/\dj/\df/\note in {
  6/{Siegel $\mathcal{A}_3$ ($g = 3$)}/6/22/22/{exact match},
  5/{K3 / Orthogonal ($d = 5$)}/5/22/22/{exact match},
  4/{Hilbert $\mathcal{H}_F$ ($g = 4$)}/4/13/13/{exact match},
  3/{Picard ball $\mathbb{B}^3$ ($d = 3$)}/3/16/17/{$+1$ CM center},
  2/{Quaternionic ($d = 3, s = 1, c = 1$)}/1/4/10/{$+6$ compact $\mathrm{SU}(2)$},
  1/{Mumford fourfold ($g = 4$)}/1/4/10/{$+6$ compact $\mathrm{SU}(2)$}}{
  \pgfmathsetmacro{\py}{\oy + (\idx - 0.5)*(\yh/6)}
  \pgfmathsetmacro{\xm}{\ox + \dm/\xmax*\xw}
  \pgfmathsetmacro{\xj}{\ox + \dj/\xmax*\xw}
  \pgfmathsetmacro{\xf}{\ox + \df/\xmax*\xw}
  \draw[black!16, line width=0.55pt] (\ox, \py) -- (\ox + \xw, \py);
  \node[font=\scriptsize\bfseries, anchor=east, align=right] at (\ox - 0.16, \py) {\fam};

  \draw[black!45, line width=1.1pt] (\xm, \py) -- (\xj, \py);
  \ifnum\df>\dj
    \draw[green!45!black, line width=2.8pt] (\xj, \py) -- (\xf, \py);
    \node[font=\tiny\bfseries, text=green!30!black, halo, anchor=west] at (\xf + 0.22, \py) {\df\ (\note)};
  \else
    \node[font=\tiny, text=black!65, halo, anchor=west] at (\xf + 0.22, \py) {\df\ (\note)};
  \fi

  \fill[blue!70!black] (\xm, \py) ++(-0.075, -0.075) rectangle ++(0.15, 0.15);
  \node[font=\tiny, text=blue!70!black, anchor=south] at (\xm, \py + 0.11) {$\dm$};

  \ifnum\df>\dj
    \fill[violet!75!black] (\xj, \py) ++(0, 0.095) -- ++(-0.085, -0.16) -- ++(0.17, 0) -- cycle;
    \node[font=\tiny, text=violet!75!black, anchor=south] at (\xj, \py + 0.11) {$\dj$};
    \fill[green!42!black] (\xf, \py) ++(0, 0.105) -- ++(0.105, -0.105) -- ++(-0.105, -0.105) -- ++(-0.105, 0.105) -- cycle;
  \else
    \fill[green!42!black] (\xf, \py) ++(0, 0.105) -- ++(0.105, -0.105) -- ++(-0.105, -0.105) -- ++(-0.105, 0.105) -- cycle;
    \fill[violet!75!black] (\xj, \py) ++(0, 0.075) -- ++(-0.068, -0.13) -- ++(0.136, 0) -- cycle;
  \fi
}

\end{tikzpicture}}
\caption{Quantitative comparison of Hodge-generic transcendence degree lower bounds across six classical abelian-type Shimura families (at $r = 0$; Table~\ref{tab:shimura} and Appendix~\ref{app:shimura}). Blue squares show the joint-field $(\tau, b)$ lower bound $\dim_\C D_M$ of Theorem~\ref{thm:main2}(1) (which equals the moduli-only transcendence degree $\trdeg_{\Qbar}\Qbar(b)$ when $\tau$ is algebraic, Theorem~\ref{thm:main2}(2)); purple triangles show $2$-jet lower bounds with $2\pi i$, equal to $\dim_\C G_\eff + 1$ (Theorem~\ref{thm:main3}(2)); green diamonds show full-period lower bounds $\dim M$ (Theorem~\ref{thm:main1} and Corollary~\ref{cor:abelian-type}). On Siegel, K3/orthogonal, and Hilbert families the $2$-jet and full-period lower bounds coincide, whereas on Picard balls ($\mathbb{B}^3$: $16$ vs.\ $17$) an extra central CM torus adds $+1$ and on $c = 1$ quaternionic lifts and Mumford fourfolds ($4$ vs.\ $10$) two compact $\mathrm{SU}(2)$ factors invisible to $2$-jets contribute $+6$ to the full-period lower bound.}
\label{fig:shimura-gap}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Hodge-generic transcendence degree lower bounds across classical abelian-type Shimura families (at $r = 0$; add $+r$ with $r$ independent exponentials). Column $\dim_\C D_M$ gives the joint-field $(\tau, b)$ lower bound of Theorem~\ref{thm:main2}(1) (and exact moduli-field equality $\trdeg_{\Qbar}\Qbar(b) = \dim_\C D_M$ when $\tau$ is algebraic, Theorem~\ref{thm:main2}(2)); the remaining columns give lower bounds for $2$-jets with $2\pi i$ (Theorem~\ref{thm:main3}(2)) and full periods (Theorem~\ref{thm:main1}). Full derivations appear in Appendix~\ref{app:shimura}.}
\label{tab:shimura}
\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.255\textwidth}rrrr@{}}
\toprule
\textbf{Shimura family} & \textbf{Generic $\MT$ group $M$ (lift)} & $\dim_\C D_M$ & $\dim_\C G_\eff$ & $2\text{-jet}{+}2\pi i$ & $\dim M$ \\
\midrule
Siegel $\calA_g$ ($g \ge 1$) & $\GSp_{2g}$ & $g(g+1)/2$ & $g(2g+1)$ & $1 + g(2g+1)$ & $1 + g(2g+1)$ \\
Hilbert $\calH_F$ ($[F:\Q]=g$) & $\Gm \cdot \Res_{F/\Q}\SL_2$ & $g$ & $3g$ & $3g + 1$ & $3g + 1$ \\
Quaternionic ($d$ places, $s$ split) & $M^\der \sim \Res_{F/\Q}\SL_1(B)$, $c = \dim Z(M)^\circ$ & $s$ & $3s$ & $3s + 1$ & $3d + c$ \\
Picard ball $\mathbb{B}^d$ ($d \ge 2$) & $\GU(d,1)$ over imag.\ quad.\ $K$ & $d$ & $d^2 + 2d$ & $(d+1)^2$ & $(d+1)^2 + 1$ \\
Split $(1,1)$ disk ($d = 1$) & $\{g \in \GU(1,1) : \det_K(g) = t(g)\}$ & $1$ & $3$ & $4$ & $4$ \\
Orthogonal / K3 ($1 \le d \le 19$) & $\mathrm{GSpin}(2, d)$ (Kuga--Satake) & $d$ & $\binom{d+2}{2}$ & $1 + \binom{d+2}{2}$ & $1 + \binom{d+2}{2}$ \\
Mumford fourfold ($g = 4$) & $\Gm \cdot \Res_{F/\Q}\SL_1(D)$ (cubic $F$) & $1$ & $3$ & $4$ & $10$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section{Discussion}
\label{sec:discussion}

Theorems~\ref{thm:main1}--\ref{thm:main4} and Corollary~\ref{cor:abelian-type} establish the pure abelian case of Andr\'e's Generalized Period Conjecture across every dimension $g \ge 1$, prove all-genus Shimura Modular Schanuel (derivative-free and $2$-jet MSCD) for every abelian-type Shimura variety, and establish the higher-genus Siegel--Nesterenko and algebraic-nome bounds on $\HH_g$. Three natural mathematical directions remain open beyond the scope of our argument.

First, Theorem~\ref{thm:bezout} dominates the affine closure $\overline{G} \subset \End(V)$ of any Mumford--Tate group $G = \MT(V) \subset \GL_n$ by at most $n^2$ conjugate Hodge cocharacter lines, yielding the super-exponential B\'ezout degree bound $D_0(n) = n^{2n^2}$. For all classical families in Table~\ref{tab:shimura}---symplectic, unitary, and orthogonal groups as well as Weil restrictions of $\SL_2$---the projective degree of $\overline{G}$ grows far more slowly, motivating the following sharp degree problem:

\begin{conjecture}[Exponential degree bound for Mumford--Tate closures]
\label{conj:mt-degree}
There exists an absolute constant $C > 1$ such that for every polarized $\Q$-Hodge structure $(V, \psi)$ of weight $-1$, Hodge type $\{(-1,0), (0,-1)\}$, and dimension $n = 2g \ge 2$, the projective degree of the affine closure $\overline{\MT(V)}_\C \subset \End(V_\C)$ satisfies $\deg(\overline{\MT(V)}_\C) \le C^{n^2}$.
\end{conjecture}

\begin{question}[Non-abelian and mixed motives]
\label{q:nonabelian}
Our proof of Theorem~\ref{thm:main1} uses abelian varieties at three structural junctures: Deligne's and Andr\'e's absolute-Hodge and motivated-cycle theorems \cite{Del82,And96}, the companion degree-free height bound \cite{Goe26a} (which relies on Bertini curve retraction inside the fiber square $\calA \times_{W_0} \calA$), and the Mumford--Tate theorem \cite{OAI-MT}. To what extent can the bounded-degree projector and constructible subgroup-transfer method of \S\S\ref{sec:bezout}--\ref{sec:subgroup-transfer} be extended to polarized variations of Hodge structure of weight $\ge 2$---such as hyperk\"ahler varieties, Calabi--Yau threefolds, non-abelian-type Shimura varieties, and general mixed motives---to attack Andr\'e's Generalized Period Conjecture \cite[\S23.4.1]{And04} beyond the abelian-type regime?
\end{question}

\begin{question}[Effective transcendence measures in higher genus]
\label{q:measures}
Theorem~\ref{thm:main2} upgrades Shiga--Wolfart and Cohen \cite{SW95,Coh96} to exact equality $\trdeg_{\Qbar}\Qbar(b) = g(g+1)/2$ for every Hodge-generic algebraic $\tau \in \HH_g$, and Theorem~\ref{thm:main4} yields exact transcendence degree $1 + (5g^2+3g)/2$ at Siegel points with multiplicatively independent algebraic nomes, yet the moving-sheet limit $k \to \infty$ produces no explicit algebraic-independence measure. Can one extract effective lower bounds for $|P(2\pi i, \tau, \phi_g(\tau))|$ in terms of $\deg P$ and $h(P)$ at multiplicatively independent algebraic-nome points of genus $g \ge 2$, extending Nesterenko's quantitative measures from genus $1$?
\end{question}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Constructible Parameter Space of Subgroups and Uniform Contact Bounds}
\label{app:constructible}

We give the complete proof of Lemma~\ref{lem:constructible}, establishing $\Q$-constructibility of the bounded-degree subgroup strata $\calS_{h,I,J}$, the uniform Noetherian contact bound $C_1 j^{h-1}$, and $E_0$-constructibility of the transfer locus $\mathcal{C} \subseteq W$.

\begin{proof}[Proof of Lemma~\ref{lem:constructible}]
\emph{(1) Stratum constructibility and germ identification.} Condition $P_\alpha(1_\calM) = 0$ holds identically on $\calP_0$. Since $M_\amb \subset \calU$ is defined by fixed polynomial equations over $\Q$ and $(u, v) \mapsto u v^{-1}$ is a regular $\Q$-morphism $\calU \times \calU \to \calU$ by \eqref{eq:group-law}, the subgroup closure condition
\[
\forall u, v \in \calU:\; \bigl(\mathbf{P}(u) = 0 \implies u \in M_\amb\bigr) \;\wedge\; \bigl(\mathbf{P}(u) = 0 \wedge \mathbf{P}(v) = 0 \implies \mathbf{P}(u v^{-1}) = 0\bigr)
\]
is a first-order ring formula with parameter $\mathbf{P} \in \calP_0$, hence defines a $\Q$-constructible subset of $\calP_0$ by Chevalley's theorem (quantifier elimination for $\mathrm{ACF}_0$). For the dimension condition $\dim V_\calU(\mathbf{P}) = h$, consider the incidence morphism $\calI := \{(u, \mathbf{P}) \in \calU \times \calP_0 : \mathbf{P}(u) = 0\} \to \calP_0$; by upper semicontinuity of local fiber dimension on the source \cite[Theorem~13.1.3]{EGAIV3}, the loci $\calI_{\ge h}$ and $\calI_{\ge h+1}$ are closed over $\Q$, so $\pr_{\calP_0}(\calI_{\ge h}) \setminus \pr_{\calP_0}(\calI_{\ge h+1})$ is $\Q$-constructible by Chevalley's theorem. The rank-$c$ Jacobian condition and $\Delta_{I,J}(\mathbf{P}) \neq 0$ are locally closed over $\Q$, so each $\calS_{h,I,J}$ is $\Q$-constructible.

For any $\mathbf{P} \in \calS_{h,I,J}(\C)$, $H_{\mathbf{P}} := V_\calU(\mathbf{P})_\red$ is a closed $h$-dimensional algebraic subgroup of $M_{\amb,\C}$, smooth by Cartier's theorem, so $(H_{\mathbf{P}}^\circ, 1_\calM)$ is an irreducible smooth $h$-dimensional germ. Since $\Delta_{I,J}(\mathbf{P}) \neq 0$ and $P_{\alpha_i}(1_\calM) = 0$, the holomorphic implicit function theorem shows that the germ $(V(P_{\alpha_1}, \dots, P_{\alpha_c}), 1_\calM)$ is also smooth, irreducible, and $h$-dimensional containing $(H_{\mathbf{P}}^\circ, 1_\calM)$; hence they coincide identically, giving $J_{H_{\mathbf{P}}^\circ} = (P_{\alpha_1}, \dots, P_{\alpha_c})\calO$ and $\Lie(H_{\mathbf{P}}^\circ) = \bigcap_{i=1}^c \ker(dP_{\alpha_i}|_{1_\calM})$. If $H \subseteq M_\amb$ satisfies Lemma~\ref{lem:hilbert-local}(2) with $h = \dim H$, any $s$-tuple $\mathbf{P}$ spanning $I_D(H)$ over $\Q$ (padded by zeros if $\dim I_D(H) < s$, including the all-zero tuple when $c = 0$) lies in $\calS_{h,I,J}(\Q)$ for some $(I, J)$ with $H_{\mathbf{P}}^\circ = H_\C$.

\emph{(2)--(3) Formal implicit function theorem, uniform contact bound, and constructibility of $\mathcal{C}$.} Work on the smooth affine open $W$ over $E_0$ (retaining $x$) of \S\ref{subsec:jet-transfer} carrying \'etale coordinates $\xi = (\xi_1, \dots, \xi_{d_W})$ ($d_W = \dim W$), constant rank $\rho_0 := \dim A_p$, and a fixed $\rho_0 \times \rho_0$ minor of $\omega$ invertible in $E_0[W]$. Since $\Phi_p$ uniquely solves $d_w \Phi_p = \Phi_p \cdot \omega(w)$ with $\Phi_p(p) = 1_\calM$, recursive differentiation in $\xi$ expresses every Taylor coefficient of $\Phi_p$ in $\xi - \xi(p)$ inside $E_0[W]$. Passing to the shifted coordinates $\tilde{u} := u - 1_\calM$ vanishing at $1_\calM$ and inverting the fixed $\rho_0 \times \rho_0$ slice formally yields $\nu := N_\calM - \rho_0$ formal graph equations $G_1(\tilde{u}), \dots, G_\nu(\tilde{u}) \in E_0[W][[\tilde{u}_1, \dots, \tilde{u}_{N_\calM}]]$ cutting out the smooth germ $Y_p$ at $1_\calM$ for every $p \in W(\C)$.

Fix a stratum $(h, I, J)$, set $R_{I,J} := \Q[\calP_0][\Delta_{I,J}^{-1}]$, and partition the shifted coordinates $\tilde{u}$ into the $c$ dependent variables $y := (\tilde{u}_\beta)_{\beta \in J}$ and the $h$ independent variables $z := (\tilde{u}_\beta)_{\beta \notin J}$. Over the Noetherian ring $R_{I,J}$, $P_{\alpha_1}, \dots, P_{\alpha_c} \in R_{I,J}[y, z]$ vanish at $(0, 0)$ and have Jacobian determinant $\Delta_{I,J} \in R_{I,J}^\times$ in $y$. By the formal implicit function theorem over commutative rings (unique degree-by-degree Hensel lifting in $z$, inverting only $\Delta_{I,J}$), there is a unique tuple $\gamma_{I,J}(z) \in (z) \cdot R_{I,J}[[z]]^c$ satisfying $P_{\alpha_i}(\gamma_{I,J}(z), z) = 0$ identically. Specializing $\mathbf{P} \in \calS_{h,I,J}(\C)$ induces an isomorphism $\widehat{\calO}/\widehat{J}_{H_{\mathbf{P}}^\circ} \xrightarrow{\sim} \C[[z_1, \dots, z_h]]$ mapping $\widehat{\mathfrak{m}}$ onto $(z)$.

Substituting $\tilde{u} = (\gamma_{I,J}(z), z)$ into $G_1, \dots, G_\nu$ yields formal power series
\[
G_\ell\bigl(\gamma_{I,J}(z), z\bigr) \;=\; \sum_{\boldsymbol{\alpha} \in \Z_{\ge 0}^h} c_{\ell, \boldsymbol{\alpha}}^{I,J}\, z^{\boldsymbol{\alpha}} \;\in\; \bigl(E_0[W] \otimes_\Q R_{I,J}\bigr)[[z]] \qquad (1 \le \ell \le \nu).
\]
Because $E_0[W] \otimes_\Q R_{I,J}$ is Noetherian, Hilbert's basis theorem yields a finite integer $K_{h,I,J} \ge 1$ such that all coefficients $c_{\ell,\boldsymbol{\alpha}}^{I,J}$ lie in the ideal generated by those with $|\boldsymbol{\alpha}| \le K_{h,I,J}$. Set $K_0 := \max_{h,I,J} K_{h,I,J}$ over the finitely many strata. Then for every $(p, \mathbf{P}) \in W(\C) \times \calS_{h,I,J}(\C)$,
\begin{equation}
\label{eq:contact-equiv}
(H_{\mathbf{P}}^\circ, 1_\calM) \subseteq Y_p \;\Longleftrightarrow\; c_{\ell,\boldsymbol{\alpha}}^{I,J}(p, \mathbf{P}) = 0 \quad (\forall\, 1 \le \ell \le \nu,\; |\boldsymbol{\alpha}| \le K_0).
\end{equation}
If $(H_{\mathbf{P}}^\circ, 1_\calM) \not\subseteq Y_p$, some specialized series $F(z) := G_\ell(\gamma_{I,J}(z)|_{\mathbf{P}}, z)$ is nonzero with leading order $1 \le \delta_0 := \ord_0(F) \le K_0$. Multiplication by $F$ modulo $(z)^j$ is injective on polynomials of degree $< \max(j - \delta_0, 0)$, so telescoping $\binom{a+h}{h} - \binom{a+h-1}{h} = \binom{a+h-1}{h-1}$ $\delta_0$ times gives
\begin{align*}
\dim_\C \calO / \bigl(J_{H_{\mathbf{P}}^\circ} + J_{Y_p} + \mathfrak{m}^j\bigr)
&\;\le\; \binom{j+h-1}{h} - \binom{\max(j-\delta_0, 0)+h-1}{h} \\
&\;\le\; K_0 \binom{j+h-2}{h-1} \;\le\; K_0\,j^{h-1},
\end{align*}
proving (2) with $C_1 := K_0$.

Finally, for each $(h, I, J)$, the locus $\calZ_{h,I,J} \subseteq W \times \calS_{h,I,J} \times TW$ of triples $(p, \mathbf{P}, v)$ satisfying the finite polynomial equations \eqref{eq:contact-equiv}, the linear-in-$v$ equations $dP_{\alpha_i}|_{1_\calM}(\omega_p(v)) = 0$ ($1 \le i \le c$), and $df_p(v) \neq 0$ is $E_0$-constructible; by Chevalley's theorem, $\mathcal{C} = \bigcup_{h,I,J} \pr_W(\calZ_{h,I,J})$ is constructible over $E_0$, proving (3).
\end{proof}

\section{Classical Abelian-Type Shimura Specializations and Central-Torus Divisibility}
\label{app:shimura}

We verify the dimensions in Table~\ref{tab:shimura} for Hodge-generic points of the six classical abelian-type Shimura families (taking $r = 0$; adjoining $r$ independent exponentials adds $+r$ to every column):
\begin{enumerate}
\item \textbf{Siegel $\calA_g$ ($g \ge 1$):} Generic Mumford--Tate group $M = \GSp_{2g}$ has $\dim M = 1 + g(2g+1)$, $M^\ad_\C = \mathrm{PSp}_{2g,\C}$ acts faithfully on $\check{D}_M = \LG(g, 2g)$ (no compact real factors), so $\dim_\C D_M = g(g+1)/2$, $\dim_\C G_\eff = g(2g+1)$, and $\dim_\C G_\eff + 1 = \dim M = 1 + g(2g+1)$.
\item \textbf{Hilbert $\calH_F$ ($[F:\Q] = g$, totally real):} Generic $M = \Gm \cdot \Res_{F/\Q}\SL_2$ has all $g$ real factors $\SL_2(\R)$ noncompact, giving $\dim_\C D_M = g$, $\dim_\C G_\eff = 3g$, and $\dim_\C G_\eff + 1 = \dim M = 3g + 1$.
\item \textbf{Quaternionic Shimura varieties ($B/F$, $[F:\Q] = d$, $1 \le s \le d$ split real places):} Here $M^\der \sim \Res_{F/\Q}\SL_1(B)$ has $s$ noncompact factors $\SL_2(\R)$ and $d - s$ compact factors $\mathrm{SU}(2)$, so $\dim_\C D_M = s$, $\dim_\C G_\eff = 3s$, and $\dim_\C G_\eff + 1 = 3s + 1$. For a Hodge-type lift with connected center of dimension $c := \dim Z(M)^\circ \ge 1$, Theorem~\ref{thm:main1} gives full period dimension $\dim M = 3d + c \ge 3d + 1$, separating full periods from $2$-jets whenever $s < d$ or $c > 1$. Moreover, as in \cite[\S\S2.3.9--2.3.10]{Del79}, $s \mid d$ is necessary for $c = 1$: if $c = 1$ (only weight scalars in $Z(M)^\circ$) and $a_v \ge 0$ denote the $\SL_2$ highest weights across $v \in \Hom(F, \R)$ of an irreducible constituent of $H_1$ on $M^{\der,\mathrm{sc}}_\C$, then since $h(S^1) \subset M^\der(\R)$ acts with weights $\pm 1$ on $H_1$ (ruling out weight $0$), the maximal Hodge-circle weight on each Galois-conjugate constituent is $\sum_{v\text{ split}} a_v = 1$; averaging $\sum_{v\text{ split}} a_{\sigma^{-1}v} = 1$ over $\sigma \in \Gal(F^{\mathrm{gal}}/\Q)$ forces $(s/d)\sum_v a_v = 1$ with $\sum_v a_v \in \Z$, hence $s \mid d$ (so $(d, s) = (3, 2)$ requires an auxiliary central torus, $c \ge 2$).
\item \textbf{Picard ball quotients $\mathbb{B}^d$ ($d \ge 2$) vs.\ split $(1,1)$ disk ($d = 1$):} For $d \ge 2$, a Hodge-generic Picard abelian variety of signature $(d, 1)$ over an imaginary quadratic field $K$ has $M = \GU(d, 1)$ of dimension $(d+1)^2 + 1$ \cite[\S2.3]{Del79}, with $G_\eff = \mathrm{PGL}_{d+1,\C}$ of dimension $d^2 + 2d$ and $\dim_\C D_M = d$; here the extra central CM torus increases $\dim M = (d+1)^2 + 1$ by $1$ above $\dim_\C G_\eff + 1 = (d+1)^2$. At $d = 1$, signature $(1,1)$ forces $\bigwedge^2_K H_1$ to be purely of type $(-1,-1)$, so $\det_K = t$ on the Hodge cocharacter and its conjugates, cutting $M$ down to $\{g \in \GU(1,1) : \det_K(g) = t(g)\}$ of dimension $4 = \dim_\C G_\eff + 1$.
\item \textbf{Orthogonal / K3 Shimura varieties ($\mathrm{SO}(2, d)$, $1 \le d \le 19$):} Via the Kuga--Satake Hodge-type lift \cite[\S2.3]{Del79}, a Hodge-generic lattice-polarized K3 surface family of moduli dimension $d$ has $M = \mathrm{GSpin}(2, d)$ of dimension $1 + \binom{d+2}{2}$, with noncompact adjoint group $G_\eff = \mathrm{PSO}(2+d, \C)$ of dimension $\binom{d+2}{2}$ acting faithfully on the $d$-dimensional quadric compact dual $\check{D}_M \subset \PP^{d+1}$, giving $\dim_\C D_M = d$, $\dim_\C G_\eff = \binom{d+2}{2}$, and $\dim_\C G_\eff + 1 = \dim M = 1 + \binom{d+2}{2}$.
\item \textbf{Mumford fourfolds ($g = 4$, totally real cubic $F$):} By \cite{Mum69}, the generic Mumford--Tate group of a Mumford fourfold curve (cubic corestriction lift of a quaternion algebra $D/F$ split at $1$ of $3$ real places) is $M = \Gm \cdot \Res_{F/\Q}\SL_1(D)$ of dimension $1 + 9 = 10$, while the two compact real factors act trivially on $\check{D}_M \cong \PP^1$, yielding $\dim_\C D_M = 1$, $\dim_\C G_\eff = 3$, $\dim_\C G_\eff + 1 = 4$, and full period transcendence degree $\dim M = 10$.
\end{enumerate}

\end{document}